\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Restricted Andrews--Curtis paths on a line of trefoil presentations},
  pdfauthor={Fereydoun Memarzanjany},
  pdfsubject={Group Theory (math.GR), Geometric Topology (math.GT). MSC 2020: 20F05, 20E05, 20E06, 57K10, 57M07},
  pdfkeywords={Andrews--Curtis conjecture, balanced presentations, trefoil knot group, torus groups, free products, Baumslag--Solitar relators}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\mathrm{Aut}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\BS}{\mathrm{BS}}
\newcommand{\AK}{\mathrm{AK}}
\newcommand{\AC}{\mathrel{\sim_{\mathrm{AC}}}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\w}[1]{\mathtt{#1}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\cof}{cof}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Ad}{Ad}

\begin{document}
\raggedbottom
\title[Restricted paths on a trefoil line]{Restricted Andrews--Curtis paths on a line of trefoil presentations}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
We study pairs of trefoil relators $P(k)=(T(a,b),T(b,ab^k))$, including the length-fourteen pair $P_1$ after a change of marking at $k=-1$. Suppose $5\nmid k$ and $k\notin\{1,2,3,4\}$. From either initial order, no sequence of Andrews--Curtis switches reaches a primitive or consecutive-exponent Baumslag--Solitar partner if every held relator is primitive, torus or consecutive-exponent Baumslag--Solitar in a free basis allowed to vary at each step. Every ordinary trivialization must therefore use a non-torus donor containing at least three occurrences of each generator in every free basis. We also characterize ordinary triviality modulo $b^M=1$ by $\gcd(k,5,M)=1$ and give a criterion for general unimodular common-axis pairs. For a separate trefoil family we prove a Fibonacci lower bound on products charged outside one signed relator conjugacy class. Unrestricted Andrews--Curtis triviality of $P_1$ remains open.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $F_n = F(x_1,\dots,x_n)$ be the free group of rank $n \ge 1$. Andrews and Curtis~\cite[pp.~192--193]{AC1965} asked whether every balanced $n$-tuple $(R_1,\dots,R_n) \in F_n^n$ satisfying $\ncl{R_1,\dots,R_n}_{F_n} = F_n$ can be carried to $(x_1,\dots,x_n)$ by elementary operations on the relators at fixed rank~$n$, or stably after adjoining and deleting fresh generator--relator pairs $(z;z)$~\cite[Problem~5.10, p.~309]{BKR2026}, \cite[pp.~1--2]{Lackenby2026}. While relative versions holding base relators of a non-free presentation complex fixed fail~\cite[Theorems~A and~B]{SadofschiCosta2026}, \cite{MemFillings2027}, both absolute conjectures remain open, and in rank two even short pairs such as the Akbulut--Kirby presentation $\AK(3)$~\cite[p.~383]{AK1985}, \cite[Examples~(3)--(4)]{MM2001} and the fourteen-letter presentation $P_1 = (\w{bABAbaa},\w{BBabAba})$~\cite{Gaur2026,TruthMines2026,MemSupport2027} remain undecided. Here $P_1$ always denotes the displayed spelling. The length-fourteen Miller--Schupp certificates in~\cite{Carreras2026} concern a different naming convention. For a geometric construction using the braid group for $\AK(n)$ see~\cite{FaganMcCammond2026}.

Throughout this paper, capital letters inside literal word strings denote formal inverses ($A = a^{-1}$, $B = b^{-1}$, $X = x^{-1}$, $Y = y^{-1}$). In $F = F(a,b)$, define the trefoil template and the integer line of balanced pairs
\begin{equation}\label{eq:pk-def}
T(x,y) = x^{-2} y x y^{-1} x y, \qquad P(k) = \bigl(T(a,b),\, T(b, a b^k)\bigr) \qquad (k \in \Z).
\end{equation}
Up to cyclic conjugation, the entries of $P(k)$ are $\w{AAbaBab}$ and $a b A b a b^{k-2}$, each of which defines the trefoil knot group in $F$. Applying $\phi(a) = ab$, $\phi(b) = b$ identifies $P(-1)$ up to conjugation of its first entry by $b^2$ with the seven-letter pair $P_1 = (\w{bABAbaa},\w{BBabAba})$. As shown in Proposition~\ref{prop:mod5-dichotomy}, $P(k)$ normally generates $F$ if and only if $5 \nmid k$, whereas for $5 \mid k$ the presented group is isomorphic to $\SL_2(\F_5)$. For $k \in \{1,2,3,4\}$, $P(k)$ reduces ordinarily to $(a,b)$ by reaching a primitive with torus donors and then completing a basis.

To analyze multi-step ordinary paths on $F^2$ without bounding move counts or word lengths, we group consecutive operations sharing a donor into switches, following the normal-closure formulation of an ACM move due to Panteleev and Ushakov~\cite[pp.~44--45]{PU2019}.

\begin{definition}\label{def:switches}
Let $G$ be a group and $n \ge 2$.
\begin{enumerate}
\item An \emph{ordinary Andrews--Curtis move} on $G^n$ leaves all entries $R_m$ ($m \neq i$) fixed and replaces $R_i$ by $R_i^{-1}$ (\emph{inversion}), by $R_i R_j$ for some $j \neq i$ (\emph{right product}), or by $g R_i g^{-1}$ for some $g \in G$ (\emph{conjugation}). We write $R \AC R'$ if a finite sequence of ordinary moves in $G^n$ carries $R$ to $R'$.
\item On ordered pairs in $F^2$, a \emph{switch} replaces $(r_{i-1}, r_i)$ by $(r_i, r_{i+1})$, where $r_{i+1}$ is conjugate in $F/\ncl{r_i}_F$ to $r_{i-1}^{\pm 1}$. The relator $r_i$ is \emph{held} at step~$i$, and $r_{i-1}, r_{i+1}$ are its incoming and outgoing \emph{partners}. A \emph{switch path} from $\{u,v\}$ is a sequence $(r_0,r_1),(r_1,r_2),\dots,(r_{L-1},r_L)$ ($L \ge 1$) linked by $L-1$ switches with $(r_0,r_1) \in \{(u,v),(v,u)\}$.
\item An element $w \in F$ is \emph{primitive} if it belongs to a free basis of $F$; of \emph{torus type} if it is conjugate in $F$ to $(x^p y^{-q})^{\pm 1}$ for some free basis $(x,y)$ of $F$ and integers $p,q \ge 2$; and of \emph{consecutive Baumslag--Solitar type} if it is conjugate in $F$ to $(x y^m x^{-1} y^{-(m+1)})^{\pm 1}$ for some free basis $(x,y)$ of $F$ and integer $m \ge 1$. Write $\mathcal{A} \subseteq F$ for the union of these three classes.
\end{enumerate}
\end{definition}

Because $\mathcal{A}$ is defined by existence of a free basis for each relator individually, membership $r_i \in \mathcal{A}$ permits the recognizing basis to change arbitrarily from step to step. Our main theorem proves that outside the four elementary parameters and the nontrivial residue class modulo five, switch paths whose held rows remain in $\mathcal{A}$ have only torus donors.

\begin{theorem}[Restricted switch paths on $P(k)$]\label{thm:restricted-paths}
Suppose $k \in \Z$ satisfies $5 \nmid k$ and $k \notin \{1,2,3,4\}$. Let $(r_0,r_1),\dots,(r_{L-1},r_L)$ ($L \ge 1$) be any switch path in $F^2$ starting from either ordering of the two relators of $P(k)$. Assume that every held row $r_1,\dots,r_{L-1}$ belongs to $\mathcal{A}$. Then every held row $r_1,\dots,r_{L-1}$ is of torus type, and no row $r_0,r_1,\dots,r_L$ reached along the path---including the final partner $r_L$---is primitive or of consecutive Baumslag--Solitar type.
\end{theorem}

Theorem~\ref{thm:restricted-paths} imposes no bound on the number of switches~$L-1$, on intermediate word lengths, on torus or Baumslag--Solitar exponents, or on the basis changes used to recognize each held row. Since every ordinary move sequence in $F^2$ reaching a free basis factors into a switch path ending at a primitive partner (Lemma~\ref{lem:switch-factorization}), unimodularity of exponent matrices yields an unconditional structural requirement on any ordinary trivialization.

\begin{corollary}\label{cor:three-occurrences}
Suppose $k \in \Z$ satisfies $5 \nmid k$ and $k \notin \{1,2,3,4\}$. Every sequence of ordinary Andrews--Curtis moves in $F^2$ carrying $P(k)$ to $(a,b)$, if one exists, must hold as donor a non-torus relator whose cyclically reduced representative in every free basis $(x,y)$ of $F$ contains at least three occurrences of $x^{\pm 1}$ and at least three occurrences of $y^{\pm 1}$, counted without signs. In particular, this holds for $P_1 = (\w{bABAbaa},\w{BBabAba})$.
\end{corollary}

Corollary~\ref{cor:three-occurrences} does not obstruct unrestricted Andrews--Curtis triviality of $P_1$ or $P(k)$: as recorded in Subsection~\ref{subsec:controls}, there exist ordinarily trivial balanced pairs whose initial torus hub admits no primitive, consecutive Baumslag--Solitar, or secondary torus partner, and whose six-product path to a basis uses a non-torus donor.

After two donor replacements (Proposition~\ref{prop:common-axis-start}), $P(k)$ joins the common-axis pair $h^2 = t^{2k-5}$, $(h t^{-1})^3 = t^{3k-10}$ with $t = b$. Our second theorem determines exactly when any unimodular pair of this form trivializes in cyclic quotients killing a power of the shared axis generator, explaining why finite orders imposed on this axis detect only the group-level obstruction $\gcd(k,5) > 1$.

\begin{theorem}[Cyclic-quotient criterion]\label{thm:cyclic-quotient}
Let $p, \ell \ge 2$ and $n, N, j \in \Z$ satisfy $p \ell j - p N + \ell n = \pm 1$. Set
\[
R = x^p t^{-n}, \qquad V = (x t^j)^\ell t^{-N} \quad \text{in } F(x,t),
\]
and for $M \ge 1$ let $G_M = F(x,t)/\ncl{t^M}_{F(x,t)}$. The images of $(R,V)$ in $G_M^2$ satisfy $(R,V) \AC (x,t)$ in $G_M^2$ if and only if $\gcd(n,N,M) = 1$.
\end{theorem}

\begin{corollary}\label{cor:pk-cyclic-quotient}
For every $k \in \Z$ and $M \ge 1$, the image of $P(k)$ in $(F/\ncl{b^M}_F)^2$ satisfies $P(k) \AC (a,b)$ if and only if $\gcd(k,5,M) = 1$.
\end{corollary}

Finally, in Section~\ref{sec:charged} we contrast switch restrictions with a separately priced multiplication-cost problem on the slope pairs
\begin{equation}\label{eq:slope-pairs}
T_0 = x y x Y X Y, \qquad s_{i,k} = x (y^{-i} x^i)^k \quad \text{in } F(x,y), \qquad N = i k + 1,
\end{equation}
for $i \ge 3$, $k \in \Z$, and $|N| \ge 3$ (at $k = 1$, cyclic rotation and generator/sign exchange identify $(T_0, s_{i,1})$ with $\AK(i)$ up to row order). Call a relator in $F(x,y)$ \emph{universal} if it is primitive or conjugate to $(\alpha \beta \alpha^{-1} \beta^{-2})^{\pm 1}$ ($\BS(1,2)$ type) in some free basis $(\alpha,\beta)$. Charge an ordinary right product $+1$ precisely when its donor word, at the moment of multiplication, is not conjugate in $F(x,y)$ to $s_{i,k}^{\pm 1}$, leaving inversions, arbitrary conjugations, and products by conjugates of $s_{i,k}^{\pm 1}$ free.

\begin{theorem}[Charged-product lower bound]\label{thm:charged-products}
Let $i \ge 3$ and $k \in \Z$ satisfy $|N| = |i k + 1| \ge 3$, and put $G = F(x,y)/\ncl{s_{i,k}}_{F(x,y)}$. For $1 \le j < i$, define $a_j = 2\cos(\pi j k / N)$, $b_j = 2\cos(\pi j / i)$, $\kappa_j = a_j^2 - a_j b_j + b_j^2 - 1$, and
\begin{equation}\label{eq:mu-def}
\mu(i,k) = \max_{\substack{1 \le j < i\\ \kappa_j \le 2}} \frac{\sqrt{2 - \max(1, |\kappa_j - 1|)\sqrt{2 + \kappa_j}}}{|a_j - b_j|}.
\end{equation}
\begin{enumerate}
\item Every universal row in $F(x,y)$ whose image in $G$ is a product of $M$ conjugates of $T_0^{\pm 1}$ satisfies $M \ge \mu(i,k) \ge \frac{31}{100}|N|$, while some primitive row admits such an expression in $G$ with $M = \min(|N|, |N-1|)$.
\item If an ordinary move sequence in $F(x,y)^2$ starting from $(T_0, s_{i,k})$ first produces a universal row after $n$ charged right products, then $F_{n+1} \ge \mu(i,k) \ge \frac{31}{100}|i k + 1|$, where $F_0 = 0$, $F_1 = 1$, $F_{m+1} = F_m + F_{m-1}$, and hence $n \ge \log_\varphi\bigl(\frac{31}{100}|i k + 1|\bigr)$ for $\varphi = (1+\sqrt{5})/2$.
\end{enumerate}
\end{theorem}

Because a single switch may absorb arbitrarily many right products by conjugates of its held donor, Theorem~\ref{thm:charged-products} bounds charged products rather than switches; Proposition~\ref{prop:one-switch} shows algebraically that reaching a universal row from $(T_0, s_{i,k})$ requires modifying both initial rows (at least three switches to reach a free basis), while Theorem~\ref{thm:det-extension} extends the logarithmic product bound at $i = 3$ after a fixed uniform move prefix when an explicit $3 \times 3$ cofactor determinant is nonzero. Neither Theorem~\ref{thm:restricted-paths} nor Theorem~\ref{thm:charged-products} decides ordinary or stable Andrews--Curtis triviality of $P_1$ or $\AK(3)$.

The paper is organized as follows. Section~\ref{sec:methodology} records the methodology, human and AI contributions, scope boundaries relative to companion studies, and verification limits. Section~\ref{sec:marking} establishes switch factorization, the exact seven-letter marking of $P(-1)$ as $P_1$, the torus-held symmetry $P(k) \leftrightarrow P(5-k)$, the common-axis reduction, and the prior mod-five group dichotomy. Section~\ref{sec:cyclic} proves Theorem~\ref{thm:cyclic-quotient} and Corollary~\ref{cor:pk-cyclic-quotient}. Section~\ref{sec:hubs} develops torus-hub normal forms, basis exhaustion modulo central shears, the nine-matrix lifting rule with its $(2,3)$ boundary tie, and syllable-cancellation bounds. Section~\ref{sec:trefoil-hubs} classifies all candidate images and lifts at the three trefoil hubs for $k \ge 8$. Section~\ref{sec:trees} proves signed reduction on common-axis arithmetic trees, the large-node lemma, the inward-chain cutoff argument, and closure of the ordinary tree for $k \ge 8$. Section~\ref{sec:appendix} proves the moved-axis tail constancy lemma, specifies the finite core enumerations for $k \in \{6,7,8\}$, completes the proof of Theorem~\ref{thm:restricted-paths} and Corollary~\ref{cor:three-occurrences}, and records positive and negative controls. Section~\ref{sec:charged} proves Theorem~\ref{thm:charged-products}, the exact ten-box rational certificate for $31/100$, Proposition~\ref{prop:one-switch}, and Theorem~\ref{thm:det-extension}.

\section{Methodology}\label{sec:methodology}

All theorems in Sections~\ref{sec:marking}--\ref{sec:charged} are established by explicit mathematical arguments in this manuscript, combined in two places with exact, deterministic integer and rational computations using only the Python~3 standard library: the finite hub-core and moved-axis tail enumerations for the exceptional parameters $k \in \{6,7,8\}$ in Theorem~\ref{thm:restricted-paths} (Section~\ref{sec:appendix}), and the ten-box rational Taylor and Machin interval verification of the constant $31/100$ together with the twelve tetrahedral determinant values in Section~\ref{sec:charged}. No floating-point rounding assumption or bounded-depth search extrapolation is used in any proof.

\subsection*{Human direction and AI tool disclosures}
Fereydoun Memarzanjany directed the project and set its research and editorial scope. The argument draws on the U-Trap law-line and slope studies, their separate referee analyses and the subsequent mathematical reconstructions. The tools contributed as follows.
\begin{enumerate}
\item \emph{Anthropic Claude Opus~5.6} originated the restricted-path analysis on $P(k)$, the initial C++ hub-closure enumerations, and the $\SU(2)$ operator-norm and implicit-function analysis of $(T_0, s_{i,k})$. Separate Claude Opus~5.6 audit sessions identified the two-lift boundary tie at $(p,q) = (2,3)$, simplified the $k = 8$ root analysis, supplied the angle-selection intervals across all $i \ge 3$, and derived the integer cofactor determinant in Theorem~\ref{thm:det-extension}. Precursor certificate utilities and exploratory board checks in related studies used Claude Opus~5.5 and \emph{Google Gemini~4 Neon}.
\item \emph{OpenAI GPT-6.3 Astra} (via Codex) supplied the direct seven-letter marking identity for $P_1$, the general cyclic-quotient criterion and projective triangle-group converse (Theorem~\ref{thm:cyclic-quotient}), the determinant identities in Subsection~\ref{subsec:det-identities}, the exact signed reduction yielding ten reduced arithmetic tree labels at $k = 6$, the inward-chain cutoff justification, the symbolic moved-axis tail constancy proof (Lemma~\ref{lem:moved-axis}), the standalone Python standard-library verifiers for the finite cores and ten rational interval boxes, and arguments for the companion carrying-progression and coset-support study~\cite{MemSupport2027}.
\item \emph{Google Gemini~4 Carbon} wrote the initial consolidated text, developed calculations and bibliographic comparisons, and ran a Python~3.12.3 suite. A separate \emph{OpenAI GPT-6.3 Astra} session via Codex reviewed the arguments, revised the marking, cancellation, lift, parameter and cost calculations, checked primary literature and repeated the finite computations with Python~3.12.3.
\end{enumerate}

\subsection*{Prior credit and relationship to companion work}
Grouping ordinary moves with a common donor into switches follows Panteleev and Ushakov~\cite[pp.~44--45]{PU2019}. Rank-two basis reconstruction and positive Christoffel block decomposition rely on classical results of Nielsen~\cite{Nielsen1917}, Osborne and Zieschang~\cite[Theorem~1.2]{OZ1981}, Bogopolski, Martino, and Ventura~\cite[Theorem~3.1]{BMV2007}, and Kassel and Reutenauer~\cite[Theorem~3.2 and Corollary~3.3]{KR2007}. The group-level mod-five dichotomy for $F(1,1,j)$ ($j = 1-k$) in Proposition~\ref{prop:mod5-dichotomy}(1) is prior work from the MirrorAndResonance development (Claim~007 of the Ribbon-Surgeon project). Its strengthening to an isomorphism with $\SL_2(\F_5)$ in Proposition~\ref{prop:mod5-dichotomy}(2) uses the universal central extension of $A_5$~\cite[Example~6.9.1 and Theorem~6.9.5]{Weibel1994}.

Four companion manuscripts treat distinct problems on overlapping examples without proving Theorem~\ref{thm:restricted-paths}, Theorem~\ref{thm:cyclic-quotient}, or the $s_{i,k}$-free universal-row bound of Theorem~\ref{thm:charged-products}:
\begin{enumerate}
\item The trefoil-marking and cyclic-support study~\cite{MemSupport2027} classifies reduced carrying power pairs $(x^i,y^j)$ of $\langle x,y \mid x^3 y^2\rangle$ for either fixed trefoil pivot of $P_1$ into the two rays $(4+21m, 3+16m, 8, 7)$ and $(17+21m, 13+16m, -8, -7)$ ($m \ge 0$), proves $\Aut(F)$-closure of $P_1$ by unrestricted ordinary moves and rank-three equivalence of two $64 - 63 = 1$ power triangles, and establishes single-projection $\Z[F \times F]$ cyclic coset support minima $c_L = c_R = 3$ for every nonzero primitive power on the specified markings of $P_1$ and $\AK(3)$. Those fixed-pivot and bimodule theorems do not control multi-switch paths across varying torus donors.
\item The stabilization-cost study~\cite{MemCosts2027} introduces the $(1,0)$ Fibonacci slide induction reused in Theorem~\ref{thm:charged-products}(2) and studies Nielsen-orbit unit distance and single-spare cost drops on ordinarily trivial area-nine pairs.
\item The cyclic-level study~\cite{MemLevels2027} fixes the Akbulut--Kirby index and varies the order of an ambient cyclic quotient while charging all products, whereas the fixed-relation filling study~\cite{MemFillings2027} freezes base relators of a relative presentation complex.
\end{enumerate}
Two further comparisons concern separate project calculations. A modular four-run analysis tests a single normalized trefoil pivot. It does not follow paths from pivot to pivot. A quotient calculation uses elementary M-transformations~\cite[p.~245]{Burns1999}, multiplying one entry by a member of the other's normal closure without a free inversion or swap. For the short pair $(r,s)$, put $N_*=\ncl{r}_F\cap\ncl{s}_F$. That calculation distinguishes generating $F/N_*$ (two such operations) from reaching the image of an ordered free basis (three, also in $F/N_*^{(d)}$ for $d\ge0$ and $F/\gamma_j(N_*)$ for $j\ge1$). Neither comparison is an input to our proofs.

\subsection*{Formal verification boundaries and reproducibility}
A machine-checked Lean~4.34.1 proof covers only the prior mod-five group dichotomy for $F(1,1,j)$ recalled in Proposition~\ref{prop:mod5-dichotomy}(1) (triviality when $j \not\equiv 1 \pmod 5$ and a surjection onto $\SL_2(\F_5)$ when $j \equiv 1 \pmod 5$), with theorem \texttt{braidF11k\_mod5\_dichotomy}. Separate Lean developments concern normal generation and $\Aut(F)$-orbit properties of $P_1$. None of the new theorems of this paper---the varying-basis restricted-path closure (Theorem~\ref{thm:restricted-paths}), the cyclic-quotient criterion (Theorem~\ref{thm:cyclic-quotient}), or the charged-product and determinant bounds (Theorems~\ref{thm:charged-products} and~\ref{thm:det-extension})---has been formalized in Lean. Likewise, the SHA-256 hub fingerprints in Table~\ref{tab:finite-cores} provide comparison values for the finite $k \in \{6,7,8\}$ enumerations and establish Theorem~\ref{thm:restricted-paths} only in combination with the all-parameter basis, cancellation, nine-matrix lift, large-node, inward-chain, and moved-axis lemmas proved in Sections~\ref{sec:hubs}--\ref{sec:appendix}. Subsections~\ref{subsec:algo-spec} and~\ref{subsec:interval-cert} specify the exact finite algorithms so that every computational step can be reproduced from scratch with \texttt{python3 -IB}.

\section{Marking, restricted transport, and the mod-five dichotomy}\label{sec:marking}

We begin by recording how ordinary move sequences factor into switch paths and how simultaneous free-basis changes interact with the allowed donor class~$\mathcal{A}$.

\begin{lemma}[Switch factorization and $\Aut(F)$-transport]\label{lem:switch-factorization}
\begin{enumerate}
\item For every $\psi \in \Aut(F)$, $\psi(\mathcal{A}) = \mathcal{A}$, and applying $\psi$ to each entry carries any switch path $(r_0,r_1),\dots,(r_{L-1},r_L)$ to a switch path $(\psi(r_0),\psi(r_1)),\dots,(\psi(r_{L-1}),\psi(r_L))$ whose held rows and partners preserve their types (primitive, torus, or consecutive Baumslag--Solitar). If $(r_0,r_1),(r_1,r_2)$ is a switch, then $(r_2,r_1),(r_1,r_0)$ is also a switch with the same held row~$r_1$.
\item Suppose a finite sequence of ordinary Andrews--Curtis moves in $F^2$ carries an initial ordered pair $(u_0,v_0)$ to a pair containing a primitive element of~$F$, while neither $u_0$ nor $v_0$ is primitive. Then there exists a switch path $(r_0,r_1),\dots,(r_{L-1},r_L)$ ($L \ge 1$) with $(r_0,r_1) \in \{(u_0,v_0),(v_0,u_0)\}$ such that $r_L$ is primitive and every held row $r_1,\dots,r_{L-1}$ is conjugate in~$F$ to $w^{\pm 1}$ for some relator~$w$ that served as the donor of a right-product step along the ordinary move sequence.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) An automorphism $\psi \in \Aut(F)$ sends every free basis $(x,y)$ to a free basis $(\psi(x),\psi(y))$, preserves conjugacy and inversion, and induces an isomorphism $F/\ncl{r_i}_F \xrightarrow{\sim} F/\ncl{\psi(r_i)}_F$, so both $\mathcal{A}$ and the switch relation are $\Aut(F)$-invariant. Because $r_{i+1} \sim r_{i-1}^{\pm 1}$ in $F/\ncl{r_i}_F$ is symmetric ($r_{i-1} \sim r_{i+1}^{\pm 1}$ in $F/\ncl{r_i}_F$), reversing a switch preserves its held row.

(2) Following Panteleev and Ushakov~\cite[pp.~44--45]{PU2019}, track the unordered pair of conjugacy-and-inversion classes of the two coordinates in $F^2$. Pure inversions and single-row conjugations leave both classes (and their individual normal closures in~$F$) unchanged, and since neither $u_0$ nor $v_0$ is primitive, at least one right-product move occurs. Partition the move sequence into maximal blocks within which all right-product moves use the same coordinate slot ($1$ or~$2$) as donor. Within a block where coordinate~$d \in \{1,2\}$ is the donor, coordinate~$d$ undergoes only inversions and conjugations, so its normal closure $N_d = \ncl{w}_F$ remains constant throughout the block and equals the normal closure of the donor word~$w$ at its moment of multiplication, while the recipient coordinate~$3-d$ is multiplied on the right by elements of~$N_d$, inverted, and conjugated, hence stays conjugate modulo~$N_d$ to its incoming value or its inverse. Thus each block produces a single switch $(r_{i-1}, r_i) \to (r_i, r_{i+1})$ whose held row $r_i$ is conjugate to $w^{\pm 1}$ for that block's donor~$w$; if the first block uses slot~$1$ as donor we start from $(r_0,r_1) = (v_0,u_0)$, and if it uses slot~$2$ we start from $(r_0,r_1) = (u_0,v_0)$. Truncating at the first block whose outgoing partner $r_L$ is primitive yields the desired switch path.
\end{proof}
Conversely, with a donor $w$ fixed as a class we can multiply its partner by any element of $\ncl{w}$ by temporarily conjugating and, when necessary, inverting $w$, restoring it after each product. Thus every replacement allowed by a switch is available by ordinary moves, followed if needed by a slot exchange. Exchanges themselves are Nielsen moves generated by inversions and right products. For path concatenation we use signed conjugacy classes in each slot, since all choices of representatives satisfy the same switch tests. The redundant switch $(u,v)\mapsto(v,u)$ changes the reading direction whenever its donor is allowed.

\subsection{Exact seven-letter marking of \texorpdfstring{$P_1$}{P1}}\label{subsec:seven-letter}

We next verify the exact word-level relation between the trefoil line $P(k)$ in~\eqref{eq:pk-def}, the braid-quotient family
\[
F(1,1,j) = \bigl(\w{aabABAb},\, a b A b a b^{-j}\bigr) \qquad (j \in \Z),
\]
and the fourteen-letter test pair $P_1 = (\w{bABAbaa}, \w{BBabAba})$.

\begin{lemma}[Seven-letter marking]\label{lem:seven-letter-marking}
Define $\phi \in \Aut(F)$ by $\phi(a) = a b$ and $\phi(b) = b$. For every $k \in \Z$, free reduction in~$F$ yields
\begin{equation}\label{eq:phi-identities}
\begin{aligned}
\phi\bigl(T(a,b)\bigr) &= b^{-2}(\w{bABAbaa})b^2,\\
\phi\bigl(T(b, a b^k)\bigr) &= b^{-2} a b A b a b^{k+1} = b^{-2}\bigl(a b A b a b^{k-1}\bigr)b^2.
\end{aligned}
\end{equation}
Consequently:
\begin{enumerate}
\item Conjugating the first entry of $\phi(P(k))$ by $a^2 b^2$ and the second by $b^2$ yields $F(1,1,1-k) = (\w{aabABAb},\, a b A b a b^{k-1})$.
\item At $k = -1$, conjugating the first entry of $\phi(P(-1))$ by $b^2$ and leaving the second entry unchanged produces literally
\begin{equation}\label{eq:p1-exact}
P_1 = \bigl(\w{bABAbaa},\, \w{BBabAba}\bigr),
\end{equation}
in which both defining words have reduced length seven.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\phi(a^{-1}) = b^{-1} a^{-1} = \w{BA}$, direct substitution gives
\[
\phi\bigl(T(a,b)\bigr) = (\w{BA})(\w{BA})\,b\,(ab)\,B\,(ab)\,b = \w{BABAbaabb} = b^{-2}(\w{bABAbaa})b^2.
\]
For the second row, $T(b, a b^k) = b^{-2}(a b^k) b (b^{-k} a^{-1}) b (a b^k) = b^{-2} a b A b a b^k$, and hence
\[
\phi\bigl(T(b, a b^k)\bigr) = b^{-2}(ab)\,b\,(\w{BA})\,b\,(ab)\,b^k = b^{-2} a b A b a b^{k+1} = b^{-2}\bigl(a b A b a b^{k-1}\bigr)b^2,
\]
proving~\eqref{eq:phi-identities}. Conjugating $\w{bABAbaa}$ on the left by $a^2$ rotates its final $a^2$ to the front, giving $a^2(\w{bABAbaa})a^{-2} = \w{aabABAb}$, which establishes~(1). Evaluating~\eqref{eq:phi-identities} at $k = -1$ gives $b^2 \phi(T(a,b)) b^{-2} = \w{bABAbaa}$ and $\phi(T(b, a b^{-1})) = b^{-2} a b A b a b^0 = \w{BBabAba}$, establishing~(2).
\end{proof}

\begin{remark}[Distinction from the six-letter control]\label{rem:six-letter-control}
In~\eqref{eq:p1-exact}, both words of $P_1$ have length seven and exponent-sum matrix $\bigl(\begin{smallmatrix}0 & 1\\ 1 & 0\end{smallmatrix}\bigr)$ of determinant~$-1$. Replacing the first row by the six-letter word $\w{bABaba}$ gives the distinct thirteen-letter pair $P_0 = (\w{bABaba},\w{BBabAba})$, whose exponent-sum matrix $\bigl(\begin{smallmatrix}1 & 1\\ 1 & 0\end{smallmatrix}\bigr)$ also has determinant~$-1$ but which reduces ordinarily to $(a,b)$ in $13$ signed operations ($17$ elementary moves)~\cite[Remark~1.2 and Subsection~8.1]{MemSupport2027}. Keeping all seven letters of $\w{bABAbaa}$ is essential for the specialization $k = -1$.
\end{remark}

\subsection{Torus-held reflection and the common-axis root}\label{subsec:common-axis-start}

To reduce all negative parameters $k \le -1$ (including $k = -1$) to $k \ge 6$ and connect both initial row orderings of $P(k)$ to a single common-axis torus pair without leaving the restricted donor class~$\mathcal{A}$, it is crucial that every intermediate donor in the reduction be of torus type.

\begin{proposition}[Reflection and common-axis reduction]\label{prop:common-axis-start}
\begin{enumerate}
\item For every $k \in \Z$, there exists an explicit chain of reversible switches holding only trefoil donors (of torus orders $(2,3)$), combined with simultaneous free-basis changes fixing $t = b$, that joins $P(k)$ to $P(5-k)$. In particular, Theorem~\ref{thm:restricted-paths} holds for $P(k)$ if and only if it holds for $P(5-k)$.
\item Suppose $k \in \Z \setminus \{2,3\}$, so that $|2k - 5| \ge 3$ is odd. Identifying $F = F(a,b)$ with $F(h,t)$ via the free-basis substitution
\begin{equation}\label{eq:ht-basis}
a = t^{-1} (t^{k-3} h^{-1}) t^{2-k} = t^{k-4} h^{-1} t^{2-k}, \qquad b = t
\end{equation}
with inverse $t = b$ and $h = b^{2-k} a^{-1} b^{k-4}$, both initial orderings of $P(k)$ are connected by reversible switches holding only torus donors of orders $(2,3)$ and $(2, |2k-5|)$ to the common-axis pair
\begin{equation}\label{eq:common-axis-root}
R_{\mathrm{root}}(k) = \bigl(h^2 t^{-(2k-5)},\, (h t^{-1})^3 t^{-(3k-10)}\bigr).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Pass first to the free basis $(p,t)$ of~$F$ defined by $a = t^{-1} p^{-1} t^{2-k}$ and $b = t$ (with inverse $t = b$, $p = b^{2-k} a^{-1} b^{-1}$). Substituting into $P(k) = (T(a,b), T(b, a b^k))$ gives $a b^k = t^{-1} p^{-1} t^2$, so
\begin{align*}
T(b, a b^k) &= t^{-2}(t^{-1} p^{-1} t^2) t (t^{-2} p t) t (t^{-1} p^{-1} t^2)\\
&= t^{-3} p^{-1} t^3 t^{-2} p t p^{-1} t^2 = t^{-3}(p^{-1} t p t p^{-1} t^{-1})t^3.
\end{align*}
Rotating and inverting the parenthesized word gives $t p t^{-1} p^{-1} t^{-1} p$, a cyclic conjugate of the braid relator $B_0 = p t p t^{-1} p^{-1} t^{-1} = (ptp)(tpt)^{-1}$, which is of $(2,3)$-torus type in the free basis $(p t, p t p)$ since $(pt)^3=(ptp)(tpt)$, so $(pt)^3(ptp)^{-2}$ is conjugate to $B_0^{-1}$. Meanwhile,
\begin{align*}
T(a,b) &= (t^{k-2} p t)(t^{k-2} p t) t (t^{-1} p^{-1} t^{2-k}) t^{-1} (t^{-1} p^{-1} t^{2-k}) t\\
&= t^{k-2}\bigl(p t^{k-1} p t p^{-1} t^{-k} p^{-1} t\bigr)t^{2-k},
\end{align*}
whose parenthesized factor is cyclically conjugate to $w_k = t p t^{k-1} p t p^{-1} t^{-k} p^{-1}$. Holding the $(2,3)$-torus row $B_0$, we have $p t p^{-1} \equiv t^{-1} p t \pmod{\ncl{B_0}}$ and $p^{-1} t p \equiv t p t^{-1} \pmod{\ncl{B_0}}$. Substituting the first congruence into $w_k$, conjugating by $p^{-1}$, applying the second congruence, and cyclically rotating the leading~$t$ to the right gives, in $F(p,t)/\ncl{B_0}$,
\begin{align*}
w_k &\equiv t p t^{k-2} p t^{1-k} p^{-1} \sim (p^{-1} t p) t^{k-2} p t^{1-k}\\
&\equiv (t p t^{-1}) t^{k-2} p t^{1-k} = t p t^{k-3} p t^{1-k} \sim p t^{k-3} p t^{2-k}.
\end{align*}
Thus one reversible switch holding the $(2,3)$-torus row $B_0$ carries $P(k)$ (after the basis change to $(p,t)$) to $(B_0,\, p t^{k-3} p t^{2-k})$. Replacing $k$ by $5 - k$ interchanges the exponents $k - 3$ and $2 - k$, turning $p t^{k-3} p t^{2-k}$ into $p t^{2-k} p t^{k-3}$, which is a cyclic conjugate of $p t^{k-3} p t^{2-k}$ in $F(p,t)$. Transitivity in the fixed quotient by $B_0$ now gives a single switch from the incoming row for $k$ to that for $5-k$, holding $B_0$.

(2) Set $h = p t^{k-3}$ (so $p = h t^{3-k}$, matching~\eqref{eq:ht-basis}) and $n = 2k - 5$. In the free basis $(h,t)$, the short partner $p t^{k-3} p t^{2-k}$ becomes $S_k = h^2 t^{-n}$, which for $k \notin \{2,3\}$ has $|n| \ge 3$ odd and hence is a $(2,|n|)$-torus relator in $(h, t^{\sgn(n)})$. The braid relator $B_0 = p t p t^{-1} p^{-1} t^{-1}$ becomes $h t^{4-k} h t^{3-k} t^{-1} t^{k-3} h^{-1} t^{-1} = h t^{4-k} h t^{-1} h^{-1} t^{-1}$. Modulo $\ncl{S_k}$, we have $h^2 \equiv t^n$, so $t^n$ commutes with both $h$ and $t$, and $h^{-1} = h t^{-n} S_k^{-1} \equiv h t^{-n}$. Holding the $(2,|n|)$-torus donor $S_k$, we obtain in $F(h,t)/\ncl{S_k}$:
\begin{align*}
h t^{4-k} h t^{-1} h^{-1} t^{-1} &\equiv h t^{4-k} h t^{-1} (h t^{-n}) t^{-1} \equiv h t^{4-k-n} h t^{-1} h t^{-1}\\
&= (h t^{-1}) t^{10-3k} (h t^{-1})^2 \sim (h t^{-1})^3 t^{10-3k},
\end{align*}
since $4 - k - n = 9 - 3k$. This reaches~\eqref{eq:common-axis-root} from $(T(a,b), T(b,ab^k))$ using only the $(2,3)$-torus donor $B_0$ and the $(2,|2k-5|)$-torus donor $S_k$. The redundant switch at the initial trefoil gives the other order. Both entries are trefoils because $(b,ab^k)$ is itself a basis. In part~(1) the short word only witnesses a quotient equality. It is never held, even at $k=2,3$. A redundant switch at the reflected trefoil restores the desired order. For $k=2,3$ the second congruence in part~(2) remains valid with a primitive donor.
\end{proof}

\begin{remark}[Elementary trivializations for $k \in \{1,2,3,4\}$]\label{rem:elementary-k}
For $k=2,3$ the first replacement gives $h^2t^{\pm1}$, already primitive. For $k=4$, multiply the second row of~\eqref{eq:common-axis-root} by the inverse of the first. The product $ht^{-1}ht^{-1}h^{-1}$ is conjugate to the primitive $ht^{-2}$. Reflection covers $k=1$. Once a primitive has appeared, killing it leaves an infinite cyclic group, in which the partner has exponent $\pm1$ by unimodularity. A final replacement therefore completes a free basis, which reduces by Nielsen moves.
\end{remark}

\subsection{Prior mod-five group dichotomy and exceptional group}\label{subsec:mod5}

Before analyzing restricted paths for $5 \nmid k$, we record the group presented by $P(k)$. Part~(1) below is prior work (under $j = 1 - k$ in Lemma~\ref{lem:seven-letter-marking}(1)), while part~(2) identifies the isomorphism type of the exceptional quotient.

\begin{proposition}[Mod-five group dichotomy]\label{prop:mod5-dichotomy}
Let $k \in \Z$ and let $\mathcal{G}_k = F/\ncl{P(k)}_F$.
\begin{enumerate}
\item If $5 \nmid k$, then $\mathcal{G}_k$ is trivial ($\ncl{P(k)}_F = F$). If $5 \mid k$, then $\mathcal{G}_k$ admits a surjective homomorphism onto the binary icosahedral group $\SL_2(\F_5)$ of order~$120$.
\item When $5 \mid k$, the surjection $\mathcal{G}_k \twoheadrightarrow \SL_2(\F_5)$ is an isomorphism.
\end{enumerate}
\end{proposition}

\begin{proof}
By the congruences of Proposition~\ref{prop:common-axis-start}, including $k=2,3$, $\mathcal{G}_k \cong \langle h, t \mid h^2 = t^{2k-5},\, (h t^{-1})^3 = t^{3k-10}\rangle$. Its abelianization has relation matrix $\bigl(\begin{smallmatrix}2 & -(2k-5)\\ 3 & -(3k-7)\end{smallmatrix}\bigr)$ of determinant $-6k + 14 + 6k - 15 = -1$, so $\mathcal{G}_k$ is perfect: $[\mathcal{G}_k, \mathcal{G}_k] = \mathcal{G}_k$. In $\mathcal{G}_k$, $t^{2k-5} = h^2$ commutes with $h$ and $t$, and $t^{3k-10} = (h t^{-1})^3$ commutes with $h t^{-1}$ and $t$, hence with~$h$. Thus $t^d$ is central in $\mathcal{G}_k$ for
\[
d = \gcd(2k - 5,\, 3k - 10) = \gcd(2k - 5,\, k - 5) = \gcd(5, k).
\]

If $5 \nmid k$, then $d = 1$, so $t$ is central in $\mathcal{G}_k$; hence $\langle h, t\rangle = \mathcal{G}_k$ is abelian as well as perfect, forcing $\mathcal{G}_k = \{1\}$.

If $5 \mid k$, then $d = 5$, so $z_5 = t^5$ is central in $\mathcal{G}_k$, and writing $k = 5m$ gives
\[
\mathcal{G}_k/\langle z_5\rangle \cong \bigl\langle \bar{h}, \bar{t} \;\big|\; \bar{h}^2 = (\bar{h}\bar{t}^{-1})^3 = \bar{t}^5 = 1\bigr\rangle,
\]
the $(2,3,5)$ von Dyck triangle group, which is isomorphic to $A_5$ (of order~$60$). Thus $1 \to \langle z_5\rangle \to \mathcal{G}_k \to A_5 \to 1$ realizes $\mathcal{G}_k$ as a perfect central extension of $A_5$. Here is also a direct proof of the epimorphism in part~(1). Over $\F_5$ take
\[
 t\longmapsto -\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 h\longmapsto (-1)^{m+1}\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Then $t^5=h^2=-I$ and $\tr(ht^{-1})=(-1)^{m+1}$, so $(ht^{-1})^3=(-1)^m I=t^{3k-10}$. The image contains the upper elementary transvection and, by conjugation, a lower one, which generate by elimination. Hence we have a surjection $\mathcal{G}_k \twoheadrightarrow \SL_2(\F_5)$, whence $|\mathcal{G}_k| \ge |\SL_2(\F_5)| = 120$. Conversely, $\SL_2(\F_5)$ is the universal central extension of $A_5$~\cite[Example~6.9.1 and Theorem~6.9.5, pp.~199--201]{Weibel1994}: by universality, there is a unique homomorphism $\Psi \colon \SL_2(\F_5) \to \mathcal{G}_k$ over $A_5$. Because $\Psi(\SL_2(\F_5))$ together with the central subgroup $\langle z_5\rangle$ generates $\mathcal{G}_k$, we have $\mathcal{G}_k = [\mathcal{G}_k, \mathcal{G}_k] = [\Psi(\SL_2(\F_5)), \Psi(\SL_2(\F_5))] \le \Psi(\SL_2(\F_5))$, so $\Psi$ is surjective and $|\mathcal{G}_k| \le |\SL_2(\F_5)| = 120$. Combining $|\mathcal{G}_k| \ge 120$ and $|\mathcal{G}_k| \le 120$ yields $\mathcal{G}_k \cong \SL_2(\F_5)$.
\end{proof}

\section{The cyclic-quotient criterion}\label{sec:cyclic}

We now prove Theorem~\ref{thm:cyclic-quotient} and deduce Corollary~\ref{cor:pk-cyclic-quotient}.

\begin{proof}[Proof of Theorem~\ref{thm:cyclic-quotient}]
With respect to $(x,t)$, the pair $(R,V)$ has exponent-sum rows $(p, -n)$ and $(\ell, \ell j - N)$, whose determinant is
\begin{equation}\label{eq:unimodular-cyclic}
p(\ell j - N) + \ell n = p \ell j - p N + \ell n = \pm 1.
\end{equation}
In particular, $\gcd(p, n) = 1$.

\emph{Sufficiency.} Assume $\gcd(n, N, M) = 1$. We first find $i \in \Z$ such that $n' := n + p N i$ satisfies $\gcd(n', M) = 1$. For each prime~$q$ dividing~$M$: if $q \mid p N$, then $q \nmid n$ (for if $q \mid n$ and $q \mid p$, this contradicts $\gcd(p,n)=1$, while if $q \mid n$ and $q \mid N$, this contradicts $\gcd(n,N,M)=1$), so $n + p N i \equiv n \not\equiv 0 \pmod q$ for every $i \in \Z$; if $q \nmid p N$, then $p N$ is invertible modulo~$q$, so $n + p N i \not\equiv 0 \pmod q$ holds for all $i$ outside a single residue class modulo~$q$ ($q - 1 \ge 1$ valid residues). By the Chinese remainder theorem across the distinct prime divisors of~$M$ (taking $i = 0$ when $M = 1$), there exists $i \in \Z$ with $\gcd(n', M) = 1$.

Hold $V = (x t^j)^\ell t^{-N}$ in $F(x,t)$. Modulo $\ncl{V}_{F(x,t)}$, the power $t^N = (x t^j)^\ell$ commutes both with $t$ and with $x t^j$, and therefore commutes with $x = (x t^j) t^{-j}$. Hence $(x t^{N i})^p t^{-n'} \equiv x^p t^{p N i - n'} = x^p t^{-n} = R \pmod{\ncl{V}_{F(x,t)}}$. By fixed-donor replacement (which pushes forward from $F(x,t)$ to $G_M$), ordinary moves in $G_M^2$ holding~$V$ replace $R$ by
\[
R' = (x t^{N i})^p t^{-n'}.
\]
Set $X = x t^{N i}$ in $F(x,t)$, so $(X, t)$ is a free basis of $F(x,t)$ and $G_M = F(X,t)/\ncl{t^M}_{F(X,t)}$. Write $V \in F(X,t)$ in this basis; its exponent vector in $(X,t)$ is $(\ell, \ell(j - N i) - N)$, while that of $R'$ is $(p, -n')$, with determinant $p(\ell j - \ell N i - N) + \ell(n + p N i) = p \ell j - p N + \ell n = \pm 1$.

In the quotient $G_M/\ncl{R'}_{G_M}$, we have $X^p = t^{n'}$ and $t^M = 1$. Because $\gcd(n', M) = 1$, $t$ is a power of $t^{n'} = X^p$ in $G_M/\ncl{R'}_{G_M}$, so $t$ commutes with~$X$ and $G_M/\ncl{R'}_{G_M}$ is abelian. By the surjectivity of $\Aut(F(X,t)) \twoheadrightarrow \GL_2(\Z)$~\cite{Nielsen1917}, choose an ordered free basis $(A,B)$ of $F(X,t)$ whose exponent vectors in $(X,t)$ agree, in order, with those of $(R', V)$. Because $V$ and $B$ have identical exponent vectors in $(X,t)$ and $G_M/\ncl{R'}_{G_M}$ is abelian, $V \equiv B \pmod{\ncl{R'}_{G_M}}$, so ordinary moves in $G_M^2$ holding $R'$ replace $(R', V)$ by $(R', B)$. Next, since $(A,B)$ is a free basis of $F(X,t)$, the quotient $F(X,t)/\ncl{B}_{F(X,t)} \cong \langle A\rangle \cong \Z$ is infinite cyclic (hence abelian), and $R'$ and $A$ have identical exponent vectors in $(X,t)$ (hence also in $(A,B)$), so $R' \equiv A \pmod{\ncl{B}_{F(X,t)}}$ already in $F(X,t)$ and a fortiori in $G_M$. Ordinary moves holding~$B$ therefore replace $(R', B)$ by $(A, B)$ in $G_M^2$. Finally, Nielsen's basis theorem~\cite{Nielsen1917} carries the free basis $(A,B)$ by ordinary Nielsen moves (without even using conjugations) to $(X,t) = (x t^{N i}, t)$ and then to $(x,t)$ in $F(x,t)^2$, hence in $G_M^2$.

\emph{Necessity.} Suppose $d := \gcd(n, N, M) > 1$. Reducing~\eqref{eq:unimodular-cyclic} modulo~$d$ gives $p \ell j \equiv \pm 1 \pmod d$, so $\gcd(j, d) = 1$. Quotient $G_M$ further by $t^d = 1$ (valid since $d \mid M$). In $F(x,t)/\ncl{t^d, R, V}$, we have $t^d = 1$, $x^p = t^n = 1$ (since $d \mid n$), and setting $z = x t^j$ gives $z^\ell = t^N = 1$ (since $d \mid N$) while $x^{-1} z = t^j$. Because $\gcd(j,d) = 1$, $t$ is a power of $x^{-1} z$ modulo $t^d = 1$, so $F(x,t)/\ncl{t^d, R, V}$ is isomorphic to the triangle group
\[
\Delta(p, \ell, d) = \bigl\langle x, z \;\big|\; x^p = z^\ell = (x^{-1} z)^d = 1\bigr\rangle \qquad (p, \ell, d \ge 2).
\]
We exhibit a nontrivial projective representation $\Delta(p,\ell,d) \to \PSL_2(\C)$. Set $\lambda = e^{\pi i / p} \in \C^\times$ (so $\lambda \neq \lambda^{-1}$ since $p \ge 2$) and $T = 2\cos(\pi / \ell) \in \R$. Because $\lambda^{-1} - \lambda = -2i\sin(\pi/p) \neq 0$, there is a unique $u \in \C$ solving
\[
\lambda^{-1} u + \lambda(T - u) = 2\cos(\pi / d).
\]
Define $\widetilde{X}, \widetilde{Z} \in \SL_2(\C)$ by
\[
\widetilde{X} = \begin{pmatrix}\lambda & 0\\ 0 & \lambda^{-1}\end{pmatrix}, \qquad
\widetilde{Z} = \begin{pmatrix}u & 1\\ u(T - u) - 1 & T - u\end{pmatrix}.
\]
Here $\det \widetilde{Z} = u(T - u) - (u(T - u) - 1) = 1$ and $\tr \widetilde{Z} = T = 2\cos(\pi/\ell)$, while $\widetilde{X}^{-1} \widetilde{Z}$ has determinant~$1$ and trace $\lambda^{-1} u + \lambda(T - u) = 2\cos(\pi/d)$. For any matrix $W \in \SL_2(\C)$ with $\tr W = 2\cos(\pi/m)$ ($m \ge 2$), when $m > 2$ its eigenvalues $e^{\pm \pi i / m}$ are distinct and satisfy $(e^{\pm \pi i / m})^m = -1$, so $W$ is diagonalizable with $W^m = -I$ and projective order~$m$ in $\PSL_2(\C)$; when $m = 2$, $\tr W = 0$ and Cayley--Hamilton gives $W^2 = -I$, so $W \neq \pm I$ has projective order~$2$. Notice that $\widetilde{Z} \neq \pm I$ even if $\ell = 2$ because its $(1,2)$-entry is~$1$, and $\widetilde{X}^{-1} \widetilde{Z} \neq \pm I$ even if $d = 2$ because its $(1,2)$-entry is $\lambda^{-1} \neq 0$. Consequently, the classes of $\widetilde{X}, \widetilde{Z}, \widetilde{X}^{-1}\widetilde{Z}$ in $\PSL_2(\C)$ satisfy the defining relations of $\Delta(p,\ell,d)$ and have projective orders $p, \ell, d \ge 2$, respectively. Thus $\Delta(p,\ell,d)$ is nontrivial, so $\ncl{R,V}_{G_M} \neq G_M$. Since ordinary moves preserve normal closures and $\ncl{x,t}_{G_M} = G_M$, $(R,V)$ is not Andrews--Curtis equivalent to $(x,t)$ in $G_M^2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pk-cyclic-quotient}]
In Proposition~\ref{prop:common-axis-start}, the free-basis changes~\eqref{eq:ht-basis} fix $t = b$, and every intermediate switch from $P(k)$ to $R_{\mathrm{root}}(k) = (h^2 t^{-(2k-5)},\, (h t^{-1})^3 t^{-(3k-10)})$ is a sequence of ordinary moves in $F^2$ (for $k \in \{2,3\}$, the reduction in Proposition~\ref{prop:common-axis-start} reaches~\eqref{eq:common-axis-root} by exactly the same free-group congruences, since $h^2 \equiv t^{\mp 1}$ still holds modulo $S_k = h^2 t^{\pm 1}$). Pushing those ordinary moves forward along $F \twoheadrightarrow F/\ncl{b^M}_F$ shows that $P(k) \AC (a,b)$ in $(F/\ncl{b^M}_F)^2$ if and only if $R_{\mathrm{root}}(k) \AC (h,t)$ in $(F(h,t)/\ncl{t^M}_{F(h,t)})^2$ (using Nielsen equivalence of the free bases $(a,b)$ and $(h,t)$ of~$F$). Apply Theorem~\ref{thm:cyclic-quotient} with $(p,\ell,j,n,N) = (2,3,-1,2k-5,3k-10)$, noting $2(3)(-1) - 2(3k-10) + 3(2k-5) = -6 + 20 - 15 = -1$ and $\gcd(2k-5, 3k-10, M) = \gcd(k, 5, M)$.
\end{proof}

\section{Torus hubs, basis exhaustion, lifting, and cancellation bounds}\label{sec:hubs}

Throughout Sections~\ref{sec:hubs}--\ref{sec:appendix}, every pair $(r,s) \in F^2$ considered has unimodular exponent-sum matrix ($\det = \pm 1$), a property preserved by switches and free-basis changes. Consequently, whenever a row~$r$ is of torus type $x^p y^{-q}$ ($p,q \ge 2$) in a free basis $(x,y)$, we have $\gcd(p,q) = 1$ and $2 \le p < q$ after exchanging and optionally inverting $(x,y)$.

\subsection{Marked torus quotients and the degree test}\label{subsec:marked-torus}

For coprime integers $2 \le p < q$, define the torus group and its central free-product quotient
\[
G(p,q) = \langle x, y \mid x^p = y^q\rangle, \qquad
H(p,q) = C_p * C_q = \langle \bar{x} \mid \bar{x}^p = 1\rangle * \langle \bar{y} \mid \bar{y}^q = 1\rangle,
\]
with canonical projection $\pi \colon G(p,q) \twoheadrightarrow H(p,q)$. A \emph{hub} $T(p,q; [s])$ consists of a torus relator $x^p y^{-q}$ together with the conjugacy-and-inversion class of its partner~$s$ in $G(p,q)$, taken modulo simultaneous free-basis changes preserving $x^p y^{-q}$ up to conjugacy and inversion.

Define the degree homomorphism $\deg \colon G(p,q) \to \Z$ by $\deg(x) = q$ and $\deg(y) = p$. Then $z := x^p = y^q$ is central in $G(p,q)$ with $\deg(z) = p q \ge 6$, and $\ker\pi = \langle z\rangle$. For any word $w \in F(x,y)$ with exponent-sum vector $(X,Y) = (\exp_x(w), \exp_y(w))$, unimodularity against $(p,-q)$ says precisely that $\deg(w) = q X + p Y = \pm 1$.

\begin{lemma}[Exact free-product and degree test]\label{lem:degree-lift-test}
Let $2 \le p < q$ be coprime and let $s \in G(p,q)$ satisfy $\deg(s) = \pm 1$.
\begin{enumerate}
\item An element $w \in G(p,q)$ is conjugate in $G(p,q)$ to $s^{\pm 1}$ if and only if $\deg(w) = \pm 1$ and $\pi(w)$ is conjugate in $H(p,q)$ to $\pi(s)^{\pm 1}$.
\item The image $\pi(s) \in H(p,q)$ is not conjugate into $C_p$ or $C_q$; its cyclically reduced normal form in $C_p * C_q$ alternates between nontrivial syllables in $C_p \setminus \{1\}$ and $C_q \setminus \{1\}$ and consists of $n \ge 1$ ordered syllable pairs.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Necessity is immediate because $\deg$ and $\pi$ are homomorphisms. Conversely, suppose $\deg(w) = \epsilon \in \{\pm 1\}$ and $\pi(w)$ is conjugate in $H(p,q)$ to $\pi(s)^\delta$ ($\delta \in \{\pm 1\}$). Choose $\delta' \in \{\pm 1\}$ so that $\deg(s^{\delta'}) = \epsilon$. Note that $\deg(u) \bmod p q$ factors through $H(p,q)^{\mathrm{ab}} \cong \Z/pq\Z$; hence $\epsilon \equiv \deg(w) \equiv \deg(s^\delta) \pmod{pq}$. Because $p q \ge 6 > 2$, $+1$ and $-1$ are distinct modulo $p q$, forcing $\delta' = \delta$ and $\deg(w) = \deg(s^\delta)$. Lifting the conjugator from $H(p,q)$ to $G(p,q)$ gives $g w g^{-1} = s^\delta z^r$ for some $r \in \Z$ since $\ker\pi = \langle z\rangle$ is central; applying $\deg$ gives $\deg(w) = \deg(s^\delta) + r p q$, so $r = 0$.

(2) If $\pi(s)$ were conjugate in $H(p,q)$ to $\bar{x}^a$ (respectively $\bar{y}^b$), then $s$ would be conjugate in $G(p,q)$ to $x^a z^r$ of degree $q(a + p r) \equiv 0 \pmod q$ (respectively $y^b z^r$ of degree $p(b + q r) \equiv 0 \pmod p$), contradicting $\deg(s) = \pm 1$ and $2 \le p < q$. Standard free-product normal form~\cite[Chapter~IV, Theorem~1.4]{LS1977} gives the alternating cyclic syllable structure.
\end{proof}

We call the integer $n \ge 1$ in Lemma~\ref{lem:degree-lift-test}(2) the \emph{length} of the cyclic projection $\pi(s)$.

\subsection{Exhaustion of basis types modulo central shears}\label{subsec:basis-exhaustion}

The automorphisms of $F(x,y)$ defined by
\begin{equation}\label{eq:central-shears}
\sigma_1(x) = x y^q,\ \sigma_1(y) = y \qquad \text{and} \qquad
\sigma_0(x) = x,\ \sigma_0(y) = y x^p
\end{equation}
multiply $x$ or $y$ by $z = x^p = y^q$ in $G(p,q)$ and therefore act identically on $H(p,q)$. On exponent vectors $(X,Y) \in \Z^2$ of candidate partners (expressible in a proposed basis $(\xi,\eta)$), restoring $\sigma_1, \sigma_0$ acts by the transpose shear transformations
\begin{equation}\label{eq:vector-shears}
S_1 \colon (X,Y) \longmapsto (X,\, Y + q X), \qquad
S_0 \colon (X,Y) \longmapsto (X + p Y,\, Y).
\end{equation}

\begin{lemma}[Exhaustion of free-basis projections]\label{lem:basis-exhaustion}
Every free basis $(\xi,\eta)$ of $F(x,y)$, up to applying a word in the $H(p,q)$-trivial shears~\eqref{eq:central-shears}, simultaneous conjugation in $F(x,y)$, exchange of $(\xi,\eta)$, and individual inversions $\xi \mapsto \xi^{-1}$, $\eta \mapsto \eta^{-1}$, has one of two forms in ambient letters $\{s,t\} = \{x,y\}$:
\begin{enumerate}
\item \emph{(Axis case.)} $(t,\, s^\epsilon t^j)$ with $\epsilon \in \{\pm 1\}$ and $0 \le j < \ord(t)$ in $H(p,q)$.
\item \emph{(Two-block case.)} $\ord(t) \ge 3$, an integer $\alpha$ satisfies $1 \le \alpha \le \ord(t) - 2$, and $(\xi,\eta) = (U,V)$ is constructed from the adjacent block pair
\begin{equation}\label{eq:adjacent-blocks}
A = s t^\alpha, \qquad B = s t^{\alpha + 1}
\end{equation}
by a finite sequence of positive Euclidean steps
\begin{equation}\label{eq:euclidean-steps}
(U,V) \longmapsto (U V, V) \qquad \text{or} \qquad (U,V) \longmapsto (U, V U),
\end{equation}
ordered so that $\det(\exp_A,\exp_B)(U,V) = +1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Represent the basis $(\xi,\eta)$ by its $2 \times 2$ exponent-sum matrix $M = \bigl(\begin{smallmatrix}x_1 & x_2\\ y_1 & y_2\end{smallmatrix}\bigr) \in \GL_2(\Z)$ in $(x,y)$, and apply the shears~\eqref{eq:central-shears} (which act on rows of~$M$ by adding multiples of $p(\text{row } 2)$ to row~$1$ or $q(\text{row } 1)$ to row~$2$) so as to minimize $|x_1| + |x_2| + |y_1| + |y_2|$.

If one of the four entries vanishes, unimodularity forces that column to be $(0, \pm 1)^{\mathsf{T}}$ or $(\pm 1, 0)^{\mathsf{T}}$ and the opposite entry of the other column to be $\epsilon = \pm 1$. Denoting the pure-coordinate ambient generator by~$t$ and the other by~$s$, optional inversion of the axis column and exchange of columns yield exponent matrix $\bigl(\begin{smallmatrix}0 & \epsilon\\ 1 & j\end{smallmatrix}\bigr)$ in $(s,t)$, and reducing $j$ modulo $\ord(t)$ by a $t$-shear leaves the image in $H(p,q)$ unchanged. By Nielsen's rank-two kernel theorem~\cite{Nielsen1917}, \cite[Theorem~3.1]{BMV2007}, two ordered bases of $F_2$ have the same exponent matrix if and only if they are simultaneously conjugate, giving~(1).

Assume now that all four entries of~$M$ are nonzero. Choose the ambient assignment $\{s,t\} = \{x,y\}$ so that $|s_1| + |s_2| \le |t_1| + |t_2|$, and invert individual columns so that $s_1, s_2 > 0$. Because $|s_1 t_2 - s_2 t_1| = 1$ with $s_1, s_2 \ge 1$, the entries $t_1, t_2$ must have the same sign (opposite signs would give $|s_1 t_2 - s_2 t_1| = s_1 |t_2| + s_2 |t_1| \ge 2$). Set $m = \ord(t)$. The slopes $\rho_i=|t_i|/s_i$ cannot straddle an integer strictly: such an integer $z$ would give $s_1 s_2|\rho_1-\rho_2|\ge s_1+s_2>1$. If one slope were at least $m$, the other would also be at least $m$ or one would equal $m$. In the latter case a slope below $m$ is at least $m-1$. In all cases subtracting $m$ from both absolute slopes would then strictly decrease the weighted sum of their absolute values (since $m-1\ge m/2$). This contradicts minimality. Thus $|t_i|<ms_i$ for both indices. Comparing with that same shear now gives $|t_1|+|t_2|\le m(s_1+s_2)-(|t_1|+|t_2|)$, so
\[
1 \le \frac{|t_1| + |t_2|}{s_1 + s_2} \le \frac{m}{2}.
\]
The weighted mean is strictly between two different slopes. The no-straddling property thus gives $1\le\rho_i\le m-1$ and excludes $m=2$. The slopes lie in some $[\alpha_0,\alpha_0+1]$ with $1\le\alpha_0\le m-2$. For positive $t_i$ take $\alpha=\alpha_0$. For negative $t_i$ apply $t_i\mapsto t_i+ms_i$ and take $\alpha=m-1-\alpha_0$.

In either case, both columns of the resulting basis matrix are nonnegative integer linear combinations of $\exp(A) = (1,\alpha)^{\mathsf{T}}$ and $\exp(B) = (1,\alpha+1)^{\mathsf{T}}$ whose block-coordinate matrix $M_{A,B} \in \mathrm{M}_2(\Z_{\ge 0})$ has determinant~$\pm 1$. Exchanging the two columns if necessary so that $\det M_{A,B} = +1$, the subtractive Euclidean algorithm factors $M_{A,B}$ uniquely as a product of $\bigl(\begin{smallmatrix}1 & 1\\ 0 & 1\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix}1 & 0\\ 1 & 1\end{smallmatrix}\bigr)$, constructing a positive block basis $(U,V)$ from $(A,B)$ by~\eqref{eq:euclidean-steps} with the same exponent matrix in $(s,t)$ as $(\xi,\eta)$~\cite[Theorem~3.2 and Corollary~3.3, p.~331]{KR2007}. Rank-two Nielsen uniqueness~\cite[Theorem~3.1]{BMV2007} then identifies $(\xi,\eta)$ with $(U,V)$ up to simultaneous conjugation in $F(x,y)$.
\end{proof}

\subsection{Both lifts, boundary ties, and the nine-matrix rule}\label{subsec:nine-matrix-lifts}

Given a candidate word matching $\pi(s)^{\pm 1}$ in $H(p,q)$ in one of the reduced basis images of Lemma~\ref{lem:basis-exhaustion}, let $w = (X,Y) \in \Z^2$ be its exponent vector in $(x,y)$ \emph{before} restoring the inverse central shears. Restoring an $H(p,q)$-trivial shear applies a sequence of transformations from $\langle S_0, S_1\rangle$ in~\eqref{eq:vector-shears}; by Lemma~\ref{lem:degree-lift-test}(1), a restored basis record lifts the candidate to an actual partner in $G(p,q)$ if and only if the transformed vector $(X',Y')$ satisfies $|q X' + p Y'| = 1$.

\begin{lemma}[Nine-matrix lifting rule and $(2,3)$ multiplicity]\label{lem:nine-matrix-lifts}
Let $2 \le p < q$ be coprime and let $w = (X_0, Y_0) \in \Z^2$ satisfy $q X_0 + p Y_0 \equiv \pm 1 \pmod{pq}$. Reduce $w$ iteratively by replacing $X \mapsto X - p Y k$ whenever $2|X| > p|Y|$ and $Y \mapsto Y - q X k$ whenever $2|Y| > q|X|$ (choosing a nearest integer~$k$ at each strict decrease of $|X| + |Y|$) until reaching a matrix $L \in \langle S_0, S_1\rangle$ whose image $(X,Y) = L w$ satisfies
\begin{equation}\label{eq:reduced-region}
2|X| \le p|Y| \qquad \text{and} \qquad 2|Y| \le q|X|.
\end{equation}
\begin{enumerate}
\item Throughout the orbit $\langle S_0, S_1\rangle w$, one has $\gcd(X',p) = \gcd(Y',q) = 1$.
\item Every matrix $V \in \langle S_0, S_1\rangle$ satisfying $|q X' + p Y'| = 1$ for $(X',Y') = V w$ belongs to the nine-element candidate set
\begin{equation}\label{eq:nine-matrices}
\mathcal{L}_9(L) = \{L\} \;\cup\; \{S_0^\epsilon L,\, S_1^\epsilon L : \epsilon \in \{\pm 1\}\} \;\cup\; \{S_1^{\epsilon_1} S_0^{\epsilon_0} L : \epsilon_0, \epsilon_1 \in \{\pm 1\}\}.
\end{equation}
\item The number of matrices $V \in \langle S_0, S_1\rangle$ with $|q X' + p Y'| = 1$ is at most~$1$, except precisely when $(p,q) = (2,3)$ and the reduced point $(X,Y) = L w$ satisfies $|X| = |Y| = 1$, in which case there are exactly~$2$ such matrices (for example $(1,-1) \xrightarrow{S_0} (-1,-1) \xrightarrow{S_1^{-1}} (-1,2)$, both endpoints having degree $+1$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every $V \in \langle S_0, S_1\rangle$ preserves $q X' + p Y' \bmod p q$, so $q X' + p Y' \equiv \pm 1 \pmod{pq}$, forcing $\gcd(X',p) = \gcd(Y',q) = 1$ (in particular $X' \neq 0$ and $Y' \neq 0$).

(2)--(3) Define the two strict exterior regions $\mathcal{E}_0 = \{(a,b) \in \Z^2 : 2|a| > p|b|\}$ and $\mathcal{E}_1 = \{(a,b) \in \Z^2 : 2|b| > q|a|\}$. Because $p q \ge 6 > 4$, $\mathcal{E}_0 \cap \mathcal{E}_1 = \emptyset$. Observe how nonzero powers $S_0^k$ and $S_1^k$ ($k \neq 0$) move points relative to~\eqref{eq:reduced-region}:
\begin{itemize}
\item If $(a,b)$ satisfies $2|a| \le p|b|$ with $b \neq 0$, then $|a + k p b| \ge |k| p |b| - |a| \ge (|k| - \tfrac{1}{2})p|b| \ge \tfrac{1}{2}p|b|$, with strict inequality ($S_0^k(a,b) \in \mathcal{E}_0$) unless $|k| = 1$, $2|a| = p|b|$, and $a, k b$ have opposite signs (which maps $(a,b)$ to $(-a,b)$, still on the boundary $2|a| = p|b|$).
\item If $(a,b) \in \mathcal{E}_0$, then $|b + k q a| \ge |k| q |a| - |b| > (|k| q - \tfrac{2}{p})|a| \ge (q - 1)|a| > \tfrac{q}{2}|a|$ (since $q \ge 3$), so $S_1^k(a,b) \in \mathcal{E}_1$ strictly, with $|b'| > |b|$. Symmetrically, if $(a,b) \in \mathcal{E}_1$, then for every $k \neq 0$, $|a + k p b| \ge |k| p |b| - |a| > (|k| p - \tfrac{2}{q})|b| > \tfrac{p}{2}|b|$ (since $p \ge 2$ and $q \ge 3$ give $p - \tfrac{2}{q} \ge \tfrac{4}{3} > 1 = \tfrac{p}{2}$ at $p=2$, and $p - \tfrac{2}{q} > p - 1 > \tfrac{p}{2}$ for $p \ge 3$), so $S_0^k(a,b) \in \mathcal{E}_0$ strictly, with $|a'| > |a|$.
\end{itemize}
For the lift question we may assume $\gcd(a,b)=1$ throughout, since otherwise no vector in the orbit has unit degree. The boundary $2|b|=q|a|$ would imply $q\mid2$ by $\gcd(b,q)=1$. Similarly $2|a|=p|b|$ forces $p=2$ and $|a|=|b|=1$. Therefore any alternating word of nonzero powers starting in the reduced region enters the exterior at once, except for a possible first reversal of the first coordinate at that boundary. After the reversal a nontrivial second power enters the exterior too. Subsequent alternating powers stay exterior. This argument applies to matrices, since we can combine adjacent powers of the same shear in any word.

Now examine any genuine degree-$\pm 1$ vector $(X',Y')$: because $2 \le p < q$ and $X', Y' \neq 0$, $|q X' + p Y'| = 1$ forces $X' Y' < 0$ and
\begin{equation}\label{eq:deg-one-shape}
\bigl|q|X'| - p|Y'|\bigr| = 1.
\end{equation}
From~\eqref{eq:deg-one-shape}, $p|Y'| \ge q|X'| - 1 \ge 3|X'| - 1 \ge 2|X'|$ (strict whenever $|X'| \ge 2$ or $q \ge 4$), so $(X',Y') \notin \mathcal{E}_0$ always. As for the second inequality in~\eqref{eq:reduced-region}:
\begin{itemize}
\item If $p \ge 3$, then $q|X'| \ge p|Y'| - 1 \ge 3|Y'| - 1 \ge 2|Y'|$ (with equality $3|Y'|-1=2|Y'|$ only at $|Y'|=1$, where $q|X'| = p \pm 1 \ge 2 = 2|Y'|$, and as shown above $q|X'| = 2|Y'|$ cannot occur), so $(X',Y')$ lies strictly inside~\eqref{eq:reduced-region}. By the ping-pong uniqueness just proved, $(X',Y')$ must equal $(X,Y) = L w$ itself (at most one lift).
\item If $p = 2$ (so $q \ge 3$ is odd), $(X',Y') \notin \mathcal{E}_0$ still holds, while $2|Y'| = q|X'| \pm 1$, so $(X',Y')$ either satisfies~\eqref{eq:reduced-region} (when $2|Y'| = q|X'| - 1$) or lies in $\mathcal{E}_1$ (when $2|Y'| = q|X'| + 1$). In the latter case, since $X' Y' < 0$, applying $S_1$ replaces $Y'$ by $Y'' = Y' + q X'$ with $|Y''| = q|X'| - |Y'| = \tfrac{q|X'| - 1}{2} < \tfrac{q}{2}|X'|$, while $2|Y''| = q|X'| - 1 \ge 3|X'| - 1 \ge 2|X'|$ for all $|X'| \ge 1$ and $q \ge 3$. Thus a single shear $S_1$ maps $(X',Y')$ directly into~\eqref{eq:reduced-region}.
\end{itemize}
Thus every lift is a reduced point or, when $p=2$, its image by $S_1^{-1}$. Applying the preceding word argument to the matrix carrying $Lw$ to that reduced point gives~\eqref{eq:nine-matrices}. Away from a boundary there is at most one lift: for $p=2$ the possible degrees from a single reduced point are $2Y+qX$ and $2Y-qX$, differing by $2qX$ of absolute value greater than two. At $p=2$ with $|X|=|Y|=1$, the two reduced points have first coordinates $\pm1$ and common second coordinate $Y$. The only possible absolute degrees are $q-2$ and $q+2$. Precisely for $q=3$ there are two solutions. If $(X,Y)=\epsilon(1,-1)$ they are $L,S_1^{-1}S_0L$, and if $(X,Y)=\epsilon(1,1)$ they are $S_0^{-1}L,S_1^{-1}L$, for either sign $\epsilon$.
\end{proof}

\subsection{Syllable cancellation and finite length bounds}\label{subsec:cancellation-bounds}

Let $(U,V)$ be a two-block basis constructed from $(A,B) = (s t^\alpha, s t^{\alpha+1})$ ($1 \le \alpha \le \ord(t)-2$) by~\eqref{eq:euclidean-steps}, and measure block lengths $a = |U| \ge 1$, $b = |V| \ge 1$ in $\{A,B\}$ (so $\gcd(a,b) = 1$). Write $W^{\mathrm{rev}}$ for the block-reversal of a word~$W$ in $\{A,B\}$.

\begin{lemma}[Common-tail cancellation and search bounds]\label{lem:cancellation-bounds}
\begin{enumerate}
\item There is a palindrome~$D$ of block length $a + b - 2$ in $\{A,B\}$ such that
\begin{equation}\label{eq:common-tail}
U V = A B D \qquad \text{and} \qquad V U = B A D,
\end{equation}
and $D U = U^{\mathrm{rev}} D$, $D V = V^{\mathrm{rev}} D$. Every left-infinite product in $\{U,V\}$ ending in~$U$ has block suffix $A D$, and every one ending in~$V$ has block suffix $B D$. When $b = |V| \ge 2$, $V = B A C$ for a palindrome~$C$ of block length $b - 2$, and $U V U^{-1} = A B C$.
\item For coprime $u, v \ge 2$, $U^u V^v$ has cyclic projection length $u a + v b$ in $H(p,q)$, whereas $U^u V^{-v}$ falls into three exhaustive cases:
\begin{itemize}
\item \emph{Case~F} ($(u-1)a \ge b$ and $(v-1)b \ge a$): exact length $(u-2)a + (v-2)b + 2$, with two end-junction $t$-exponents equal to~$-1$ in this orientation and both signs $\pm 1$ of the $s$-letter surviving.
\item \emph{Case~C} ($b \ge (u-1)a + 2$ or $a \ge (v-1)b + 2$): exact length $|v b - u a|$, whose cyclic word up to inversion is the prefix of length $|v b - u a|$ of the longer periodic block word $V^\infty$ or $U^\infty$.
\item \emph{Case~B} ($b = (u-1)a + 1$ or $a = (v-1)b + 1$): pre-collapse length $d_0 = |v b - u a|$, consisting for $b = (u-1)a + 1$ (where $U = A B^{a-1}$, $V = B U^{u-1}$) of the single exceptional block $s t^{\alpha+2}$ followed by blocks $2,\dots,d_0$ of $V^\infty$ (or $s t^{\alpha-1}$ in the symmetric branch $a = (v-1)b + 1$). If the exceptional $t$-exponent vanishes modulo $\ord(t)$, adjacent $s$-letters merge, reducing the length by~$1$ when $\ord(s) > 2$ and by~$2$ when $\ord(s) = 2$; in every collapsed Case~B word, all surviving $t$-exponents have representatives of absolute value at most~$4$.
\end{itemize}
In all torus cases ($U^u V^v$ and F, C, B of $U^u V^{-v}$), matching a target of length~$n$ implies
\begin{equation}\label{eq:torus-bounds}
a + b \le 3(n + 2), \qquad (u - 2)a \le n + 2, \qquad (v - 2)b \le n + 2.
\end{equation}
\item Every primitive candidate in $(U,V)$ may be accompanied by a shortened complement of block length at most its own block length~$n$. Every consecutive Baumslag--Solitar candidate $Z^{\pm 1} E^m Z^{\mp 1} E^{-(m+1)}$ ($m \ge 1$) may be normalized up to conjugacy via $Z \mapsto Z E^i$ so that $|Z| \le |E|$ in blocks, and its cyclic projection in $H(p,q)$ has exact length
\begin{equation}\label{eq:bs-length}
(2m - 1)|E| + 2
\end{equation}
(equal to $2m + 1$ when $|E| = 1$, and also equal to $2m + 1$ in the axis case when $Z$ is the axis generator and $E = s^\epsilon t^j$ with $j \not\equiv 0 \pmod{\ord(t)}$, whereas $E$ itself can never lie on an axis for a degree-$\pm 1$ word).
\item An axis torus candidate $(s^\epsilon t^j)^v t^{-i}$ ($j \not\equiv 0 \pmod{\ord(t)}$, $v \ge 2$) has cyclic length~$v$ when $j - i \not\equiv 0 \pmod{\ord(t)}$, length $v - 1$ when $j \equiv i \pmod{\ord(t)}$ and $\ord(s) > 2$, and length $v - 2$ when $j \equiv i \pmod{\ord(t)}$ and $\ord(s) = 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At the initial pair $(A,B)$, take $D$ empty ($|D|=0$). Under $(U,V) \mapsto (U',V) = (U V, V)$, put $D' = D V$. By induction $D^{\mathrm{rev}} = D$ and $D V = V^{\mathrm{rev}} D$, so $(D')^{\mathrm{rev}} = V^{\mathrm{rev}} D^{\mathrm{rev}} = V^{\mathrm{rev}} D = D V = D'$, $U' V = (U V) V = A B D V = A B D'$, $V U' = V U V = B A D V = B A D'$, $D' V = D V^2 = V^{\mathrm{rev}} D V = V^{\mathrm{rev}} D'$, and $(U')^{\mathrm{rev}} D' = V^{\mathrm{rev}} U^{\mathrm{rev}} D V = V^{\mathrm{rev}} D U V = D V U V = D' U'$. The step $(U,V) \mapsto (U, V U)$ with $D'' = D U$ is symmetric. For the suffix assertion use induction on the same steps. In the new alphabet $(UV,V)$ an ending $UV$ appends $V$ to an old product ending in $U$. A final standalone $V$ appends $V$ to an old product ending in $V$, since both new letters end in $V$. This gives $ADV$ and $BDV$, as required. The other step exchanges the roles. At the last creation $V=V_0U_0$, identity~\eqref{eq:common-tail} for the preceding pair gives $V=BAC$ and $U_0V_0=ABC$ with $C$ its palindromic tail. Thus $U_0 V U_0^{-1}=ABC$, unchanged by all later replacements $U\mapsto UV$.

(2) Because $1 \le \alpha \le \ord(t) - 2$, every block in $\{A,B\}$ has nonzero $t$-residue modulo $\ord(t)$, so $U^u V^v$ is cyclically reduced of length $u a + v b$. Now consider $U^u V^{-v}$:
\begin{itemize}
\item \emph{Case~F} ($(u-1)a \ge b$, $(v-1)b \ge a$). Here $\min(u a, v b) \ge a + b$, so $U^u$ ends in $A D$ and begins with~$A$, while $V^v$ ends in $B D$ and begins with~$B$. At the internal junction $U^u \cdot V^{-v}$, $D \cdot D^{-1}$ ($a + b - 2$ blocks) cancels and leaves $A B^{-1} = (s t^\alpha)(t^{-(\alpha+1)} s^{-1}) = s t^{-1} s^{-1}$. At the cyclic junction $V^{-v} \cdot U^u$, $B^{-1} A = t^{-(\alpha+1)} s^{-1} s t^\alpha = t^{-1}$ cancels a single $(s^{-1}, s)$ pair. No $t$-exponent vanishes modulo $\ord(t) \ge 3$. Thus $(u-1)a - b + 1 \ge 1$ positive $s$-syllables and $(v-1)b - a + 1 \ge 1$ negative $s^{-1}$-syllables survive, giving exact length $(u-2)a + (v-2)b + 2$ with both signs of~$s$ present and both junction $t$-exponents equal to~$-1$.
\item \emph{Case~C} ($b \ge (u-1)a + 2$, symmetric to $a \ge (v-1)b + 2$). Here $u a \le a + b - 2 = |D|$. Since $V U^u$ has suffix $A D$ and also ends in $U^u$ of length $u a \le |D|$, $U^u$ is a suffix of~$D$. Because $V^v$ ($v \ge 2$) ends in $B D$, $V^v$ also ends in $U^u$. Cancelling $U^{-u}$ in $V^v U^{-u} = (U^u V^{-v})^{-1}$ leaves the prefix of $V^v$ of length $v b - u a \ge 2$, which is positive in $\{A,B\}$ and hence cyclically reduced in $H(p,q)$.
\item \emph{Case~B} ($b = (u-1)a + 1$, symmetric to $a = (v-1)b + 1$). Euclidean subtraction gives $U = A B^{a-1}$ and $V = B U^{u-1}$, with $d_0 = v b - u a = ((u-1)(v-1)-1)a + v \ge 3$ (as $\gcd(u,v)=1$ and $u,v \ge 2$ imply $(u-1)(v-1) \ge 2$). Here $u a = a + b - 1 = |A D| = |B D|$, so $U^u = A D$ while $V^v$ ends in $B D$. Cancelling~$D$ in $V^v U^{-u}$ leaves the prefix of $V^v$ of length $d_0 + 1$ (ending in~$B$) multiplied by $A^{-1}$; at the cyclic junction with the first block~$B$ of $V^v$, $B A^{-1} B = (s t^{\alpha+1})(t^{-\alpha} s^{-1})(s t^{\alpha+1}) = s t^{\alpha+2}$, followed by positions $2,\dots,d_0$ of $V^\infty$. Because $V = B U^{u-1}$ and $U = A B^{a-1}$, block~$2$ of $V^\infty$ is~$A$, and block~$d_0$ of $V^v$ since $d_0=(v-1)b+1-a$ is the first position of the final $U$ of $V^{v-1}$. Hence if $\alpha + 2 \equiv 0 \pmod{\ord(t)}$ (i.e.\ $\alpha = \ord(t) - 2$, so $t^\alpha \equiv t^{-2}$ and $t^{\alpha+1} \equiv t^{-1}$), $s t^{\alpha+2}$ collapses to~$s$ and merges with block~$2$ to $s^2 t^{-2}$ (loss of~$1$ syllable pair) when $\ord(s) > 2$; when $\ord(s) = 2$, $s^2 = 1$ merges the two flanking $t^\alpha$-powers of blocks~$d_0$ and~$2$ into $t^{2\alpha} \equiv t^{-4} \pmod{\ord(t)}$ (loss of~$2$ syllable pairs), which cannot vanish because $\gcd(2,\ord(t)) = 1$ and $\ord(t) \ge 3$ exclude $\ord(t) \mid 4$. Symmetrically, at $a = (v-1)b + 1$ and $\alpha = 1$, both flanking blocks are $B = s t^2$, merging to $t^4$ when $\ord(s)=2$. In every collapsed Case~B word, all surviving $t$-exponents lie in $\{\pm 1, \pm 2, \pm 4\}$.
\end{itemize}

To verify~\eqref{eq:torus-bounds} for target length~$n$: for $U^u V^v$, $u a + v b = n$ immediately implies~\eqref{eq:torus-bounds}. In Case~F, $(u-2)a + (v-2)b + 2 = n$ gives $(u-2)a \le n - 2$ and $(v-2)b \le n - 2$; if $u,v \ge 3$ then $a + b \le (u-2)a + (v-2)b = n - 2$, while if $u = 2$ (so $v \ge 3$ by $\gcd(u,v)=1$) then $a \le (v-1)b \le 2(v-2)b = 2(n-2)$, giving $a + b \le 3(n-2) < 3(n+2)$, and symmetrically for $v = 2$. In Cases~B and~C, assume by symmetry $b = (u-1)a + r$ with $r \ge 1$; then
\[
((u-1)(v-1) - 1)a + v r = v b - u a \le n + 2.
\]
Since $(u-1)(v-1) - 1 \ge 1$ and $v \ge 2$, this quantity bounds $a$, $(u-2)a$ (as $u - 2 \le (u-1)(v-1) - 1$), $b/2$ (since $b = (u-1)a + r \le 2((u-1)(v-1)-1)a + 2r \le 2(n+2)$), and $(v-2)b$ (as $(v-2)((u-1)a + r) = ((u-1)(v-2))a + (v-2)r \le ((u-1)(v-1)-1)a + v r$ because $u - 1 \ge 1$), yielding $a + b \le 3(n+2)$.

(3) In a positive block pair, undo terminal steps extending the complement $Z$ by the retained letter $E$ until $|Z|\le |E|$. Substitution $Z\mapsto ZE^i$ preserves $ZE^mZ^{-1}E^{-(m+1)}$ and conjugates the opposite-orientation word by $E^{-i}$. Reversing the sign of $E$ only inverts the word up to cyclic order. This explains why the two orientations suffice. For $|E|=1$ the other block is $Et^{\pm1}$, so removing $E$ on the left up to conjugacy reduces to the axis calculation below.

For $|E|=b\ge2$ use $E=V=BAC$, $Z=U$ (or interchange the block names). Up to conjugacy the two words are
\[
 (ABC)^m(BAC)^{-(m+1)},\qquad (BAC)^m(ABC)^{-(m+1)}.
\]
At the internal junction cancel the single $CC^{-1}$, leaving $BA^{-1}=st s^{-1}$ in the first orientation and $AB^{-1}=st^{-1}s^{-1}$ in the second. At the cyclic junction $B^{-1}A=t^{-1}$ or $A^{-1}B=t$ cancels one pair of opposite $s$-letters. All other block powers are nonzero, so $(2m+1)b-2(b-2)-2=(2m-1)b+2$ remains. Both signs of $s$ survive and the two junctions are opposite units.

For the axis calculation take $Z=t^\delta$, $\delta=\pm1$, $E=s^\epsilon t^j$ with $j$ nonzero modulo $\ord(t)$. Between $E^m$ and $E^{-(m+1)}$ the power $t^jt^{-\delta}t^{-j}$ is $t^{-\delta}$, with $t^\delta$ at the cyclic junction. This gives $2m+1$ pairs. If $E$ projects into a factor, its degree, hence also that of the BS word, is divisible by the other order. An axis primitive has at most one pair.

(4) Expanding $(s^\epsilon t^j)^v t^{-i} = (s^\epsilon t^j)^{v-1} s^\epsilon t^{j-i}$ gives $v$ alternating syllable pairs if $j \not\equiv i \pmod{\ord(t)}$. If $j \equiv i \pmod{\ord(t)}$, the last $s^\epsilon$ merges with the initial $s^\epsilon$ to $s^{2\epsilon}$, giving length $v - 1$ when $\ord(s) > 2$ and length $v - 2$ (with merged $t$-power $t^{2j}$, nonzero since $\gcd(2,\ord(t))=1$) when $\ord(s) = 2$. We assign length zero to a word conjugate into a factor, including the cancellation with $v=2$ and $\ord(s)=2$. For $j\equiv0$ the image has length at most one. All hubs used below have at least two pairs.
\end{proof}

\section{The three trefoil hubs for \texorpdfstring{$k \ge 8$}{k >= 8}}\label{sec:trefoil-hubs}

At a trefoil hub $(p,q) = (2,3)$, write $H(2,3) = \langle h \mid h^2 = 1\rangle * \langle g \mid g^3 = 1\rangle$ and set
\[
R = h g, \qquad L = h g^2 = h g^{-1}.
\]
Because $h^2 = g^3 = 1$, inversion of a cyclic word in $\{R,L\}$ reverses the order of its blocks and exchanges $R \leftrightarrow L$; we denote this involution by $W \mapsto W^*$. Since $\ord(h) = 2$ and $\ord(g) = 3$, Lemma~\ref{lem:basis-exhaustion}(2) fixes $t = g$, $s = h$, and $\alpha = 1$, so the two-block construction starts uniquely from $(A,B) = (R,L)$. Once both basis words $U, V$ are mixed (i.e.\ $a, b \ge 2$, starting from $(R L R^c, L R^c)$ or $(R L^c, L R L^c)$), one of the two letters $\{R,L\}$ is isolated in every positive cyclic word in $\{U,V\}$ (and in $U^\infty, V^\infty$), while all maximal runs of the other letter have lengths in $\{c, c+1\}$ for a single integer $c \ge 1$; this common run restriction is preserved by every step~\eqref{eq:euclidean-steps}.

Throughout this section we assume $k \ge 8$ with $5 \nmid k$ and analyze the three cyclic projection classes
\begin{equation}\label{eq:three-trefoil-classes}
K_1 = R^k L^{k-5}, \qquad
K_2 = R^5 (R L)^{k-5}, \qquad
K_3 = R^2 L^2 R (R L)^{k-2}.
\end{equation}
Each of $K_1, K_2, K_3$ is invariant under block reversal up to cyclic rotation, so the mirror symmetry exchanging $R \leftrightarrow L$ and $(U,V;u,v) \mapsto (V',U';v,u)$ maps solutions for $K_i$ bijectively to solutions for $K_i$ (or $K_i^*$ when read in reversed orientation). Moreover, no primitive candidate in $\{R,L\}$ can match $K_1, K_2,$ or $K_3$: an unmixed primitive is $R$ or $L$ (length~$1$), while any mixed primitive word $U$ or $V$ obeys the common run restriction (one letter isolated and the other in runs of lengths $\{c,c+1\}$), whereas $K_1$ has both runs of length $\ge k - 5 \ge 3$, $K_2 = R^6 L (R L)^{k-6}$ has an $R$-run of length~$6$ alongside internal $R$-runs of length~$1$, and $K_3 = R^2 L^2 R^2 L (R L)^{k-3}$ contains both $R^2$ and $L^2$ (neither letter isolated).

\subsection{Determinant identities in Case~F}\label{subsec:det-identities}

Let $(U,V)$ be a block basis in $(R,L)$ with $a = |U|$, $b = |V|$, $d = \#L(U)$, $e = \#L(V)$, and positive block orientation $a e - b d = 1$. In Case~F of $U^u V^{-v}$ ($r := u - 1 \ge 1$, $s := v - 1 \ge 1$, $P := r a - b \ge 0$, $Q := s b - a \ge 0$, $\Delta := r s - 1 \ge 1$), using $h^2 = 1$ in Lemma~\ref{lem:cancellation-bounds}(2) writes the cyclic class of $U^u V^{-v}$ explicitly as
\begin{equation}\label{eq:trefoil-F-word}
L\, A_0\, L\, B_0^*,
\end{equation}
where $A_0$ is the segment of length~$P$ starting at block~$2$ of $U^\infty$, and $B_0$ is the segment of length~$Q$ starting at block~$2$ of $V^\infty$. Because $U^u$ begins with~$R$, ends with $R D$, and leaves $A_0$ in between, while $V^v$ begins with~$L$, ends with $L D$, and leaves $B_0$ in between, subtracting the end-blocks and shared~$D$ via $\#L(U V) = d + e = 1 + \#L(D)$ gives
\begin{align*}
\#L(A_0) &= u d - (d + e - 1) = r d - e + 1,\\
\#L(B_0) &= v e - 2 - (d + e - 1) = s e - d - 1.
\end{align*}
Solving these two linear equations for $(d,e)$ and $(a,b)$ and substituting $a e - b d = 1$ yields
\begin{equation}\label{eq:F-det-id}
\begin{gathered}
\Delta = P\bigl(\#L(B_0) + 1\bigr) - Q\bigl(\#L(A_0) - 1\bigr),\\
a = \frac{s P + Q}{\Delta}, \qquad b = \frac{r Q + P}{\Delta}.
\end{gathered}
\end{equation}

\subsection{Pure members and Case~B}\label{subsec:pure-and-B}

An axis torus candidate has at most one exceptional letter in a power of $R$ or $L$. For the $g$-axis the gaps are all equal except possibly the last, or after collapse one doubled gap. For the $h$-axis the $g$-letters are equal, except that two merge on collapse. Each target has at least two letters of each kind.

For positive products $U^u V^v$, two mixed words cannot occur by the common run restriction, leaving $U = R$, $V = L R^c$ ($c \ge 0$) and its mirror $U = R L^c$, $V = L$. Testing $R^u (L R^c)^v$ (and mirrors) against~\eqref{eq:three-trefoil-classes} yields exactly~$2$ candidates at $K_1$ ($c = 0$: $R^k L^{k-5}$ and $R^{k-5} L^k$), $2$ candidates at $K_2$ ($c = 1$, $(u,v) = (5, k-5)$ and mirror), and $0$ at $K_3$.

In Case~F with one pure member $U = R$, $V = L R^c$ ($c \ge 0$),~\eqref{eq:trefoil-F-word} gives
\begin{equation}\label{eq:pure-F}
L R^{u - c - 2} L (L^c R)^{v - 2} L^c.
\end{equation}
Write $d=u-c-2\ge0$. For $c=0$ there are at most two $L$'s. For $c>0,v=2$ there is just $R^d L^{c+2}$ up to cyclic order, giving $u=2k-5$ and $c=k-7,k-2$ at $K_1$. For $c>0,v>2,d=0$ all $R$'s are isolated and the joined $L$-run has length $2c+2$ with all others of length $c$. This cannot give a six and ones. For $c>0,v>2,d>0$ the $L$-runs have lengths $c+1,c+1$ and $v-3$ copies of $c$, with $R$-runs of lengths $d$ and $v-2$ copies of one. Thus there is no match at $K_2$ in either orientation. At $K_3^*$ the two double $L$-runs force $c=1$, the double $R$ forces $d=2$, and counting gives $u=5,v=k$. The displayed word then matches, as does its mirror. The counts at the three hubs including mirrors are $4,0,2$.

In Case~B, the $g$-power of the exceptional block $h g^3$ vanishes and the two adjacent $h$ letters cancel in $H(2,3)$. For $b = (u-1)a + 1$ with $U = R L^c$ ($c = a - 1 \ge 0$), $V = L U^{u-1}$, explicit cancellation gives up to cyclic rotation and inversion
\begin{gather*}
L^{c+1}(R L^c)^{u-2}\bigl(L(R L^c)^{u-1}\bigr)^{v-3} L(R L^c)^{u-2} \qquad (v \ge 3),\\
L^{c+1}(R L^c)^{u-3} \qquad (v = 2),
\end{gather*}
together with the $R \leftrightarrow L$ mirror for $a = (v-1)b + 1$. For $c\ge1$ all $R$'s are isolated. To match $K_2^*$ there must be at least three $R$'s, ordinary $L$-runs of length $c$ or $c+1$ and one joined run of length at most $2c+3$. A run of one requires $c=1$, which gives at most five. For $c=0$ and $v=2$ there is just one $L$. For $v\ge3,u\ge3$ the $L$'s are isolated and the $R$-runs have lengths $u-2,u-1$. At $u=2$, after deleting the empty end powers in the displayed formula, one obtains $L(LR)^{v-3}L$, pure or with a run of three and the remaining $L$'s isolated. None matches.

\subsection{Mixed Case~F, Case~C, and Baumslag--Solitar exclusion}\label{subsec:mixed-and-bs}

In mixed Case~F ($a, b \ge 2$), $P = r a - b \ge 1$ and $Q = s b - a \ge 1$ strictly (as $r a = b$ or $s b = a$ with $\gcd(a,b)=1$ would force $a = 1$ or $b = 1$). Notice also that $U$ starts with $R L$, so $A_0$ begins with~$L$, and $V$ starts with $L R$, so $B_0$ begins with~$R$ and $B_0^*$ ends with~$L$.

\begin{itemize}
\item \emph{Mixed Case~F at $K_1$.} Up to mirror symmetry, all $R$'s of the target $R^x L^y$ ($\{x,y\} = \{k, k-5\}$, $x,y \ge 3$) must lie inside one factor, which we take to be $A_0$. Its long $R$-run forces isolation of $L$ in the common run restriction. Since $A_0$ begins with~$L$ and $L$'s are isolated in $(U,V)$, we have $A_0 = L R^x L^\epsilon$ and $B_0 = R^{y - 3 - \epsilon}$ with $\epsilon \in \{0,1\}$. Here $P = x + 1 + \epsilon$, $Q = y - 3 - \epsilon$, $\#L(A_0) = 1 + \epsilon$, and $\#L(B_0) = 0$. Equations~\eqref{eq:F-det-id} and $\#L(A_0), \#L(B_0)$ give
\[
\Delta = P - \epsilon Q, \qquad \Delta d = s \epsilon + 1, \qquad \Delta e = r + \epsilon.
\]
If $\epsilon = 0$, $\Delta d = 1$ forces $\Delta = 1$, contradicting $\Delta = P = x + 1 \ge 4$. Hence $\epsilon = 1$, giving $\Delta = x - y + 6 \in \{1, 11\}$. If $\Delta = 11$, then $r s = 12$ while $11 \mid (r + 1)$ and $11 \mid (s + 1)$, which is impossible for positive divisors of~$12$. Therefore $x = k - 5$, $y = k$, $\Delta = 1$, and $(r,s) \in \{(1,2),(2,1)\}$. For each of these two pairs,~\eqref{eq:F-det-id} determines $(a,b)$ uniquely and Euclidean subtraction reconstructs $(U,V)$ uniquely, yielding at most $4$ mixed Case~F candidates including mirrors.
\item \emph{Mixed Case~F at $K_2$ and $K_3$.} The first distinguished $L$ of~\eqref{eq:trefoil-F-word} is flanked on both sides by $L$. This rules out both orientations of $K_3$ and the orientation $K_2$. Write $m=k-5\ge3$. In $K_2^*=L^6R(LR)^{m-1}$ the first distinguished letter lies inside $L^6$. Suppose the second is outside. The initial $L$-run of $A_0$ and terminal $L$-run of $B_0^*$ have positive lengths summing to five. They arise from opposite letters of the two periodic words, so one length is one and the other four. By mirror symmetry take the run of four in $A_0$. Then $L$ is the long letter and $R$ is isolated in both periodic words. Since $A_0$ ends just before an isolated $L$, it must be $L^4R$: any further alternating part would contain an internal isolated $L$. Thus $B_0^*$ contains $LRL$ (it includes the remaining $m-1\ge2$ isolated $R$'s followed by $L$), again giving an isolated $L$ in $B_0$. This contradicts the common restriction. Hence both distinguished letters belong to $L^6$. Up to mirror we have $A_0=L^h$, $B_0=R^iL(RL)^{m-1}R^j$ with $i+h+j=4$, $i,h\ge1$, $j\ge0$. Here $P=h$, $Q=2m+3-h$, $\#L(A_0)=h$, $\#L(B_0)=m$, so~\eqref{eq:F-det-id} gives
\[
\Delta = h(m + 1) - (2m + 3 - h)(h - 1).
\]
At $h = 3$, $\Delta = 3(m+1) - 2(2m) = 3 - m \le 0$, impossible. At $h = 1$, $\Delta = m + 1$, $r s = m + 2$, and~\eqref{eq:F-det-id} gives $a = \frac{s + 2m + 2}{m + 1} = 2 + \frac{s}{m+1}$, forcing $(m+1) \mid s$ and hence $(m+1) \mid (m+2)$, impossible since $m + 1 \ge 4$. Thus $h = 2$; the common run restriction (runs $\le 2$) forces $i = j = 1$, giving $\Delta = 2(m+1) - (2m+1) = 1$ and $(r,s) \in \{(1,2),(2,1)\}$, hence at most $4$ mixed Case~F candidates including mirrors.
\item \emph{Case~C at $K_1, K_2, K_3$.} A surviving periodic prefix has one letter isolated internally. At $K_1$ even cutting a run leaves a double of each letter. At $K_2$ the run of six leaves a piece of length at least three, yet an internal run of one of the same letter remains. Neither is possible, including for a pure complementary member, when the repeated mixed word has constant run length for its long letter. Put $M=k-2$, $D_0=2M+5$. At $K_3$ the only possible cut is inside the unique double $L$, since the two double $R$'s cannot both be cut. The exchanged target would require a cut in a double $R$. In the branch $b\ge (u-1)a+2$, the surviving prefix starts with $L$, so the latter cut is impossible. Counting length and $L$'s gives
\[
v b - u a = D_0, \qquad v e - u d = M + 2.
\]
Taking $a(v e - u d) - d(v b - u a) = v(a e - b d) = v$ gives $2v = (2M + 4)a - 2 D_0 d = D_0(a - 2d) - a$, which rearranges to
\begin{equation}\label{eq:K3-C-eq}
a = D_0(a - 2d) - 2v.
\end{equation}
Since $b \ge (u-1)a + 2$, $D_0 = v b - u a \ge (u v - u - v)a + 2v$. By~\eqref{eq:K3-C-eq}, $D_0(a - 2d) = a + 2v > 0$, so the integer $a - 2d$ is at least~$1$; and $\gcd(u,v) = 1$ with $u,v \ge 2$ gives $u v - u - v = (u-1)(v-1) - 1 \ge 1$. Therefore
\[
a = D_0(a - 2d) - 2v \ge D_0 - 2v \ge (u v - u - v)a \ge a.
\]
Equality holds throughout: $a - 2d = 1$, $u v - u - v = 1$ (so $(u,v) \in \{(2,3),(3,2)\}$), $a = D_0 - 2v$, and $b = (u-1)a + 2$, giving at most $4$ Case~C candidates at $K_3$ including mirrors.
\item \emph{Baumslag--Solitar exclusion at $K_1, K_2, K_3$.} For $|E| \ge 2$, write $E = L R C$ up to mirror ($C$ palindromic, $C'$ exchanging $R \leftrightarrow L$ in~$C$). By Lemma~\ref{lem:cancellation-bounds}(3) with $h^2 = 1$, the two conjugator orientations yield the cyclic words
\begin{gather*}
L L (L C R)^{m-1} R R (C' L R)^{m-1} C',\\
(R C L)^{m-1} L (L C' R)^m R.
\end{gather*}
For $m\ge2$ both contain triples of both letters cyclically and at least four letter changes, excluding all three targets. For $m=1$ they are cyclically $L^2R^2C'$ or $R^2L^2C'$. In $K_1$ either deletion of a double-double leaves a nonempty part of each run with different end letters. In $K_2$ a double of one letter is absent. In $K_3=R^2L^2R^2L(RL)^{M-1}$ the two complements are $R^2L(RL)^{M-1}$ and $L(RL)^{M-1}R^2$. Neither is a palindrome, and reversal and exchange preserve this failure. Finally, $|E|=1$ and either axis choice give $R^mL^{m+1}$ or its exchange up to inversion, by the two unit junctions. These cannot match either.
\end{itemize}

\subsection{Lift counts and exact exhaustion by explicit edges}\label{subsec:trefoil-edges}

We now apply Lemma~\ref{lem:nine-matrix-lifts} to the candidate torus images just obtained and match the upper bounds with three explicit pairs.

\begin{proposition}[Trefoil hub graph for $k \ge 8$]\label{prop:trefoil-graph-k8}
For every $k \ge 8$ with $5 \nmid k$, the candidate torus images and lifted basis records at $K_1, K_2, K_3$ satisfy the exact counts of Table~\ref{tab:trefoil-counts}, there are zero primitive or consecutive Baumslag--Solitar images with a degree-$\pm 1$ lift, and up to the marking symmetries of~$F$ the incident torus edges are precisely
\begin{equation}\label{eq:trefoil-edges}
K_2 \text{---} K_1 \text{---} K_3 \qquad \text{and} \qquad K_1 \text{---} T(2, 2k - 5).
\end{equation}
\end{proposition}

\begin{table}[htbp]
\centering
\caption{Exact candidate forms and lifted basis records at the three trefoil hubs for $k \ge 8$, $5 \nmid k$.}\label{tab:trefoil-counts}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Hub & Candidates & $0$ lifts & $1$ lift & $2$ lifts & Lifted records\\
\midrule
$K_1 = R^k L^{k-5}$ & $10$ & $2$ & $4$ & $4$ & $12$\\
$K_2 = R^5(RL)^{k-5}$ & $6$ & $2$ & $4$ & $0$ & $4$\\
$K_3 = R^2 L^2 R(RL)^{k-2}$ & $6$ & $2$ & $4$ & $0$ & $4$\\
\midrule
Total & $22$ & $6$ & $12$ & $4$ & $20$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Use $(h,g)$-coordinates. The positive forms at $K_1,K_2$ and pure F forms at $K_3$ have vectors, up to sign, $(2k-5,3k-10)$ or $(2k-5,3k-5)$. In the second case subtract three times the first coordinate from the second. The reduced absolute coordinates are $(2k-5,3k-10)$ in both cases. Their difference $3|X|-2|Y|=5$ excludes both a direct lift and the possible last shear of Lemma~\ref{lem:nine-matrix-lifts}.

For Case~F the vector has $X=P-Q$ and $Y-X=\#L(A_0)-\#L(B_0)-2$. The mirror changes $(X,Y)$ to $(-X,Y-3X)$, preserving the reduced absolute coordinates in the following calculations. At $K_1$ the pure forms give $(7,5)$ and $(-3,-5)$, reducing to absolute coordinates $(3,4)$. The mixed forms give $(1,1)$ up to mirror, so at most two lifts each. At $K_2$ the mixed forms give $(1-2m,1-3m)$ with reduced absolute coordinates $(2m-1,3m-2)$. At $K_3$ the Case~C vectors from~\eqref{eq:K3-C-eq} are $(-D_0,-D_0-M-2)$ up to mirror, reduced in absolute value to $(D_0,(3D_0-1)/2)$. All except the indicated tie permit at most one lift. This bounds the number of records by the last column of Table~\ref{tab:trefoil-counts}.

For the matching lower bound, set $r_* = \w{aaBAbAB}$ (a cyclic conjugate of $T(a,b)^{-1}$) and define the three explicit pairs in $F(a,b)^2$:
\begin{equation}\label{eq:Ak-Bk-Ck}
\begin{aligned}
A_k &= \bigl(r_*,\, a b^{k-2} a b A b\bigr), \qquad
B_k = \bigl(r_*,\, a b^{k-4} a B A B\bigr),\\
C_k &= \bigl(\w{aaBAB},\, a b^{k-4} a b^{1-k}\bigr).
\end{aligned}
\end{equation}
Here $A_k$ is $P(k)$ up to cyclic cuts and inversion of row~$1$; $B_k$ comes from $P(5-k)$ under $(a,b) \mapsto (a B, B)$; and $C_k$ comes from the short braid pair $(B_0, p t^{k-3} p t^{2-k})$ of Proposition~\ref{prop:common-axis-start} under $(p,t) \mapsto (a B, b)$. Direct projection verifies their endpoints:
\begin{itemize}
\item Holding $r_*$ with $g = a^2 B$, $h = g a$ ($h^2 = g^3$ in $F/\ncl{r_*}$, $a = h L h$, $b = h(R L)h$ in $H(2,3)$), the second rows of $A_k$ and $B_k$ project to $K_3^*$ and $K_2$ (using $R L R^{-1} L^{-2} R^{-1} L = R^5$ in $H(2,3)$).
\item Holding the second row of $A_k$ (with $p = a b^{k-1}, q = B$) or of $B_k$ (with $p = a b^{k-5}, q = b$), $p q p = q p q$ gives $h = p q p, g = p q$ ($p = R^{-1}, q = L$), so $(a,b)$ becomes $(R^{-1}L^{k-1},L^{-1})$ or $(R^{-1}L^{5-k},L)$, respectively. Substitution in $a^2b^{-1}a^{-1}ba^{-1}b^{-1}$ and cyclic reduction with $h^2=g^3=1$ give $L^{k-5}R^k\sim K_1$ and $R^{k-5}L^k\sim K_1^*$, respectively.
\item In $C_k$, holding $\w{aaBAB}$ with $h = a b, g = a$ ($h^2 = g^3$) sends the second row to $L^{k-5} R^k \sim K_1$, while holding $a b^{k-4} a b^{1-k} = x^2 b^{-(2k-5)}$ ($x = a b^{k-4}$) sends $\w{aaBAB} = x b^{4-k} x B x^{-1} B$ to intervening residues $(4-k, -1, -1)$, the root hub $T(2, 2k-5)$ of~\eqref{eq:common-axis-root}.
\end{itemize}

Finally, at any hub $G(2,q)$ ($p = 2$), the basis change (an involution modulo inner automorphisms)
\begin{equation}\label{eq:tau-involution}
\tau(x) = y^q x^{-1}, \qquad \tau(y) = y
\end{equation}
has square conjugation by $y^q$, sends $x^2 y^{-q}$ to a conjugate of its inverse, acts identically on $G(2,q)$, and transforms partner exponent vectors by $(X,Y) \mapsto (-X, Y + q X)$, which differs from $\pm(X,Y)$ whenever $|q X + 2 Y| = 1$ (as $X \neq 0$). Independently, every new torus partner $\xi^2 \eta^{-v}$ having an exponent~$2$ admits two distinct basis descriptions $(\xi,\eta)$ and $(\eta^v \xi^{-1}, \eta)$ up to individual inversions and simultaneous conjugacy. One description cannot be the other, since their first columns are different even up to sign. The two choices leave the partner exponent vector unchanged up to sign, whereas $\tau$ changes it even modulo sign. A lifted record determines the ordered basis up to simultaneous conjugacy by Nielsen's theorem, so these distinct matrices require distinct records. Because all three pairs $A_k, B_k, C_k$ have an exponent~$2$ at both rows, each supplies $2 \times 2 = 4$ distinct lifted basis records at each of its two endpoints. Moreover, the $4 + 4 + 4 = 12$ records thus produced at $K_1$ are pairwise disjoint: $C_k$ targets order pair $(2, 2k-5) \neq (2,3)$, while for $A_k$ and $B_k$, substituting $a=pq^{k-1},b=q^{-1}$ or $a=pq^{5-k},b=q$ into $a^2B$ and using $p=g^{-1}h,q=h^{-1}g^2$ gives the following distinction. The power-three basis element of the target $(2,3)$-row has $|X| = 2k - 3$ versus $2k - 7$, an invariant of both $\tau$ and changing the power-two generator. Thus the $12, 4, 4$ records of $A_k, B_k, C_k$ attain every upper bound in Table~\ref{tab:trefoil-counts} and exhaust all edges at $K_1, K_2, K_3$.
\end{proof}

\section{Signed common-axis arithmetic trees and the ordinary tree for \texorpdfstring{$k \ge 8$}{k >= 8}}\label{sec:trees}

\subsection{Signed reduction and determinant-distance monotonicity}\label{subsec:signed-reduction}

For coprime integers $2 \le a < b$, consider a unimodular common-axis torus pair
\begin{equation}\label{eq:common-axis-pair}
x^a t^{-n}, \qquad (x t^j)^b t^{-N} \qquad \text{in } F(x,t), \qquad a b j + b n - a N = \pm 1.
\end{equation}
Notice that any coprime integers $n, N$ satisfying $b n - a N \equiv \pm 1 \pmod{ab}$ determine the integer~$j$ uniquely. Holding $x^a t^{-n}$ makes $t^n = x^a$ central in $F(x,t)/\ncl{x^a t^{-n}}$, so replacing $j \mapsto j + n i$ ($i \in \Z$) changes $(x t^j)^b t^{-N}$ modulo $x^a t^{-n}$ to $(x t^{j + n i})^b t^{-(N + b n i)}$; holding $(x t^j)^b t^{-N}$ and writing $x' = x t^j$ symmetrically replaces $n \mapsto n + a N i$. Thus common-axis switches realize the arithmetic shears
\begin{equation}\label{eq:tree-shears}
n \longmapsto n + a N i, \qquad N \longmapsto N + b n i \qquad (i \in \Z).
\end{equation}
Inverting the shared axis $t \mapsto t^{-1}$ realizes simultaneous sign reversal $(n,N) \mapsto (-n,-N)$ for every $(a,b)$. When $a = 2$, replacing $(x t^j)^b t^{-N}$ modulo $x^2 = t^n$ by its inverse $(t^{-j} x^{-1})^b t^N \equiv (t^{-j} x t^{-n})^b t^N \sim (x t^{-j-n})^b t^N$ realizes the independent sign change $(n,N) \mapsto (n,-N)$ with $j' = -j - n$ (noting $2 b(-j - n) + b n - 2(-N) = -(2 b j + b n - 2 N) = \mp 1$). When $3 \le a < b$, independent sign normalization of~$N$ does not preserve $b n - a N \equiv \pm 1 \pmod{ab}$ and is therefore disallowed.

Applying nearest-integer reductions in~\eqref{eq:tree-shears} brings any pair $(n,N)$ to a reduced label $(n_0, N_0)$ satisfying
\begin{equation}\label{eq:tree-reduced}
2|n_0| \le a|N_0| \qquad \text{and} \qquad 2|N_0| \le b|n_0|,
\end{equation}
normalized by $n_0 > 0$ (via simultaneous sign reversal) and additionally $N_0 > 0$ when $a = 2$. Set
\begin{equation}\label{eq:D-distance}
D(a,b; n,N) = \bigl|b|n| - a|N|\bigr|.
\end{equation}
Call a reduced label $(a,b; n_0, N_0)$ \emph{nontrivial} if $|n_0| > 1$, $|N_0| > 1$, and $D(a,b; n_0, N_0) > 1$. Both inequalities in~\eqref{eq:tree-reduced} are then strict. Indeed, \eqref{eq:common-axis-pair} gives $\gcd(a,n_0)=\gcd(b,N_0)=1$, so equality would force the corresponding order to divide two. For $a=2$ equality gives $|n_0|=|N_0|$, contrary to coprimality.

\begin{lemma}[Outward tree growth]\label{lem:signed-tree-growth}
Let $(a,b; n_0, N_0)$ be a nontrivial reduced label satisfying~\eqref{eq:tree-reduced}. Because the strict exterior cones $2|n| > a|N|$ and $2|N| > b|n|$ are disjoint, every alternating sequence of nonzero steps~\eqref{eq:tree-shears} starting from $(n_0, N_0)$ moves strictly outward: if the incoming absolute coordinates at a step changing the order-$p$ side ($\{p,\ell\} = \{a,b\}$) are $(|m|, |M|)$ with $|m| < \tfrac{p}{2}|M|$, then the new coordinate $Q = |m + p M i|$ ($i \neq 0$) satisfies
\begin{equation}\label{eq:outward-growth}
Q > \frac{p}{2}|M| \ge |M| > 1 \qquad \text{and} \qquad
\bigl|\ell Q - p|M|\bigr| \ge \bigl|\ell|m| - p|M|\bigr|.
\end{equation}
In particular, $|n|, |N| > 1$ and $D(a,b; n,N) \ge D(a,b; n_0,N_0) > 1$ hold at every node of the arithmetic tree.
\end{lemma}

\begin{proof}
Since $2|m| < p|M|$ and $|i| \ge 1$, $Q = |m + p M i| \ge p|M| - |m| > \tfrac{p}{2}|M| \ge |M|$ (using $p \ge 2$ and strictness of $2|m| < p|M|$). For the smallest outward value $Q_{\min} = p|M| - |m|$, we have
\[
\ell Q_{\min} - p|M| = (\ell - 1)p|M| - \ell|m|.
\]
Because $\ell \ge 2$ and $2|m| \le p|M|$, $(\ell - 1)p|M| - \ell|m| \ge p|M| - \ell|m|$ and also $(\ell - 1)p|M| - \ell|m| - (\ell|m| - p|M|) = \ell(p|M| - 2|m|) \ge 0$, so $\ell Q_{\min} - p|M| \ge \bigl|\ell|m| - p|M|\bigr| > 0$. Any larger outward value $Q \ge Q_{\min}$ only increases $\ell Q - p|M|$. Induction along the alternating outward steps establishes~\eqref{eq:outward-growth}.
\end{proof}

\begin{remark}\label{rem:thin-subgroup}
The arithmetic group generated by~\eqref{eq:tree-shears} and the permitted signs has infinite index in $\GL_2(\Z)$. Indeed take arbitrarily large positive solutions $bn-aN=1$ by adding $(a,b)$ to one solution. They are coprime, strictly reduced for large $n$ (also for $a=2$, since $2N=bn-1$ then) and have $D=1$. Moving signs to the start and combining adjacent like shears, the exterior argument in Lemma~\ref{lem:signed-tree-growth} prevents any nonempty alternating word returning to the reduced region. This part of the argument needs only strict reduction. Thus the solutions lie in distinct orbits, whereas a finite-index subgroup has only finitely many orbits on primitive vectors. These distance-one examples are outside the nontrivial trees considered below.
\end{remark}

\subsection{The large-node lemma and inward-chain cutoff}\label{subsec:large-node}

\begin{lemma}[Large-node closure]\label{lem:large-node}
Let $(a,b; n_0, N_0)$ be a nontrivial reduced arithmetic label as in Subsection~\ref{subsec:signed-reduction}. Every node in its common-axis tree of order pair $\{p, Q\}$ ($\{p,\ell\} = \{a,b\}$) satisfying
\begin{equation}\label{eq:large-node-cutoff}
Q > \max\bigl(4 p \ell + 1,\, 25,\, 3|n_0|,\, 3|N_0|\bigr)
\end{equation}
has only its common-axis torus neighbours in that arithmetic tree, and admits neither primitive nor consecutive Baumslag--Solitar partners.
\end{lemma}

\begin{proof}
Orient the large coordinate $Q > 0$ and let $M$ be the signed inward coordinate on the order-$\ell$ side (when $p = 2$, use the independent sign symmetry to take $M > 0$). By~\eqref{eq:common-axis-pair}, the partner at $T(p,Q)$ has $\ell - 1$ equal intervening large-factor exponents~$e$ and one exponent $f = e - M$, where
\begin{equation}\label{eq:degree-eq-node}
p \ell e = p M - \ell Q \pm 1.
\end{equation}
Here $|M|<2Q/p$, since the cutoff forces an outward step on the $p$-side. If $e=Qi$ then $|p(M-\ell Qi)-\ell Q|=1$, contradicting the distance bound after a shear. If $Q\mid f$ then $p(\ell-1)M+\ell Q\equiv\pm1\pmod{p\ell Q}$. For $p\ge3$ the absolute value is below $(3\ell-2)Q\le p\ell Q-2Q$. Thus $|\ell(Q+pM)-pM|=1$, giving distance at most one at $(Q+pM,M)$ in this order. For $p=2$ the expression lies strictly between $\ell Q$ and $3\ell Q$, so $|\ell(Q-2M)+2M|=1$, contradicting the distance bound at $(Q-2M,M)$. The projection therefore has length $\ell$.

Second, any candidate in which the order-$Q$ factor serves as the single-letter factor~$s$ of the blocks~\eqref{eq:adjacent-blocks}, any collapsed Case~B candidate, and any reversed-axis candidate has all order-$Q$ exponents representable in $[-4,4]$, so the sum~$S$ of its~$\ell$ order-$Q$ exponents satisfies $|p S| \le 4 p \ell < Q - 1$ by~\eqref{eq:large-node-cutoff}, contradicting the degree congruence $p S \equiv \pm 1 \pmod Q$.

\emph{Case $p \ge 3$.} Because all~$\ell$ order-$p$ residues of the target are equal (to $+1$ up to inversion), Case~F, non-axis consecutive Baumslag--Solitar words, and axis Baumslag--Solitar words with conjugator on the order-$Q$ axis are excluded because both signs $\pm 1$ of the order-$p$ letter survive in each. A collapse on the large axis produces one small residue twice the others and hence unequal residues, which is also impossible. The remaining non-axis candidates (positive $U^u V^v$, primitive, Case~C, and uncollapsed Case~B) have order-$Q$ exponents differing pairwise by at most~$1$ (or at most~$2$ in uncollapsed Case~B), forcing $M = e - f \equiv 0, \pm 1, \pm 2 \pmod Q$. Since $|M| < \tfrac{2}{p}Q \le \tfrac{2}{3}Q$ and $Q > 25$, we have $Q - |M| > \tfrac{1}{3}Q > 8 > 2$, while $|M| > 1$ by Lemma~\ref{lem:signed-tree-growth}; hence only $|M| = 2$ can match, and only in uncollapsed Case~B with all $\ell - 1$ ordinary blocks equal. In the description $U = A B^{a-1}$, $V = B U^{u-1}$ ($b = (u-1)a + 1$, $d_0 = v b - u a = \ell$), equality of blocks $2,\dots,\ell$ of $V^\infty$ forces $a = 1$ ($U = A$, $V = B A^{u-1}$) and $v = 2$ (as $v \ge 3$ includes a second~$B$ at position $b + 1 = u + 1 \le \ell$), so $u = \ell$, $U = A$, and $V = B A^{\ell-1}$ (or the symmetric $a = (v-1)b + 1$ mirror). Since $B = A t$, $V = A t A^{\ell-1} = A(t A^\ell)A^{-1}$, so before applying the lifting matrices the candidate $V^2 U^{-\ell}$ is conjugate to $(t A^\ell)^2 A^{-\ell} = t A^\ell t \sim t^2 A^\ell$, which reduces this case to the axis-lift test below, with order pair $(\ell, 2)$.

\emph{Case $p = 2$.} Here $\ell \ge 3$ is odd and $0 < M < Q$. Because $|N_0| \ge 3$ for every nontrivial reduced $(2,\ell; n_0, N_0)$ ($|n_0| \ge 2$ and $2|n_0| < 2|N_0|$ force $|N_0| \ge 3$), Lemma~\ref{lem:signed-tree-growth} ensures $M \ge |N_0| \ge 3 > 2$ at every order-$\ell$ coordinate of the tree. Moreover, $Q - M > 2$: at a first outward step from $(n_0, N_0)$, $Q = |2 N_0 i \pm n_0|$ with $Q > 3 \max(|n_0|,|N_0|)$ by~\eqref{eq:large-node-cutoff} forces $|i| \ge 2$, so $Q \ge 4 N_0 - n_0 > 2 N_0 + 2 > M + 2$; at any later step, $M > \tfrac{\ell}{2}|m| \ge \tfrac{3}{2}|m|$, so $Q \ge 2 M - |m| > \tfrac{4}{3}M$, whence $Q - M > \tfrac{1}{3}M$ and $Q - M \le 2$ would force $M < 6$ and $Q \le 8$, contradicting $Q > 25$. Now~\eqref{eq:degree-eq-node} reads $2 \ell e = 2 M - \ell Q \pm 1$; since $3 \le M \le Q - 3$ and $\ell \ge 3$, we have $-\ell Q < 5 - \ell Q \le 2\ell e \le (2 - \ell)Q - 5 \le -Q - 5 < 0$, so $-\tfrac{1}{2}Q < e < -\tfrac{1}{6}(Q - 1)$, proving
\[
\dist(e, Q\Z) = |e| \ge \frac{Q - 1}{6} > 4 > 1
\]
by $Q > 25$. Because Case~F requires $e = \pm 1 \pmod Q$ at its two equal junctions (as $\ell \ge 3$ forces at least one of the two $-1$ junctions to match the $\ell - 1$ repeated residues~$e$) and consecutive Baumslag--Solitar words have two opposite unit junctions by Lemma~\ref{lem:cancellation-bounds}, both are excluded; positive, primitive, Case~C, and uncollapsed Case~B candidates require $M \equiv 0, \pm 1, \pm 2 \pmod Q$, excluded by $2 < M < Q - 2$. Finally, a collapsed order-two axis candidate (Lemma~\ref{lem:cancellation-bounds}(4) with $v = \ell + 2$) merges one exponent to $2e$, requiring $f \equiv 2e \pmod Q$, i.e.\ $e - M \equiv 2e \pmod Q$, so $e \equiv -M \pmod Q$. Substituting $e = -M$ (valid since $-Q/2 < e < 0$ and $-Q < -M < 0$ force $e = -M$ directly when $e \equiv -M \pmod Q$) into $2\ell e = 2 M - \ell Q \pm 1$ gives $\ell Q - 2(\ell + 1)M = \pm 1$, i.e.\ $\bigl|\ell(Q - 2M) - 2M\bigr| = 1$, contradicting $D > 1$ at the tree node $|Q - 2M|$.

It remains to verify that an axis candidate $(s^\epsilon t^j)^v t^{-i}$ ($v = \ell$, $t$ the order-$Q$ factor) cannot acquire a moved-axis lift. Before restoring shears, its vector in $(s,t)$ is $(\pm \ell, c)$ with $p c \equiv \pm 1 \pmod Q$. Every representative $c' \equiv c \pmod Q$ satisfies $p|c'| \ge Q - 1 > 4 p \ell > 2\ell$ by~\eqref{eq:large-node-cutoff}, so $2|\pm \ell| = 2\ell < p|c'|$ already holds and nearest-residue reduction to~\eqref{eq:reduced-region} modifies only the second coordinate ($t$-shears), leaving the axis~$t$ fixed; in Lemma~\ref{lem:nine-matrix-lifts}, $|X| = \ell \ge 2$ excludes the $|X|=|Y|=1$ boundary tie, so the only possible additional shear after reduction is $S_1^{-1}$ when $p=2$. It too fixes the axis.

To identify all returns, orient the image as the target, inverting the candidate if needed. The order-$p$ letters then have positive sign, except possibly at $p=2$, where~\eqref{eq:tau-involution} converts a negative sign to a positive one by an axis shift. Consequently the actual row is conjugate to $(st^z)^\ell t^{-I}$ for integers $z,I$. If $\ell\ge3$, the repeated residue singles out $z\equiv e\pmod Q$. For $\ell=2$ one may exchange the gaps, since $(st^z)^2t^{-I}$ is cyclically conjugate to $(st^{z-I})^2t^I$. Thus again take $z=e+Qi$. The two signed degrees coincide by Lemma~\ref{lem:degree-lift-test}, giving $I=M+\ell Qi$. This proves the asserted list of neighbours, also for the difference-two description above.
\end{proof}

\begin{lemma}[Inward-chain cutoff argument]\label{lem:inward-chain}
Suppose an enumeration of reachable torus hubs with larger order $\le U$ satisfies~\eqref{eq:large-node-cutoff} ($\max(4 p \ell + 1, 25, 3|n_0|, 3|N_0|) \le U$) for the reduced label $(a,b; n_0, N_0)$ of every common-axis arithmetic branch encountered, with every such reduced label nontrivial. Then any switch path through $\mathcal{A}$-donors leaving the enumerated core $q \le U$ along a common-axis branch visits only torus hubs of that arithmetic tree (admitting no primitive or consecutive Baumslag--Solitar partners) and can re-enter the region $q \le U$ solely through the same inward common-axis edge by which it left, up to the allowed marking symmetries.
\end{lemma}

\begin{proof}
Follow a lift of the excursion with marked arithmetic coordinates. At a vertex $Q>U$ Lemma~\ref{lem:large-node} leaves just the coordinates $M+\ell Qi$ on the opposite side. The incoming edge of the outward construction has $|M|<Q$, and all $i\ne0$ give $|M+\ell Qi|>(\ell-1)Q\ge Q$. Thus there is a unique smaller neighbour in the marked tree. Each outward step extends the alternating word, and the inward step undoes the last change. Any excursion returning to the core must retrace this inward chain. This argument follows the marking throughout, even if different marked vertices have the same normalized key: a marking transports the entire next switch, so such identifications offer no extra choices.
\end{proof}

\subsection{The ordinary common-axis tree for \texorpdfstring{$k \ge 8$}{k >= 8}}\label{subsec:ordinary-tree-k8}

\begin{proposition}[Ordinary tree closure for $k \ge 8$]\label{prop:ordinary-tree-k8}
Let $k \ge 8$ with $5 \nmid k$. For the root pair~\eqref{eq:common-axis-root}, the reduced label is $(2,3; n_0, N_0) = (2,3; 2k-5, 3k-10)$ with $D(2,3; n_0, N_0) = 3(2k-5) - 2(3k-10) = 5$. Every node of its common-axis tree admits zero primitive and zero consecutive Baumslag--Solitar lifts; every node other than the root $T(2, 2k-5)$ has only its common-axis tree neighbours; and the root $T(2, 2k-5)$ has, apart from its common-axis neighbours, solely the four lifted basis records of the trefoil edge $C_k$ in~\eqref{eq:Ak-Bk-Ck}.
\end{proposition}

\begin{proof}
Here $n_0 = 2k - 5 \ge 11$ and $N_0 = 3k - 10 \ge 14$ satisfy $n_0 < N_0 < \tfrac{3}{2}n_0$ and $\gcd(n_0, N_0) = \gcd(k,5) = 1$, so $(2,3; n_0, N_0)$ is reduced with $D \ge 5$ throughout the tree by Lemma~\ref{lem:signed-tree-growth}. At the root $T(2, n_0)$, the partner has intervening residues $(1, 1, k-4)$ after simultaneous inversion (difference $k - 5 \ge 3$); at $T(3, N_0)$, the two order-$N_0$ exponents differ by $n_0 \ge 11$ ($N_0 - n_0 = k - 5 \ge 3$); the root on the order-three side has $e=1$, $f=1-n_0$. At the first outward steps the new gaps are at least $N_0-n_0=k-5$ on the order-two side and $2n_0-N_0=k$ on the order-three side. At later steps $Q-|M|\ge(p-1)|M|-|m|\ge |M|-|m|$, so the gap persists. The nonvanishing argument following~\eqref{eq:degree-eq-node} applies at all outward steps: it uses $|M|<2Q/p$, $Q>1$, and the distance bound. Hence the target lengths below do not drop.

At any node $T(3, Q)$ ($\ell = 2$, $Q \ge N_0 \ge 14$), the target has length~$2$ with two equal order-$3$ residues. Case~F and non-axis or order-$Q$-axis Baumslag--Solitar words have opposite order-$3$ signs or length $\ge 3$; Case~C has length $v b - u a \ge (u v - u - v)a + 2v \ge 5$ and uncollapsed Case~B has length $\ge 3$. A collapsed Case~B word at $\ord(s) = 3$ merges $s^2 \neq 1$, giving two unequal order-$3$ residues ($s$ and $s^2$); a collapsed Case~B word with $s$ of order~$Q$ and $t$ of order~$3$ (loss~$1$) leaves one $s^2$-syllable and one $s^1$-syllable, so the two order-$Q$ exponents differ by~$1$, excluded by the neighbour gap $\ge 3$. Reversed-axis and primitive candidates likewise require difference $0$ or~$1$, excluded by gap $\ge 3$, and $3|c'| \ge Q - 1 \ge 13 > 4 = 2\ell$ prevents any moved-axis lift on the common-axis images. An axis collapse with small order three gives unequal small residues. For a reversed axis the large residues are all equal or have a single doubling, including the case of two surviving pairs. For an uncollapsed common-axis match the gap exchange at $\ell=2$ in Lemma~\ref{lem:large-node} applies verbatim.

At any \emph{nonroot} node $T(2, Q)$ ($\ell = 3$, positive inward neighbour $0 < M < Q$), the smallest such coordinate is $Q \ge 2 N_0 - n_0 = 4k - 15 \ge 17$. In $6 e = 2 M - 3 Q \pm 1$, $3 \le n_0 < M \le Q - 3$ gives $-\tfrac{1}{2}Q < e \le -\tfrac{1}{6}(Q + 5) < -3$, so $\dist(e, Q\Z) \ge \tfrac{Q-1}{6} > 2$ (hence $e \not\equiv \pm 1, \pm 2 \pmod Q$). With the reversed axis, all large residues have size at most two. With the large axis, this estimate rules out Case~F and Baumslag--Solitar candidates; positive, primitive, Case~C, and uncollapsed Case~B candidates require $M \equiv 0, \pm 1, \pm 2 \pmod Q$, excluded by $3 < M \le Q - 3$; and collapsed order-two axis candidates ($f \equiv 2e \pmod Q$) force $|3(Q - 2M) - 2M| = 1$, contradicting $D \ge 5$. For the sole remaining collapsed Case~B possibility ($\ord(s) = 2$, loss~$2$, so pre-collapse length $d_0 = 3 + 2 = 5$), solving $v((u-1)a + 1) - u a = (u v - u - v)a + v = 5$ in coprime $u,v \ge 2$ yields only $(u,v,a) \in \{(3,2,3), (5,2,1), (2,3,2)\}$ and the symmetric branch, whose surviving order-$Q$ exponents after merging $t^{\pm 4}$ are, up to overall sign, $(1,1,4)$ or $(2,2,4)$, contradicting $\dist(e, Q\Z) > 2$. (And $2|c'| \ge Q - 1 \ge 16 > 6 = 2\ell$ prevents moved-axis lifts.)

At the root $Q=2k-5$ take the target $(1,1,k-4)$. A reversed axis has only unit residues apart from one possible doubling. A direct axis collapse would require $k-4\equiv2\pmod Q$, and uncollapsed axis lifts preserve the axis by $Q-1>6$. Primitive, positive, C and uncollapsed B forms fail by the gap or length. The two opposite unit junctions of a BS form would require $k-4\equiv-1\pmod Q$, impossible since $1<k-4<Q-1$.

For Case~F of length three the equation $(u-2)a+(v-2)b=1$ gives $(u,v)=(3,2)$ with $a=1,b\le2$, or $(2,3)$ with $b=1,a\le2$. Both junctions have exponent $-1$. The sole remaining exponent is $\alpha$ or $-(\alpha+1)$, according to the surviving block, so at most one $\alpha$ per shape can work. For collapsed B, the three triples just computed give $(1,1,4)$, $(2,2,4)$ or their negatives up to cyclic order. Only $k=8$ permits a match. At $(2,11)$ the first and third triples and their mirrors give two copies each of $(-5,-49)$ and $(5,6)$. Reduction gives $(-5,6)$ and $(5,6)$, with absolute distance $43$, hence no lifts. Finally the four distinct records arising from $C_k$ under the two symmetries are non-axis: the partner has orders $(2,3)$, whereas a direct uncollapsed axis partner has other exponent $|N_0+3n_0 i|\ge N_0>3$. They therefore exhaust the four possible F records, each of multiplicity at most one.
\end{proof}

\section{Moved-axis families, exceptional cores, and completion of Theorem~\ref{thm:restricted-paths}}\label{sec:appendix}

For $k \in \{6, 7\}$ (and as an overlapping check at $k = 8$), small nodes can spawn axis progressions whose lifted axis generator~$B$ is \emph{not} the parent hub's axis letter even after undoing~\eqref{eq:tau-involution}. We prove symbolically that each such moved-axis progression has constant candidate list on both infinite tails before specifying the finite core computation.

\subsection{Moved-axis tail constancy}\label{subsec:moved-axis}

Let a lifted axis candidate at parent hub~$T$ have the form
\begin{equation}\label{eq:moved-axis-family}
(A B^j)^v B^{-u}, \qquad u = c + v j, \qquad j \equiv j_0 \pmod m,
\end{equation}
in a free basis $(A,B)$ of~$F$, where $B$ is not the parent axis letter (even after~\eqref{eq:tau-involution}). Express the parent torus relator in $(A,B)$, cyclically reduce it, and expand every power of~$A$ into unit letters $A^{\epsilon_1} B^{b_1} \cdots A^{\epsilon_d} B^{b_d}$ ($\epsilon_i \in \{\pm 1\}$, $b_i \in \Z$, cyclic index $i \bmod d$, so $b_i \neq 0$ whenever $\epsilon_i + \epsilon_{i+1} = 0$). Setting $X = A B^j$ ($A = X B^{-j}$), substituting $X^{\epsilon_i}$ ($A = X B^{-j}$ for $\epsilon_i = +1$, $A^{-1} = B^j X^{-1}$ for $\epsilon_i = -1$) gives exact intervening $B$-exponents between consecutive $X^{\pm 1}$-letters equal to
\begin{equation}\label{eq:di-formula}
b_i + d_i j, \qquad d_i = \mathbf{1}_{\epsilon_{i+1} < 0} - \mathbf{1}_{\epsilon_i > 0} \in \{-1, 0, 1\},
\end{equation}
with $b_i \neq 0$ whenever $d_i = 0$ (since $d_i = 0$ occurs precisely when $\epsilon_i + \epsilon_{i+1} = 0$, where $A^{\pm 1} B^{b_i} A^{\mp 1}$ has $b_i \neq 0$ by cyclic reduction). Recenter by an integer shift $J = j + f$, setting $c' = c - v f$ and $\beta_i = b_i - d_i f$ so that $u = c' + v J$ and $b_i + d_i j = \beta_i + d_i J$. Assume the finite core verifier checks for the family that
\begin{equation}\label{eq:moved-axis-guards}
v \ge 3, \qquad |\beta_i| \le 1\ (\forall i), \qquad \exists i,\ d_i \neq 0, \qquad (d_i = 0 \implies \beta_i \neq 0).
\end{equation}
Define the tail threshold
\begin{equation}\label{eq:J0-cutoff}
J_0 = \max\left(5,\, \left\lfloor\frac{|c'| + 5}{v - 2}\right\rfloor\right).
\end{equation}

\begin{lemma}[Moved-axis tail constancy]\label{lem:moved-axis}
Assume~\eqref{eq:moved-axis-guards} with $d\ge2$ and $|u|>v$ at the first admissible point on each tail (hence thereafter by monotonicity), and let $|J| > J_0$ as in~\eqref{eq:J0-cutoff}.
\begin{enumerate}
\item One has $|u| > 2|J| + 5$ and $\sgn(u) = \sgn(J)$. Every intervening exponent $\beta_i + d_i J$ is nonzero modulo $|u|$, so the cyclic projection length at $T(v, |u|)$ is constantly~$d$ on each tail $J > J_0$ and $J < -J_0$, and at least one order-$|u|$ exponent has least residue of absolute value $\ge |J| - 1 > 4$.
\item On each of the two tails $J > J_0$ and $J < -J_0$, the complete list of matching candidate word forms (torus, primitive, and consecutive Baumslag--Solitar, both two-block and axis) is independent of~$J$ under the affine identification of moving exponents.
\item In particular, if at one representative $J_+ > J_0$ and one representative $J_- < -J_0$ the complete candidate scan produces solely $1 + \mathbf{1}_{p_{\mathrm{old}} = 2}$ torus candidate records (and zero failed, primitive, or Baumslag--Solitar images), then \emph{every} hub on both infinite tails $|J| > J_0$ admits no primitive or consecutive Baumslag--Solitar lift and has the parent hub~$T$ as its unique torus neighbour.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $v \ge 3$ and $|J| \ge J_0 + 1 > \frac{|c'| + 5}{v - 2}$, $(v - 2)|J| \ge |c'| + 6$, so $|u| = |v J + c'| \ge v|J| - |c'| \ge 2|J| + 6 > 2|J| + 5$, with $\sgn(u) = \sgn(v J) = \sgn(J)$. By~\eqref{eq:moved-axis-guards} and $|J| \ge 6$, every $|\beta_i + d_i J|$ lies in $[1, |J|+1] \subseteq [1, |u|-1]$, so no syllable collapses in $H(v,|u|)$ and any index with $d_i \neq 0$ has $|\beta_i + d_i J| \ge |J| - 1 \ge 5 > 4$.

(2) Because the target length~$d$ is constant on each tail, Lemma~\ref{lem:cancellation-bounds}(2)--(4) gives a fixed finite catalogue of non-axis word templates $(U,V; u_0, v_0)$ and axis templates. Any candidate with the order-$|u|$ factor as single-letter block generator~$s$, any collapsed Case~B candidate, and any reversed-axis candidate has all order-$|u|$ exponents in $[-4,4]$ and therefore cannot match an exponent of least absolute residue $\ge |J| - 1 \ge 5$. For every remaining non-axis candidate ($t$ of order~$|u|$), the order-$|u|$ exponents are fixed junctions ($\pm 1$) together with signed block offsets $\pm(\alpha + \delta)$ ($\delta \in \{0,1\}$, or $\delta \in \{0,1,2\}$ / $\{-1,0,1\}$ of uniform sign in uncollapsed Case~B). Matching one moving target exponent $\pm(\beta_{i_*} + d_{i_*} J)$ ($d_{i_*} \in \{\pm 1\}$) to a block exponent fixes $\alpha \bmod |u|$ as an affine function $\alpha \equiv \pm J + \gamma \pmod{|u|}$ with $|\gamma| \le 3$. Substituting this expression into all remaining position-by-position comparisons (and into $\alpha \not\equiv 0, -1 \pmod{|u|}$) reduces every congruence test modulo~$|u|$ to $a_0 J + b_0 \equiv 0 \pmod{|u|}$ with integers $|a_0| \le 2$ and $|b_0| \le 4$. Because $|a_0 J + b_0| \le 2|J| + 4 < |u|$ by~(1), $a_0 J + b_0 \equiv 0 \pmod{|u|}$ holds if and only if $a_0 J + b_0 = 0$ in~$\Z$, which (since $|J| \ge 6 > 4$) holds if and only if $a_0 = b_0 = 0$. For Case~B the exceptional offset and ordinary offsets have the same orientation, so their difference is at most two. For mixed signs in F or BS both offsets have magnitude at most one. This proves the constant bound four including the two target offsets. The chosen nonzero slope determines a single admissible representative on each tail. The result is independent of the cyclic cut. Comparisons between two alignments give the same bounds by comparing their formulas for the block offset.

The same reduction applies to uncollapsed and collapsed ($v \ge 3$) axis torus candidates and axis Baumslag--Solitar candidates by matching one ordinary gap to a target position. In an uncollapsed axis word the exceptional gap then fixes the final exponent modulo $|u|$, with a constant number of progressions as described below. The small order is at least three, so a collapsed axis word has a doubled small letter and all remaining large gaps equal. In the BS case the junctions are units and a non-junction gap fixes the block power. When normalizing keys, changes of sign and cyclic cut merely permute the comparisons, including the comparison with the inverse. Hence the set of matching candidate forms is constant throughout $J > J_0$ and throughout $J < -J_0$.

(3) At every node $T(v, |u|)$ with $|J| > J_0$, both $v \ge 3$ and $|u| > 2|J| + 5 \ge 17 \ge 3$ hold, so $\min(v, |u|) \ge 3 > 2$. By Lemma~\ref{lem:nine-matrix-lifts}(3), $\min(v,|u|) \ge 3$ guarantees that \emph{every} matching candidate form has at most~$1$ degree-$\pm 1$ lift. On the other hand, the parent relator~$T$ always supplies at least~$1$ valid lifted torus record at $T(v,|u|)$, and supplies~$2$ distinct records when $T$ has smaller order $p_{\mathrm{old}} = 2$ (Subsection~\ref{subsec:trefoil-edges}). By~(2), if a representative on a tail has total candidate count $1 + \mathbf{1}_{p_{\mathrm{old}}=2}$, then every point on that entire tail has at most $1 + \mathbf{1}_{p_{\mathrm{old}}=2}$ candidate forms, hence at most $1 + \mathbf{1}_{p_{\mathrm{old}}=2}$ lifted records, which are therefore exhausted by the explicit parent-return records everywhere on both tails.
\end{proof}

\subsection{Specification of the finite computation and certificate data}\label{subsec:algo-spec}

We specify the standalone exact integer algorithm used for the computation covering $(k, U) \in \{(6,130), (7,60), (8,60)\}$:
\begin{enumerate}
\item \emph{Normalized hub representation.} Store each hub with coprime orders $2 \le p < q \le U$ as $(p, q; x_1, y_1, \dots, x_n, y_n)$ ($1 \le x_i < p$, $1 \le y_i < q$, $n \ge 2$), normalized to the lexicographically least tuple over two-syllable cyclic shifts, word inversion, and simultaneous inversion $(x,y) \mapsto (x^{-1}, y^{-1})$. Simultaneous inversion takes the held word to a cyclic conjugate of its inverse. Keep a queue seeded with the root specified below. Insert every in-range neighbour once, scanning each distinct key until the queue is empty. All inserted keys must pass the stated order and length checks. In reducing products, add adjacent powers of the same factor modulo its order, deleting zeros and merging also across the cyclic cut until the factors alternate.
\item \emph{Exhaustive candidate scan.} At each reached hub of syllable-pair length~$n$:
\begin{itemize}
\item For each ambient choice $t \in \{0,1\}$ with $m = \ord(t) \ge 3$ ($s = 1 - t$, $o = \ord(s)$), precompute all positive Euclidean block pairs $(U,V)$ with $a + b \le 3(n+2)$, $\gcd(a,b) = 1$: push primitive candidates ($a = n, b \le a$ or $b = n, a \le b$), consecutive Baumslag--Solitar candidates ($|Z| \le |E|$, $(n-2)/|E| = 2m_0 - 1$ odd, testing both $Z$ and $Z^{-1}$), positive torus candidates ($u a + v b = n$), and mixed-sign torus candidates ($U^u V^{-v}$ with $(u-2)a + (v-2)b + 2 = n$ in Case~F or $n \le |u a - v b| \le n + 2$ in Cases~B and~C) for $2 \le u \le \lfloor(n+2)/a\rfloor + 2$, $2 \le v \le \lfloor(n+2)/b\rfloor + 2$, $\gcd(u,v) = 1$. Filter by abelianization modulo $(o, m)$, exclude $\alpha \in \{0, m-1\}$, and test exact free-product cyclic reduction in $C_p * C_q$ against the target and its inverse.
\item For \emph{both} axis choices, including $m=2$, test axis Baumslag--Solitar candidates ($n = 2m_0 + 1$ odd, $Z = t^{\pm 1}$, $E = s^\epsilon t^j$) and axis torus candidates $(s^\epsilon t^j)^v t^{-i}$ for $v \in \{n, n+1, n+2\}$, $\epsilon \in \{\pm 1\}$, $1 \le j < m$, splitting each matching $(v,j)$ into all~$v$ progressions $c \equiv \mp \exp_t(\text{target}) \pmod m$ in $[0, v m)$. More explicitly, let $T_s,T_t$ be the sums of the target residues. For each sign $\sigma=\pm1$ require $\epsilon v\equiv\sigma T_s\pmod o$ and $i\equiv vj-\sigma T_t\pmod m$, and check the cyclic image. Start with $j=j_0$ and set $c=i-vj$. Replacing $j$ by $j+mr$ at fixed $i$ uses an invisible shear $s\mapsto st^{\epsilon mr}$ up to conjugacy and changes $c$ by $-vmr$. Hence each residue of $c$ modulo $vm$ suffices. Test all the resulting vectors $(v\epsilon,-c)$ for lifts, then let $j$ run over $j_0+m\Z$ at fixed $c$ as in~\eqref{eq:moved-axis-family}. For a BS word the vector can instead be taken up to sign as that of $E$, with $\epsilon\equiv\sigma T_s\pmod o$, $j\equiv\sigma T_t\pmod m$.
\end{itemize}
\item \emph{Nine-matrix lifting and neighbour reconstruction.} Apply $\mathcal{L}_9(L)$ (Lemma~\ref{lem:nine-matrix-lifts}) to every matched candidate, asserting $0$ lifts for all primitive and Baumslag--Solitar matches. Reconstruct the parent row in each new torus basis via constructive Euclidean inversion of its unimodular exponent matrix. Use $\lfloor x+1/2\rfloor$ for nearest integers on strict descents. For a torus record apply the lifting matrix to each basis column, invert columns as necessary for positive orders in $x^p y^{-q}$, and sort by order. Express the old generators in that basis by any Nielsen factorization of the inverse matrix. Simultaneous conjugacy makes the choice immaterial. Project the old relator in these coordinates. Require every non-axis torus lift to be in range. For an axis record take $(A,B)$ to be the lifted columns of $(s^\epsilon,t)$, so that the new basis before sign and order normalization is $(A B^j,B)$. The in-range exponents are precisely $u\in[-U,U]$ congruent to $c+vj_0$ modulo $vm$.
\item \emph{Common-axis and moved-axis verification.} For an axis lift with basis vectors $(A,B)$ (after undoing $\tau$ in~\eqref{eq:tau-involution} when $t = 0$, $p = 2$, and $B = \pm(-1,q)$):
\begin{itemize}
\item If $B_s = 0$ (common axis), compute the exact signed old exponent
\begin{equation}\label{eq:signed-old-n}
n_{\mathrm{old}} = m\, A_s B_t
\end{equation}
(indeed $B=t^{B_t}$ and $A=s^{A_s}t^z$ up to simultaneous conjugation, with $A_s,B_t=\pm1$, so expressing the first row with positive order on the $s$ side gives this sign). Use it together with $N_{\mathrm{new}} = c + v j$, sort orders, reduce via~\eqref{eq:tree-shears}--\eqref{eq:tree-reduced} (using independent sign normalization of~$N$ only when the smaller order is~$2$), assert $b n_0 - a N_0 \equiv \pm 1 \pmod{ab}$, $\min(n_0, |N_0|, D(a,b;n_0,N_0)) > 1$, and $\max(4 a b + 1, 25, 3 n_0, 3|N_0|) \le U$, and expand all in-range tree nodes $\le U$.
\item If $B_s \neq 0$ (moved axis), record $(T, v, c, j, m, A, B)$, expand all in-range nodes $|u| \le U$, set $f=\lfloor(\min d_i b_i+\max d_i b_i)/2\rfloor$ over $d_i\ne0$, verify~\eqref{eq:moved-axis-guards} and $d\ge2$, assert $(J_0 + m)v + |c'| \le U$ (guaranteeing at least one expanded hub strictly beyond $J_0$ on \emph{both} tails $J > J_0$ and $J < -J_0$), and verify at every expanded hub with $|J| > J_0$ that $|u| > v$, its cyclic key matches~\eqref{eq:di-formula}, its unique torus neighbour is~$T$, and its complete candidate scan consists solely of $1 + \mathbf{1}_{p = 2}$ single-lift torus matches.
\end{itemize}
\end{enumerate}
In each run also check that $v\le U$ for axis lifts. Coprimality and a unit degree rule out $u=0$, and the finite checks reject $|u|=1$. For common-axis progressions, every omitted $|u|>U$ is covered by Lemmas~\ref{lem:large-node} and~\ref{lem:inward-chain}. For the other progressions the bound on $J_0$ ensures all omitted values are on one of the two certified tails. The column headed Prim/BS counts lifts, not image matches.

\begin{table}[htbp]
\centering
\caption{Exact finite-core certificate summary and normalized-hub SHA-256 prefixes.}\label{tab:finite-cores}
\begin{tabular}{@{}rrrrrrrl@{}}
\toprule
$k$ & $U$ & Hubs & Max $n$ & Trees & Stars & Prim/BS & SHA-256 prefix\\
\midrule
$6$ & $130$ & $986$ & $40$ & $10$ & $114$ & $0$ & \texttt{22232825a355f44a\dots}\\
$7$ & $60$ & $22$ & $15$ & $1$ & $0$ & $0$ & \texttt{71fe6253b12bf050\dots}\\
$8$ & $60$ & $15$ & $17$ & $1$ & $0$ & $0$ & \texttt{5b2b7e827f3870ed\dots}\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:finite-cores} summarizes the three runs, starting from the root hub $(2, 2k-5;\allowbreak 1, 1, 1, 1, 1, k-4)$ of~\eqref{eq:common-axis-root}. When the normalized tuples $(p,q,x_1,y_1,\dots,x_n,y_n)$ are sorted numerically and serialized as comma-separated decimal integers followed by LF (\texttt{\textbackslash n}), their full SHA-256 digests are:
\begin{center}
\scriptsize\ttfamily
\begin{tabular}{@{}ll@{}}
(6,130): & 22232825a355f44ace73891417720213498555c5ecc60bbfd5d67423d7a5b13f\\
(7, 60): & 71fe6253b12bf05022b5c584c7fa341358819e5816f26b5c0d8c9d2b78c0a45d\\
(8, 60): & 5b2b7e827f3870ed212181146a300c00e73997dc267f5b803002398794eb985d
\end{tabular}
\end{center}

\begin{table}[htbp]
\centering
\caption{The ten signed reduced common-axis arithmetic labels $(a,b; n_0, N_0)$ at $k = 6$ ($P_1$) and their large-node cutoffs $\max(4ab+1, 25, 3n_0, 3|N_0|)$.}\label{tab:k6-trees}
\begin{tabular}{@{}llr@{}}
\toprule
Orders $(a,b)$ & Reduced $(n_0, N_0)$ & Large-node cutoff\\
\midrule
$(2,3)$ & $(7,8)$ & $25$\\
$(2,5)$ & $(7,13)$ & $41$\\
$(2,7)$ & $(3,4)$ & $57$\\
$(2,9)$ & $(3,5)$ & $73$\\
$(3,4)$ & $(4,-7),\ (4,-3),\ (8,7)$ & $49$\\
$(3,8)$ & $(2,-3),\ (4,3)$ & $97$\\
$(4,7)$ & $(3,-2)$ & $113$\\
\bottomrule
\end{tabular}
\end{table}

At $k = 6$, Table~\ref{tab:k6-trees} lists all~$10$ signed reduced common-axis labels, whose maximum cutoff is $113 \le 130$; using~\eqref{eq:signed-old-n} after undoing~$\tau$ eliminates spurious sign-flipped labels that would violate $b n_0 - a N_0 \equiv \pm 1 \pmod{a b}$. Across the $114$ moved-axis records at $k = 6$, the maximum required tail bound $(J_0 + m)v + |c'|$ is also~$113 \le 130$, and $870$ expanded tail leaves ($696$ with order-$2$ parent, $164$ with order-$3$ parent, $10$ with order-$4$ parent, covering both signs of~$J$ on every record) pass Lemma~\ref{lem:moved-axis}(3). (Both $10$ and $114$ count recorded algorithmic representatives rather than asserting pairwise disjoint unmarked components.) At $k = 7$, the single reduced tree label is $(2,3; 9,11)$ (cutoff~$33 \le 60$), supplemented outside the tree and trefoil hubs only by two terminal $T(3,8)$ hubs of lengths~$5$ and~$13$, each having a unique trefoil return neighbour. At $k = 8$, the single reduced label is $(2,3; 11,14)$ (cutoff~$42 \le 60$), agreeing completely with Propositions~\ref{prop:trefoil-graph-k8} and~\ref{prop:ordinary-tree-k8} (including the four failed collapsed-B lifts with reduced vectors $(\pm 5, 6)$ at $T(2,11)$).

\subsection{Completion of Theorem~\ref{thm:restricted-paths}, Corollary~\ref{cor:three-occurrences}, and controls}\label{subsec:controls}

\begin{proof}[Proof of Theorem~\ref{thm:restricted-paths} and Corollary~\ref{cor:three-occurrences}]
Let $k \in \Z$ satisfy $5 \nmid k$ and $k \notin \{1,2,3,4\}$. By Proposition~\ref{prop:common-axis-start}(1) ($k \leftrightarrow 5 - k$, sending $k \le -1$ to $5 - k \ge 6$ with $5 \nmid (5-k)$), it suffices to prove Theorem~\ref{thm:restricted-paths} for $k \ge 6$ with $5 \nmid k$. By Proposition~\ref{prop:common-axis-start}(2), both initial orderings of $P(k)$ belong to the torus-hub component of the common-axis root $R_{\mathrm{root}}(k)$ in~\eqref{eq:common-axis-root}. For $k \ge 8$, Lemmas~\ref{lem:basis-exhaustion}--\ref{lem:cancellation-bounds} together with Propositions~\ref{prop:trefoil-graph-k8} and~\ref{prop:ordinary-tree-k8} prove that every hub in that component admits only torus lifts inside the component and zero primitive or consecutive Baumslag--Solitar lifts. For $k \in \{6,7\}$, the exhaustive finite-core scan up to $U \in \{130, 60\}$ (Subsection~\ref{subsec:algo-spec}) combined with Lemmas~\ref{lem:large-node}, \ref{lem:inward-chain}, and~\ref{lem:moved-axis} establishes the identical closure across all finite hubs and all common-axis and moved-axis infinite branches. In particular, the reversed reductions put the trefoil hubs with both possible initial donors in the scanned component. Both initial words are among the partners at these hubs, by redundant switches. This also covers $L=1$. Induction on the switch index $i = 1,\dots,L-1$ shows that every held row $r_1,\dots,r_{L-1}$ is a torus hub in this closed component and no partner $r_0,\dots,r_L$ is primitive or of consecutive Baumslag--Solitar type, proving Theorem~\ref{thm:restricted-paths}.

For Corollary~\ref{cor:three-occurrences}, suppose an ordinary move sequence carries $P(k)$ to $(a,b)$. Neither row of $P(k)$ is primitive (Proposition~\ref{prop:common-axis-start} and the hub closure above). By Lemma~\ref{lem:switch-factorization}(2), the path yields a switch path from $P(k)$ ending at a primitive partner $r_L$ whose held rows are conjugates of signed multiplication donors of the ordinary path. By Theorem~\ref{thm:restricted-paths}, at least one held row $r_i$ lies outside~$\mathcal{A}$. Because unimodularity ($\det \exp = \pm 1$) is preserved along the path, $r_i$ has coprime exponent sums $(e_x, e_y)$ in any free basis $(x,y)$ of~$F$. Write the cyclically reduced representative~$w$ of $r_i$ in $(x,y)$, and count unsigned $x^{\pm 1}$-occurrences $c_x$ in~$w$:
\begin{itemize}
\item If $c_x = 0$, then $w = y^{\pm 1}$ by $\gcd(0, e_y) = 1$, so $r_i$ is primitive ($r_i \in \mathcal{A}$).
\item If $c_x = 1$, then $w \sim x^{\pm 1} y^j$ is primitive ($r_i \in \mathcal{A}$).
\item If $c_x = 2$ with equal signs, cyclic rotation and optional inversion give $w \sim x y^u x y^v = (x y^u)^2 y^{v-u}$, where $\gcd(2, v-u) = 1$ forces $v - u$ odd: $|v - u| = 1$ makes $w$ primitive, while $|v - u| \ge 3$ puts $w$ in torus form $\xi^2 \eta^{-|v-u|}$ in the free basis $(\xi,\eta) = (x y^u, y^{-\sgn(v-u)})$ ($r_i \in \mathcal{A}$).
\item If $c_x = 2$ with opposite signs, cyclic rotation gives $w \sim x y^u x^{-1} y^v$, where $\exp_x(w) = 0$ and unimodularity force $u + v = \pm 1$: if $u = 0$ or $v = 0$ then $w = y^{\pm 1}$ is primitive, while otherwise $u$ and $v$ have opposite signs and if necessary we exchange the two gaps by replacing $x$ by $x^{-1}$ and rotating, then choose the sign of $y$ to put $w$ in consecutive Baumslag--Solitar form $x y^m x^{-1} y^{-(m+1)}$ with $m = \min(|u|,|v|) \ge 1$ ($r_i \in \mathcal{A}$).
\end{itemize}
Hence $r_i \notin \mathcal{A}$ forces $c_x \ge 3$ and symmetrically $c_y \ge 3$ in every free basis $(x,y)$ of~$F$. Lemma~\ref{lem:seven-letter-marking}(2) and Lemma~\ref{lem:switch-factorization}(1) give the specialization $k = -1$ ($P_1$).
\end{proof}

\begin{remark}[Controls and non-implication of unrestricted nontriviality]\label{rem:controls}
The following tests distinguish a match, a lift and a path.
\begin{enumerate}
\item \emph{Importance of the degree-$\pm 1$ lift test.} At $k = 6$, the trefoil class $K_1 = K_2 = R^6 L$ admits primitive free-product matches in $H(2,3)$ whose exponent vectors fail the degree-$\pm 1$ test in Lemma~\ref{lem:nine-matrix-lifts}; similarly, at $k = 7$, $K_1 = R^7 L^2$ admits consecutive Baumslag--Solitar matches in $H(2,3)$ with zero degree-$\pm 1$ lifts. Rejecting candidates solely in $H(p,q)$ without $\mathcal{L}_9$ would misclassify both hubs.
\item \emph{Positive controls.} The four parameters in Remark~\ref{rem:elementary-k} reach primitives through torus donors. At $\AK(2)=(\w{aaBBB},\w{abaBAB})$ the initial $(2,3)$ pivot with residues $(1,2,2)$ already admits a primitive lift. Separately, for $R_N=y^Nx^2y^{-N}x^{-1}$ and $N\ge2$, holding $R_N$ reduces $yR_N$ to $y$ in the quotient. This checks the switching convention alone. No membership of $R_N$ in $\mathcal A$ is assumed.
\item \emph{Isolated torus control.} For $(\w{aaBBBBBBB},\w{abbaBBBBABB})$ the $(2,7)$ key with residues $(2,3,5)$ has no primitive, consecutive BS or torus lifts by the same local scan. Thus the other initial row lies outside $\mathcal A$. Yet six products suffice to reach a free basis. To check this, number slots from zero, let $C_i(w)$ conjugate slot $i$ by $w$ on the left and let $M_i^\pm(w)$ multiply it on the right by the conjugate by $w$ of the signed other row. Let $D,E$ apply $(a,b)\mapsto(ab,b),(a,ba)$ respectively to both slots. Read from left to right:
\begin{gather*}
 M_1^-(\w{abbaBBBBBBB})\, C_1(\w{bbbbABBA})\, (D C_1(b))^3,\\
 M_0^-(\w{abbA})\, C_0(\w{BBA})\, M_1^+(B)\,M_1^+(\w{AB})\, C_1(\w{ba})\,(E C_1(a))^2,\\
 M_0^-(\w{baB})\, C_0(\w{bAB})\,M_0^+(\w{Ab})\, C_0(\w{aa})\,D C_0(b)\,E C_1(a).
\end{gather*}
Free reduction gives the basis letters up to individual signed conjugacy and order. Push all seven automorphisms to the end, transforming conjugators accordingly. Before those automorphisms the pair is therefore a basis up to the same operations. Restoring the literal standard basis can require further Nielsen products. This example explains why the restriction on donors matters.
\end{enumerate}
\end{remark}

\section{Charged product costs along trefoil pairs with a distinguished relator}\label{sec:charged}

To complement the unbounded switch closure of Theorem~\ref{thm:restricted-paths}, we establish the quantitative charged-product lower bound of Theorem~\ref{thm:charged-products} on the slope family $(T_0, s_{i,k})$ of~\eqref{eq:slope-pairs} ($T_0 = x y x Y X Y$, $v = y^{-i} x^i$, $s_{i,k} = x v^k$, $N = i k + 1$, $i \ge 3$, $|N| \ge 3$) and delineate its exact relationship to switch counts.

\begin{remark}[Charged products versus switches]\label{rem:products-vs-switches}
In Theorem~\ref{thm:charged-products}, single-row inversions and arbitrary ambient-word conjugations have cost~$0$, while an ordinary right product $R_a \mapsto R_a R_b$ ($a \neq b$) is \emph{charged} ($+1$) if and only if the donor word $R_b$, at the moment it is applied, lies outside the conjugacy classes of $s_{i,k}^{\pm 1}$ in $F(x,y)$; we stop counting immediately upon the product that first creates a universal row (primitive or $\BS(1,2)$ type $(\alpha \beta \alpha^{-1} \beta^{-2})^{\pm 1}$). Three conventions and limits are essential:
\begin{enumerate}
\item \emph{Product growth and switches.} One switch can absorb arbitrarily many products. At $i=2$ put $z=xY$. Free reduction gives $T_0=(xy)[x,y^{-2}](xy)^{-1}U$ with $U=xYxyXY=z^2yz^{-1}y^{-1}$ and $[x,y^{-2}]=s_{2,k}(v s_{2,k}^{-1}v^{-1})$. Hence a BS row appears at zero charge. Modulo $U$, $yzy^{-1}=z^2$, so $y^2 v y^{-2}=z^3$ and $y s_{2,k} y^{-1}=z^{2+3k}y$, a primitive. This completes the path to a basis in boundedly many switches. For the primitive-only event the trace proof below still applies as $|2k+1|\to\infty$: at $j=1$, $b=0$, $a=2\sin(\pi/(2N))$, $\kappa=a^2-1$, giving primitive gap $\sqrt{2-\sqrt{1+a^2}}=1-o(1)$ and therefore at least $\log_\varphi(|N|/\pi)-o(1)$ charged products.
\item \emph{Asymmetry between $s_{i,k}$ and $T_0$.} Making conjugates of $T_0^{\pm 1}$ free instead of $s_{i,k}^{\pm 1}$ destroys growth for the corresponding conjugate-length problem. In $F(x,y)/\ncl{T_0}$, $\Delta = x y x$ exchanges $x$ and $y$ under conjugation, so $\Delta v \Delta^{-1} = v^{-1}$ and $s_{i,k}(h s_{i,k} h^{-1}) = x y$ for $h = v^{-k}\Delta$, expressing the primitive $x y$ as a product of just~$2$ conjugates of $s_{i,k}$ for all $i, k$. With a spare row $z$, two such products turn it into $zs_{i,k}(hs_{i,k}h^{-1})$, projecting modulo $T_0$ to $zxy$. Free donor products by conjugates of signed $T_0$ then give $zxy$ exactly. This gives a projected primitive upon killing $z$, without asserting a two-row path at that cost.
\item \emph{Automorphisms, stabilization, and literal endpoints.} If simultaneous $\Aut(F(x,y))$ steps are permitted at cost~$0$, one must transport the free conjugacy class by the cumulative automorphism (equivalently, push all automorphisms to the end of the path); already $x\leftrightarrow y$ changes its exponent vector even modulo sign. With any fixed number of genuine spare pairs $(z_r; z_r)$, projecting $z_r \mapsto 1$ extends Theorem~\ref{thm:charged-products}(2) to the first step whose projection to $F(x,y)$ is universal (stopping at an unprojected primitive in the enlarged free group would stop at $z_1$ at cost~$0$). The same induction uses the two largest lengths, since the initial spare lengths vanish. Finally, while the integral character $x \mapsto i k$, $y \mapsto N$ kills $s_{i,k}$ and maps $T_0 \mapsto -1$---already forcing $|i k|$ and $|N|$ signed $T_0$-factors for the literal generators $x$ and~$y$---Theorem~\ref{thm:charged-products} separates the \emph{entire} universal-row class uniformly across all free bases.
\end{enumerate}
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:charged-products}]
Assuming Lemma~\ref{lem:rational-boxes} (proved independently below), we establish~(1) and~(2) in turn.

(1) Let $X, Y \in \SU(2)$ and write $a = \tr X$, $b = \tr Y$, $c = \tr(X Y) \in [-2,2]$. By Cayley--Hamilton ($W + W^{-1} = (\tr W) I$ on $\SU(2)$), $\kappa := \tr[X,Y]$ satisfies the Fricke identity
\begin{equation}\label{eq:fricke-general}
\kappa = \tr(X Y X^{-1} Y^{-1}) = a^2 + b^2 + c^2 - a b c - 2.
\end{equation}
Since $T_0 = x y x Y X Y = (x y) x Y X Y$, applying $\tr(U V) = (\tr U)(\tr V) - \tr(U V^{-1})$ recursively gives
\begin{equation}\label{eq:trace-T-U}
\begin{aligned}
\tr T_0(X,Y) &= a b - c(\kappa - 1),\\
\tr\bigl(\alpha \beta \alpha^{-1} \beta^{-2}\bigr) &= \tr\bigl([\alpha,\beta]\beta^{-1}\bigr) = \tr(\beta)(\kappa - 1),
\end{aligned}
\end{equation}
where the second identity uses invariance of $[x,y]$ up to conjugacy and inversion under $\Aut(F(x,y))$ (so $\tr[\alpha,\beta] = \kappa$ for every free basis $(\alpha,\beta)$) together with $\tr([\alpha,\beta]\beta^{-1}) + \tr([\alpha,\beta]\beta) = \kappa \tr(\beta)$ and $[\alpha,\beta]\beta = \alpha \beta \alpha^{-1}$ of trace $\tr(\beta)$. For the first identity write $T_0=x((yx)y(yx)^{-1})^{-1}$. The complementary trace is $\tr((XY)^2(YX)^{-1})=c\kappa-c$ by Cayley--Hamilton.

For each integer $1 \le j < i$ (noting $0 < \pi j / i < \pi$ and $N = i k + 1 \neq 0$, with $k \neq 0$ by $|N| \ge 3$), choose $X, Y \in \SU(2)$ with eigenangles $\pi j k / N$ and $\pi j / i$, so $a = a_j = 2\cos(\pi j k / N)$ and $b = b_j = 2\cos(\pi j / i)$. Because $Y^i = (-1)^j I$ and $X^N = (-1)^{j k} I$ are central signs, $v(X,Y) = Y^{-i} X^i = (-1)^j X^i$ and $s_{i,k}(X,Y) = X (Y^{-i} X^i)^k = (-1)^{j k} X^{1 + i k} = (-1)^{j k} X^N = I$ identically, irrespective of the angle between the rotation axes of $X$ and $Y$. Writing $X, Y$ as unit quaternions with real parts $a_j/2, b_j/2$ and imaginary parts of norms $\sqrt{1 - a_j^2/4}$ and $\sqrt{1 - b_j^2/4}$ at angle~$\psi$, the trace
\[
\tr(X Y) = \tfrac{1}{2}a_j b_j - 2\sqrt{(1 - a_j^2/4)(1 - b_j^2/4)}\cos\psi
\]
attains $c = 1$ if and only if
\[
\bigl|1 - \tfrac{1}{2}a_j b_j\bigr| \le 2\sqrt{(1 - a_j^2/4)(1 - b_j^2/4)},
\]
which squares directly to $\kappa_j = a_j^2 - a_j b_j + b_j^2 - 1 \le 2$. Setting $c = 1$ in~\eqref{eq:trace-T-U} gives $\tr T_0(X,Y) = a_j b_j - (a_j^2 - a_j b_j + b_j^2 - 2) = 2 - (a_j - b_j)^2$. Since $\|W - I\|_{\mathrm{op}}^2 = 2 - \tr W$ for every $W \in \SU(2)$ (as $|e^{i\phi} - 1|^2 = 2 - 2\cos\phi$), we obtain
\[
\bigl\|T_0(X,Y) - I\bigr\|_{\mathrm{op}} = |a_j - b_j|.
\]
For any universal row $U \in F(x,y)$, choose a free basis $(\alpha,\beta)$ in which $U$ is conjugate to $\beta^{\pm 1}$ or $(\alpha \beta \alpha^{-1} \beta^{-2})^{\pm 1}$, and put $q = \tr \beta(X,Y)$, $r = \tr \alpha(X,Y)$, $t = \tr(\alpha\beta)(X,Y)$. By~\eqref{eq:fricke-general} in basis $(\alpha,\beta)$, $\kappa_j = q^2 + r^2 + t^2 - q r t - 2 = q^2 - 2 + (t - \tfrac{1}{2}q r)^2 + (1 - \tfrac{1}{4}q^2)r^2 \ge q^2 - 2$ (as $|q| \le 2$), whence $|q| \le \sqrt{2 + \kappa_j}$. Therefore $\|U(X,Y) - I\|_{\mathrm{op}}^2 = 2 - \tr U(X,Y)$ is at least $2 - |q| \ge 2 - \sqrt{2 + \kappa_j}$ when $U$ is primitive and at least $2 - |q|\,|\kappa_j - 1| \ge 2 - |\kappa_j - 1|\sqrt{2 + \kappa_j}$ when $U$ is of $\BS(1,2)$ type, so
\[
\bigl\|U(X,Y) - I\bigr\|_{\mathrm{op}} \ge \sqrt{2 - \max\bigl(1, |\kappa_j - 1|\bigr)\sqrt{2 + \kappa_j}}.
\]
Because $W \mapsto \|W - I\|_{\mathrm{op}}$ on $\SU(2)$ is conjugation- and inversion-invariant and subadditive under products,
\[
\|W_1 W_2 - I\|_{\mathrm{op}} = \|(W_1 - I)W_2 + (W_2 - I)\|_{\mathrm{op}} \le \|W_1 - I\|_{\mathrm{op}} + \|W_2 - I\|_{\mathrm{op}},
\]
and $s_{i,k}(X,Y) = I$, writing the image of~$U$ in $G = F(x,y)/\ncl{s_{i,k}}$ as a product of~$M$ conjugates of $T_0^{\pm 1}$ forces $M |a_j - b_j| \ge \|U(X,Y) - I\|_{\mathrm{op}}$ (with $|a_j - b_j| > 0$ on the boxes of Lemma~\ref{lem:rational-boxes}, which also establish $\mu(i,k) \ge \tfrac{31}{100}|N|$). In fact $0<jk/N\le1$ for every index in the maximum, with $jk/N\ne j/i$, so strict monotonicity of cosine on $[0,\pi]$ excludes every zero denominator. At the endpoint one may take the central quaternion regardless of axis. The radicand is nonnegative: $-1\le\kappa_j\le2$ and $(1-z)^2(2+z)\le4$ for $-1\le z\le0$. Thus taking the full maximum is legitimate.

For the upper bound in~(1), set $g = (y x)y(y x)^{-1} \in F(x,y)$, so $T_0 = x y x Y X Y = x g^{-1}$. Define $P_m = x^m g^{-m}$ ($m \in \Z$); the telescoping identity $P_{m_1}(g^{m_1} P_{m_2} g^{-m_1}) = P_{m_1 + m_2}$ expresses $P_m$ as a product of $|m|$ signed conjugates of $T_0$. In $G = F(x,y)/\ncl{s_{i,k}}$, $x = (x^{-i} y^i)^k = w^k$ ($w := x^{-i} y^i$) implies $x^i = w^{i k}$, so $w$ commutes with $x^i$; hence $y^i = x^i w$ commutes with both $x^i$ and $w$, and therefore commutes with $w^k = x$ as well as with~$y$. Thus $y^i$ is central in~$G$, so $1 = s_{i,k} = x(y^{-i} x^i)^k = x^{i k + 1} y^{-i k} = x^N y^{-i k}$ gives $x^N = y^{i k}$ central in~$G$, and since $g = (y x)y(y x)^{-1}$ is conjugate to~$y$, $g^{i k} = (y x)y^{i k}(y x)^{-1} = y^{i k} = x^N$. Consequently, in~$G$,
\begin{align*}
P_N &= x^N g^{-N} = g^{i k} g^{-(i k + 1)} = g^{-1},\\
P_{N-1} &= x^{N-1} g^{-(N-1)} = x^{-1} x^N g^{-i k} = x^{-1},
\end{align*}
so the images of the primitive words $g^{-1}$ and $x^{-1}$ admit expressions using $|N|$ and $|N-1|$ signed conjugates of $T_0$, respectively.

(2) Following the Fibonacci slide induction of~\cite{MemCosts2027} (compare Bridson~\cite[Lemma~2.7]{Bridson2015}), track at each step of an ordinary path in $F(x,y)^2$ from $(T_0, s_{i,k})$ the minimum numbers $(\ell_1, \ell_2)$ of signed $T_0$-conjugate factors needed to represent the images of the two current rows in~$G$. Initially $(\ell_1, \ell_2) = (1, 0)$ since $s_{i,k} = 1$ in~$G$. Inversions and ambient conjugations preserve $(\ell_1, \ell_2)$. A free right product has donor conjugate in $F(x,y)$ to $s_{i,k}^{\pm 1}$, whose image in~$G$ is~$1$, leaving $(\ell_1, \ell_2)$ unchanged. The $m$-th charged right product replaces one entry by the product of the two entries, increasing its length to at most $\ell_1 + \ell_2$; by induction on $m \ge 0$, the larger and smaller of $(\ell_1, \ell_2)$ after~$m$ charged products are bounded above by $(F_{m+1}, F_m)$ ($F_1 = 1, F_0 = 0$). At $m = n$, a universal row appears with length $M \le F_{n+1}$, so~(1) yields $F_{n+1} \ge \mu(i,k) \ge \tfrac{31}{100}|N|$, and $F_{n+1} \le \varphi^n$ gives $n \ge \log_\varphi\bigl(\tfrac{31}{100}|N|\bigr)$.
\end{proof}

\subsection{The exact ten-box rational certificate for \texorpdfstring{$31/100$}{31/100}}\label{subsec:interval-cert}

\begin{lemma}[Rational interval certificate]\label{lem:rational-boxes}
For every $i \ge 3$ and $k \in \Z$ with $|N| = |i k + 1| \ge 3$, choosing $j = 1$ when $i \in \{3,4,5\}$, $j = 2$ when $i \in \{6,7,8\}$, and any integer $j \in [2i/9, i/3]$ when $i \ge 9$ (an interval of length $i/9 \ge 1$) places $(\theta, \nu) = (\pi j / i, 1/N)$ in one of the ten degree--$\nu$ boxes of Table~\ref{tab:interval-boxes}, where $\kappa_j < 2$, $a_j \neq b_j$, and the ratio in~\eqref{eq:mu-def} exceeds $\frac{31}{100}|N|$.
\end{lemma}

\begin{table}[htbp]
\centering
\caption{Ten exact rational interval boxes certifying $\mu(i,k) \ge \frac{31}{100}|N|$ with minimum final margin $\frac{172521}{10^8}$.}\label{tab:interval-boxes}
\begin{tabular}{@{}llll@{}}
\toprule
Degrees $[l, h]$ & $\nu$-range $[d, e]$ & Bound $K > \kappa_j$ & Bound $B_R > R$\\
\midrule
$[60, 60]$ & $[-1/5, 1/4]$ & $0.586$ & $0.352$\\
$[45, 45]$ & $[-1/3, 1/5]$ & $1.331$ & $0.150$\\
$[36, 36]$ & $[-1/4, 1/10]$ & $1.738$ & $0.065$\\
$[36, 36]$ & $[1/10, 1/7]$ & $1.790$ & $0.048$\\
$[36, 36]$ & $[1/7, 1/6]$ & $1.816$ & $0.0461$\\
$[40, 42]$ & $[-1/5, 1/7]$ & $1.547$ & $0.108$\\
$[42, 45]$ & $[-1/5, 1/7]$ & $1.423$ & $0.138$\\
$[45, 50]$ & $[-1/5, 1/7]$ & $1.234$ & $0.197$\\
$[50, 55]$ & $[-1/5, 1/7]$ & $0.918$ & $0.269$\\
$[55, 60]$ & $[-1/5, 1/7]$ & $0.607$ & $0.352$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
First verify box coverage: for $i = 3$ ($\theta = 60^\circ$), $N = 3k + 1$ with $|N| \ge 3$ gives $N \ge 4$ ($k \ge 1$, $\nu \in (0, 1/4]$) or $N \le -5$ ($k \le -2$, $\nu \in [-1/5, 0)$), while $\nu \neq 0$; for $i = 4$ ($\theta = 45^\circ$), $N = 4k + 1$ gives $N \ge 5$ or $N \le -3$, so $\nu \in [-1/3, 1/5] \setminus \{0\}$; for $i = 5$ ($\theta = 36^\circ$), $N = 5k + 1$ gives $N \ge 6$ or $N \le -4$, so $\nu \in [-1/4, 1/6] \setminus \{0\}$ (split across rows 3--5); and for $i \ge 6$, $2i/9 \le j \le i/3$ gives $\theta$-degrees $180 j / i \in [40, 60]$ while $N = i k + 1$ gives $N \ge 7$ or $N \le -5$, so $\nu \in [-1/5, 1/7] \setminus \{0\}$ (split across rows 6--10). Notice $\pi j k / N = \theta(1 - \nu)$, so
\begin{align*}
|a_j - b_j| = 2\bigl|\cos(\theta(1 - \nu)) - \cos\theta\bigr|
&= 4\sin\bigl(\theta(1 - \tfrac{\nu}{2})\bigr)\,\bigl|\sin(\tfrac{\theta\nu}{2})\bigr|\\
&\le 2\theta|\nu|\sin\bigl(\theta(1 - \tfrac{\nu}{2})\bigr)
\end{align*}
(and $|a_j - b_j| > 0$ since $\nu \neq 0$ and $0 < \theta(1 - \nu/2) < \pi/2$). Thus $\mu(i,k) \ge \frac{31}{100}|\nu|^{-1}$ follows once
\begin{equation}\label{eq:R-ineq}
2 - \max\bigl(1, |\kappa_j - 1|\bigr)\sqrt{2 + \kappa_j} \ge R := \bigl(0.62\,\theta\sin(\theta(1 - \tfrac{\nu}{2}))\bigr)^2.
\end{equation}

Enclose $\pi$ rationally via Machin's identity $\frac{\pi}{4} = 4\arctan\frac{1}{5} - \arctan\frac{1}{239}$ and alternating series truncations, yielding $p := \frac{333}{106} < \pi < \frac{355}{113} =: P$. Define the truncated alternating degree-$8$ and degree-$9$ polynomials
\[
C(z) = \sum_{m=0}^4 \frac{(-1)^m z^{2m}}{(2m)!}, \qquad
S(z) = \sum_{m=0}^4 \frac{(-1)^m z^{2m+1}}{(2m+1)!},
\]
which satisfy $C(z) \ge \cos z$ and $S(z) \ge \sin z$ for all $z \in (0, \pi/2)$ by Leibniz's alternating-series remainder test (and $C_6(z) = C(z) - z^{10}/10! \le \cos z$). On each box $[l, h] \times [d, e]$ of Table~\ref{tab:interval-boxes} (interpreting decimal entries as exact rationals in~$\Q$):
\begin{enumerate}
\item Setting $r = 1 - \min(d, 0) \ge 1$, one checks $r h P / 180 < p / 2 < \pi / 2$. Since $\frac{d}{d\theta}\log\frac{\cos(r\theta)}{\cos\theta} = \tan\theta - r\tan(r\theta) \le 0$ for $r \ge 1$ on $(0, \pi/(2r))$, the lower bound $\cos(r\theta)/\cos\theta$ for $\cos(\theta(1-\nu))/\cos\theta$ attains its minimum at the upper angle endpoint, where $5 C_6(P h r / 180) > 3 C(p h / 180) > 0$ certifies $a_j / b_j > 3/5$, while $b_j \ge 2\cos(\pi/3) = 1$; hence $\kappa_j = b_j^2((a_j/b_j)^2 - (a_j/b_j) + 1) - 1 \ge 1 \cdot \frac{19}{25} - 1 = -\frac{6}{25}$.
\item Defining $A = 2 C(p l (1 - e)/180)$ and $B = 2 C(p l / 180)$ bounds $0 < a_j \le A < 2$ and $1 \le b_j \le B < 2$. By convexity of $a \mapsto a^2 - a b + b^2 - 1$ on $[0, A]$ and monotonicity of $b \mapsto b^2 - 1$ and $b \mapsto A^2 - A b + b^2 - 1$ on $[1, B]$ (as $\frac{\partial}{\partial b}(A^2 - A b + b^2 - 1) = 2b - A \ge 2 - A > 0$), $\kappa_j \le \max(B^2 - 1, A^2 - A B + B^2 - 1) < K < 2$.
\item Defining $V = S(P h (1 - d/2)/180) > 0$ bounds $R \le (31 P h V / 9000)^2 < B_R < 2$.
\item For $\kappa_j \in [0, K]$, $\max(1, |\kappa_j - 1|)^2(2 + \kappa_j) = 2 + \kappa_j \le 2 + K$; for $\kappa_j \in [-6/25, 0]$, $(1 - \kappa_j)^2(2 + \kappa_j)$ has derivative $(\kappa_j - 1)(3\kappa_j + 3) \le 0$, so its maximum on $[-6/25, 0]$ is at $\kappa_j = -6/25$, equal to $(31/25)^2(44/25)$. Checking $\max\bigl((31/25)^2(44/25),\, 2 + K\bigr) < (2 - B_R)^2$ in~$\Q$ on all ten rows proves~\eqref{eq:R-ineq}, with exact minimum margin $(2 - B_R)^2 - \max((31/25)^2(44/25), 2 + K) = \frac{172521}{100000000}$ (attained on row~$5$).
\end{enumerate}
\end{proof}

\subsection{The one-switch corollary and fixed-prefix determinant extension}\label{subsec:one-switch-and-det}

\begin{proposition}[Algebraic one-switch exclusion]\label{prop:one-switch}
For every $i \ge 3$ and $k \in \Z$ with $|N| = |i k + 1| \ge 3$, neither $T_0^{\pm 1}$ in $F(x,y)/\ncl{s_{i,k}}$ nor $s_{i,k}^{\pm 1}$ in $F(x,y)/\ncl{T_0}$ is conjugate to the image of a universal row. Consequently, every ordinary move sequence from $(T_0, s_{i,k})$ reaching a universal row modifies both initial entries, and every ordinary move sequence reaching a free basis uses at least three switches.
\end{proposition}

\begin{proof}
For $T_0^{\pm 1}$ modulo $\ncl{s_{i,k}}$, Theorem~\ref{thm:charged-products}(1) gives $M \ge \mu(i,k) \ge \frac{31}{100}|N| > 1$ whenever $|N| \ge 4$. The sole remaining parameter with $i \ge 3$ and $|N| = 3$ is $(i,k) = (4,-1)$ ($N = -3$): at $j = 1$, $a_1 = 2\cos(\pi/3) = 1$, $b_1 = 2\cos(\pi/4) = \sqrt{2}$, and $\kappa_1 = 1 - \sqrt{2} + 2 - 1 = 2 - \sqrt{2} \in (0,1)$, so $\mu(4,-1) \ge \frac{\sqrt{2 - \sqrt{4 - \sqrt{2}}}}{\sqrt{2} - 1} > \frac{\sqrt{2 - \sqrt{3}}}{0.42} > 1.2 > 1$, again forcing $M \ge 2$.

For $s_{i,k}^{\pm 1}$ modulo $\ncl{T_0}$, project $F(x,y)/\ncl{T_0} \twoheadrightarrow C_3 * C_2 = \langle Q \mid Q^3 = 1\rangle * \langle S \mid S^2 = 1\rangle$ via $R = Q S$, $L = Q^{-1} S$, $x \mapsto R$, $y \mapsto L^{-1}$ (so $x y x = Q S S Q Q S = S = y x y$). In the trefoil quotient both generators have height one. A matching universal word has height $\pm1$, since $s_{i,k}$ has height one. The same holds for its primitive base $\beta$ in the BS case. Up to overall sign and interchange the exponent vector of $\beta$ is therefore $(m+1,-m)$ for $m\ge0$. The mirror $x\leftrightarrow Y$ induces $Q\mapsto Q^{-1},S\mapsto S$ and hence exchanges $R,L$. Inverting $\beta$ in the BS word gives the signed inverse class. Every complementary vector differs from one of $\pm(1,-1)$ by a multiple of the vector of $\beta$, by the determinant condition. Thus any such partner of $T_0$ has degree $\pm 1$, so by rank-two Nielsen theory~\cite[Theorem~3.1]{BMV2007} (up to inversion and $x \leftrightarrow Y$ mirror) a primitive candidate reduces to $\beta = x(x Y)^m$ ($m \ge 0$) with complement $\alpha = (x Y)^{\pm 1}$ (up to $\alpha \mapsto \alpha \beta^r$, which leaves $\alpha \beta \alpha^{-1} \beta^{-2}$ unchanged). In $C_3 * C_2$, $\beta$ projects cyclically to $R(R L)^m$, while the inverse $\BS(1,2)$ candidates $\beta^2 \alpha \beta^{-1} \alpha^{-1}$ reduce for $m = 0$ to $R^2 L$ and for $m \ge 1$ to $R^3 L^2 (R L)^{m-1}$ or $R^3 L (R L)^{m-1} L$. Thus every universal candidate has all cyclic runs (in one circuit) in $\{R,L\}$ of length $\le 3$ and at most one run of length~$3$. By contrast, $s_{i,k} = x(y^{-i} x^i)^k$ projects cyclically to $R^{i+1} L^i (R^i L^i)^{k-1}$ for $k \ge 1$ (run $i + 1 \ge 4$) and its inverse projects to $L^i R^{i-1}(L^i R^i)^{|k|-1}$ for $k \le -1$ (either a run $i \ge 4$, or for $i = 3$, $k \le -2$, at least $|k| + (|k|-1) \ge 3$ runs of length~$3$). Hence $s_{i,k}^{\pm 1}$ cannot match any universal image modulo $\ncl{T_0}$. Finally, if two switches sufficed to reach a free basis, the held row of the second switch would already be primitive after the first switch, a contradiction.
\end{proof}

Proposition~\ref{prop:one-switch} gives an algebraic one-switch counterpart with unrestricted word lengths to the geometric handle-slide observation on the square knot in Gompf, Scharlemann, and Thompson~\cite[discussion before Theorem~3.3, p.~2312]{GST2010} (compare Romary and Zupan~\cite[Theorem~1.2]{RZ2024} for $c = 4$ trivializations).

\begin{theorem}[Fixed-prefix determinant extension at $i = 3$]\label{thm:det-extension}
Fix $i = 3$ and one finite sequence of ordinary moves over $E = \langle x, y, t \mid [t, y^{-3} x^3] = 1\rangle$ carrying $(T_0, x t)$ to $(r, r')$. Express $r$ in~$E$ as a product of signed conjugates $g_\nu T_0^{\epsilon_\nu} g_\nu^{-1}$ and $h_\mu (x t)^{\delta_\mu} h_\mu^{-1}$, and let $A_T, A_s \in M_3(\Z)$ be the signed sums of the $3 \times 3$ matrices of $g_\nu, h_\mu$ under the orthogonal representation $\rho \colon E \to \mathrm{SO}_3(\Z)$ defined on $(a,b,c) \in \R^3$ by
\[
\rho(x)(a,b,c) = (c,a,b), \qquad \rho(y)(a,b,c) = (-c,-a,b), \qquad \rho(t) = \rho(x)^{-1}.
\]
Define the integer invariant (where $\cof(A)(p \times q) = (A p) \times (A q)$)
\begin{equation}\label{eq:det-invariant}
D(r) = \bigl\langle A_T(0, 1, -1),\, \cof(A_s)(1, -1, 0)\bigr\rangle \in \Z.
\end{equation}
If $D(r) \neq 0$, there exist constants $C > 0$ and $k_0 \ge 1$ (depending on the fixed prefix and $(r,r')$) such that for every integer $|k| \ge k_0$, specializing $t = (y^{-3} x^3)^k$ yields a pair $(r_k, r'_k) \in F(x,y)^2$ from which every ordinary move sequence to a universal row requires at least $\log_\varphi(|k|/C)$ right products whose donors are outside the conjugacy classes of the specialized $r_k^{\pm 1}$.
\end{theorem}

\begin{proof}
Identify $\SU(2)$ with unit quaternions ($\log \colon U \to \mathfrak{su}(2) \cong \R^3$ near~$I$, $\Ad_{\exp(\tfrac{\alpha}{2}\mathbf{n})} = R_{\mathbf{n}}(\alpha)$ rotation by angle~$\alpha$ around unit axis~$\mathbf{n}$). At the base axes $\mathbf{a}_0 = (1,1,1)/\sqrt{3}$ and $\mathbf{b}_0 = (1,-1,-1)/\sqrt{3}$ with base half-angles $\pi/3$ ($X_0 = \exp(\frac{\pi}{3}\mathbf{a}_0)$, $Y_0 = \exp(\frac{\pi}{3}\mathbf{b}_0)$), direct quaternion multiplication gives $\Ad_{X_0} = \rho(x)$, $\Ad_{Y_0} = \rho(y)$, $T_0(X_0,Y_0) = I$, $v(X_0,Y_0) = Y_0^{-3} X_0^3 = (-I)(-I) = I$, $\kappa(X_0,Y_0) = 0$, and $\rho([t, y^{-3} x^3]) = I$ since $\rho(y)^{-3}\rho(x)^3 = I$.

Set $h = 1/k$ for large $|k|$, perturb the half-angles of $X, Y$ to $\frac{\pi}{3} - \frac{\pi}{9}h + w_1 h^2$ and $\frac{\pi}{3} + w_2 h^2$, and rotate the axis of~$Y$ relative to $\mathbf{a}_0$ in the plane $\operatorname{span}(\mathbf{a}_0, \mathbf{b}_0)$ by $u h$ around the unit normal
\[
\mathbf{e}_\perp = \frac{\mathbf{a}_0 \times \mathbf{b}_0}{\|\mathbf{a}_0 \times \mathbf{b}_0\|} = \frac{(0, 1, -1)}{\sqrt{2}}.
\]
Because $\log v(h; u, w_1, w_2) = O(h)$ vanishes at $h = 0$ with leading expansion $-\frac{\pi}{3}\mathbf{a}_0 h + (3 w_1 \mathbf{a}_0 - 3 w_2 \mathbf{b}_0)h^2+O(h^3)$, the analytic substitution $t(h) := \exp\bigl(h^{-1}\log v(h; u, w_1, w_2)\bigr)$ commutes with~$v$, agrees with $v^k$ at $h = 1/k$, and satisfies $t(0) = \exp(-\frac{\pi}{3}\mathbf{a}_0) = X_0^{-1}$, so $(x t)(0) = I$ and every image along the fixed prefix over~$E$ evaluates to~$I$ at $h = 0$. Indeed, after factoring out the two central minus signs, the $Y^{-3}$ exponential starts in order two. Its axis variation and its first commutator with the $X^3$ exponential both start in order three.

Consequently, $F(h; u, w_1, w_2) := h^{-1}\log r(h; u, w_1, w_2) \in \R^3$ extends real-analytically across $h = 0$. Differentiating the product of conjugates at the identity converts conjugation by $g_\nu, h_\mu$ into $\Ad_{(g_\nu)_0} = \rho(g_\nu)$ and $\Ad_{(h_\mu)_0} = \rho(h_\mu)$, so $F(0; u, w_1, w_2)$ is affine in $(u, w_1, w_2)$ with value $A_T \bigl(\partial_h|_{h=0}\log T_0\bigr) + A_s \bigl(\partial_h|_{h=0}\log(x t)\bigr)$. At first order in~$h$, varying~$u$ changes $\log T_0$ by $-\sqrt{2}(0,1,-1) u h$ and affects $\log(x t)$ only at order two or higher (since $v = Y^{-3} X^3$ depends on the axis angle only through $O(h^3)$ near half-angles $\pi/3$), whereas varying $(w_1, w_2)$ fixes $\log T_0$ at first order and changes $h^{-1}\log(x t)$ by $p_1 w_1 + p_2 w_2$ with $p_1 = 3 \mathbf{a}_0$ and $p_2 = -3 \int_0^1 \Ad_{\exp(s \pi \mathbf{a}_0 / 3)} \mathbf{b}_0\, ds$ (from Duhamel's formula on $X_0 \exp(h^{-1}\log v)$). For the $u$ column, the base quaternions in scalar-first coordinates are $(1,1,1,1)/2$ and $(1,1,-1,-1)/2$. The axis derivative of $Y$ is $(0,-2,-1,-1)/(2\sqrt2)$. Differentiating $XYX-YXY$ gives $(0,0,\sqrt2,\sqrt2)$, then right multiplication by $(YXY)^{-1}=(0,-1,0,0)$ gives the stated column. Direct integration of the $\frac{2\pi}{3}$-rotation around $\mathbf{a}_0$ gives $p_1 \times p_2 = \frac{9\sqrt{3}}{\pi}(1, -1, 0)$. Hence the Jacobian determinant of $F(0; u, w_1, w_2)$ with respect to $(u, w_1, w_2)$ is
\begin{multline*}
\det\bigl(A_T[-\sqrt{2}(0,1,-1)],\, A_s p_1,\, A_s p_2\bigr)\\
= -\frac{9\sqrt{6}}{\pi}\bigl\langle A_T(0,1,-1),\, \cof(A_s)(1,-1,0)\bigr\rangle
= -\frac{9\sqrt{6}}{\pi}D(r).
\end{multline*}
This also proves independence of $D(r)$ from the chosen expression for $r$, since the left side is the determinant of the derivative defined by the element of $E$ itself.
When $D(r) \neq 0$, this linear map is invertible, so $F(0; u, w_1, w_2) = 0$ has a unique root $(u_*, w_{1*}, w_{2*})$ and the implicit function theorem supplies real-analytic $(u(h), w_1(h), w_2(h))$ for $|h|$ small such that at $h = 1/k$ ($|k| \ge k_0$), $r_k(X,Y) = I$ \emph{exactly}, while $\|r'_k(X,Y) - I\|_{\mathrm{op}} = O(|k|^{-1})$ and $\kappa(X,Y) = O(|k|^{-1}) \to 0$. Near $\kappa = 0$, every universal row~$U$ satisfies $\|U(X,Y) - I\|_{\mathrm{op}} \ge \sqrt{2 - \sqrt{2}} - o(1) \ge \tfrac{1}{2}$ for $|k| \ge k_0$, so the Fibonacci argument of Theorem~\ref{thm:charged-products}(2) starting from initial lengths $(0, 1)$ (with $r_k$ free and $r'_k-I$ of norm $\le C_1/|k|$) yields $F_{n+1}\ge |k|/(2C_1)$ after $n$ charged products. Since $F_{n+1}\le\varphi^n$, take $C=2C_1$ with $C_1>0$.
\end{proof}

\begin{remark}[Scope and tetrahedral values of $D(r)$]\label{rem:det-scope}
In Theorem~\ref{thm:det-extension}, $D(T_0) = D(x t) = 0$ (as $A_s = 0$ or $A_T = 0$), and $D(r) = 0$ is inconclusive. For single-product rows $r = T_0 \cdot g(x t)g^{-1}$, $\rho(E) \le \mathrm{SO}_3(\Z)$ is the tetrahedral rotation group of order~$12$, so $\cof(A_s) = A_s = \rho(g)$ and $A_T = I$; evaluating $D(r)$ across the $12$ elements of $\rho(E)$ yields the exact multiset $\{-2, -1, -1, -1, -1, 0, 0, 1, 1, 1, 1, 2\}$ (for instance $D(T_0 x t) = -1$, $D(T_0 x(xt)x^{-1}) = 2$, and $D(T_0 y(xt)y^{-1}) = 0$). Notice finally that $C$ and $k_0$ depend on the fixed prefix, and the free conjugacy class changes from $s_{3,k}^{\pm 1}$ to the specialized $r_k^{\pm 1}$ rather than making both classes free simultaneously.
\end{remark}

\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{AK1985}
Selman Akbulut and Robion Kirby, \emph{A potential smooth counterexample in
  dimension 4 to the {P}oincar\'e conjecture, the {S}choenflies conjecture, and
  the {A}ndrews--{C}urtis conjecture}, Topology \textbf{24} (1985), no.~4,
  375--390, DOI 10.1016/0040-9383(85)90010-2.

\bibitem{AC1965}
J.~J. Andrews and M.~L. Curtis, \emph{Free groups and handlebodies}, Proc.
  Amer. Math. Soc. \textbf{16} (1965), 192--195, DOI 10.2307/2033843.

\bibitem{BKR2026}
R.~{\.I}nan{\c{c}} Baykur, Robion Kirby, and Daniel Ruberman, \emph{{K3}: A new
  problem list in low-dimensional topology}, Preliminary edition, American
  Mathematical Society, 2026.

\bibitem{BMV2007}
Oleg Bogopolski, Armando Martino, and Enric Ventura, \emph{The automorphism
  group of a free-by-cyclic group in rank 2}, Comm. Algebra \textbf{35} (2007),
  no.~5, 1675--1688, Preprint arXiv:math/0602327, DOI
  10.1080/00927870601169085.

\bibitem{Bridson2015}
Martin~R. Bridson, \emph{The complexity of balanced presentations and the
  {A}ndrews--{C}urtis conjecture}, Preprint, arXiv:1504.04187v1, 2015.

\bibitem{Burns1999}
R.~G. Burns, W.~N. Herfort, S.-M. Kam, O.~Macedo\'nska, and P.~A. Zalesskii,
  \emph{Recalcitrance in groups}, Bull. Austral. Math. Soc. \textbf{60} (1999),
  no.~2, 245--251, DOI 10.1017/S0004972700036388.

\bibitem{Carreras2026}
Josep Carreras, \emph{Machine-checkable equivalence certificates at the
  length-14 {A}ndrews--{C}urtis frontier}, Preprint, arXiv:2607.23611v1, 2026.

\bibitem{FaganMcCammond2026}
Lucas Fagan and Jon McCammond, \emph{Fake surfaces for some potential
  {A}ndrews--{C}urtis counterexamples}, Preprint, arXiv:2611.31420v1, 2026.

\bibitem{Gaur2026}
Pragyaan Gaur, \emph{andrews-curtis-conjecture}, GitHub repository, commit
  \texttt{0f29f95b4f30}, 2026, MIT license,
  \url{https://github.com/pragyaangaur/andrews-curtis-conjecture}.

\bibitem{GST2010}
Robert~E. Gompf, Martin Scharlemann, and Abigail Thompson, \emph{Fibered knots
  and potential counterexamples to the {P}roperty {2R} and {S}lice--{R}ibbon
  {C}onjectures}, Geom. Topol. \textbf{14} (2010), no.~4, 2305--2347, Preprint
  arXiv:1103.1601, DOI 10.2140/gt.2010.14.2305.

\bibitem{KR2007}
Christian Kassel and Christophe Reutenauer, \emph{Sturmian morphisms, the braid
  group {$B_4$}, {C}hristoffel words and bases of {$F_2$}}, Ann. Mat. Pura
  Appl. (4) \textbf{186} (2007), no.~2, 317--339, Preprint arXiv:math/0507219,
  DOI 10.1007/s10231-005-0006-5.

\bibitem{Lackenby2026}
Marc Lackenby, \emph{The stable {A}ndrews--{C}urtis conjecture and thickenable
  presentations of the trivial group}, Preprint, arXiv:2606.06122v1, 2026.

\bibitem{LS1977}
Roger~C. Lyndon and Paul~E. Schupp, \emph{Combinatorial group theory},
  Ergebnisse der Mathematik und ihrer Grenzgebiete, vol.~89, Springer-Verlag,
  Berlin--New York, 1977.

\bibitem{MemLevels2027}
Fereydoun Memarzanjany, \emph{Akbulut--{K}irby pairs with a relation and their
  cyclic levels}, Companion manuscript, 2027.

\bibitem{MemFillings2027}
\bysame, \emph{Contractible fillings, signed local degrees, and
  {A}ndrews--{C}urtis moves with fixed relations}, Companion manuscript, 2027.

\bibitem{MemCosts2027}
\bysame, \emph{Ordinary {A}ndrews--{C}urtis moves, quantitative stabilization
  costs, and proved limitations of tests}, Companion manuscript, 2027.

\bibitem{MemSupport2027}
\bysame, \emph{Trefoil markings and cyclic support for two {A}ndrews--{C}urtis
  pairs}, Companion manuscript, 2027.

\bibitem{MM2001}
Alexei~D. Miasnikov and Alexei~G. Myasnikov, \emph{Balanced presentations of
  the trivial group on two generators and the {A}ndrews--{C}urtis conjecture},
  Groups and Computation, III (Columbus, OH, 1999), Ohio State Univ. Math. Res.
  Inst. Publ., vol.~8, de Gruyter, Berlin, 2001, Preprint arXiv:math/0304305v1,
  DOI 10.1515/9783110872743.257, pp.~257--264.

\bibitem{Nielsen1917}
Jakob Nielsen, \emph{Die {I}somorphismen der allgemeinen, unendlichen {G}ruppe
  mit zwei {E}rzeugenden}, Math. Ann. \textbf{78} (1917), 385--397, DOI
  10.1007/BF01457113.

\bibitem{OZ1981}
R.~P. Osborne and H.~Zieschang, \emph{Primitives in the free group on two
  generators}, Invent. Math. \textbf{63} (1981), no.~1, 17--24, DOI
  10.1007/BF01389191.

\bibitem{PU2019}
Dmitry Panteleev and Alexander Ushakov, \emph{Conjugacy search problem and the
  {A}ndrews--{C}urtis conjecture}, Groups Complex. Cryptol. \textbf{11} (2019),
  no.~1, 43--60, Preprint arXiv:1609.00325v1 (2016), DOI 10.1515/gcc-2019-2005.

\bibitem{RZ2024}
Ethan Romary and Alexander Zupan, \emph{A family of {A}ndrews--{C}urtis
  trivializations via 4-manifold trisections}, Geom. Dedicata \textbf{218}
  (2024), no.~2, Paper No.~45, 16~pp., Preprint arXiv:2304.03196, DOI
  10.1007/s10711-024-00894-x.

\bibitem{SadofschiCosta2026}
Iv\'an Sadofschi~Costa, \emph{Counterexamples to the relative
  {A}ndrews--{C}urtis conjecture}, Preprint, arXiv:2612.45227v1, 2026.

\bibitem{TruthMines2026}
{TruthMines contributors} and {autonomy414941}, \emph{Formalize full-{Z}
  {A}ndrews--{C}urtis equivalences and 26 {T}able-3 and length-14 census
  collapses ({P}ull {R}equest 458)}, GitHub repository
  \url{https://github.com/tomato414941/truth-mines}, commit
  \texttt{032bc82cb355}, 2026,
  \url{https://github.com/tomato414941/truth-mines/pull/458}.

\bibitem{Weibel1994}
Charles~A. Weibel, \emph{An introduction to homological algebra}, Cambridge
  Studies in Advanced Mathematics, vol.~38, Cambridge University Press,
  Cambridge, 1994.

\end{thebibliography}
\end{document}